\documentclass[11pt,a4paper,reqno]{amsart}
\def\pdfpapertitle{Predicting first hits in transcritical reaction-diffusion equations}
\usepackage[a4paper,left=28mm,right=28mm,top=25mm,bottom=25mm]{geometry}
\usepackage[T1]{fontenc}
\ifdefined\pdfglyphtounicode
  \InputIfFileExists{glyphtounicode-cmex.tex}{}{}
  \pdftrailerid{}
\fi

\usepackage{lmodern,mathtools,amssymb,microtype,booktabs,tikz}
\usetikzlibrary{arrows.meta,calc}
\definecolor{lake}{HTML}{006883}
\definecolor{rust}{HTML}{AD4618}
\definecolor{slate}{HTML}{415761}
\usepackage[colorlinks,linkcolor=lake,citecolor=lake,urlcolor=lake,
  bookmarksnumbered,pdftitle={\pdfpapertitle},
  pdfauthor={Haibo Lu}]{hyperref}
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]

\newtheorem{lemma}[theorem]{Lemma}

\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}

\newcommand{\ep}{\varepsilon}
\newcommand{\R}{\mathbb R}

\newcommand{\av}[1]{\langle #1\rangle}
\newcommand{\nn}[2]{\lVert #1\rVert_{#2}}
\newcommand{\dd}{\,\mathrm d}
\newcommand{\head}[1]{\par\noindent\textbf{#1.}\enspace}
\newcommand{\step}[2]{\head{Step #1. #2}}
\newcommand{\partlabel}[1]{\par\noindent\textbf{(#1)}\enspace}
\newcommand{\Zr}{Z^{\natural}}
\newcommand{\Zh}{\widehat Z}
\newcommand{\vr}{v^{\natural}}
\newcommand{\Us}{\mathcal U}
\newcommand{\Tr}{\mathcal T}
\newcommand{\muc}{\mu_{\rm c}}
\newcommand{\mua}{\mu^0}
\newcommand{\J}{\mathcal J}
\newcommand{\ind}{\mathbf 1}
\newcommand{\ta}{\mathsf T}
\newcommand{\fast}{\mathsf F}
\newcommand{\fixed}{\mathsf C}
\newcommand{\stat}{\mathsf E}
\newcommand{\RR}{\mathcal R}
\newcommand{\te}{\mathfrak t}
\newcommand{\cost}{\mathfrak a}
\newcommand{\red}{\mathfrak p}

\newcommand{\grad}{\partial_x}

\newcommand{\ol}[1]{\overline{#1}}
\newcommand{\Del}{\mathcal D}
\newcommand{\id}{\mathrm{Id}}

\title[Predicting transcritical first hits]{Predicting first hits in transcritical\\ reaction--diffusion equations}
\author{Haibo Lu}
\address{Shanghai Institute of Technology}
\date{}
\begin{document}
\begin{abstract}
Which initial Fourier coefficients determine the first exit of two
diffusing fields near a transcritical singularity? We prove a variance
criterion for the untruncated Neumann problem. On bands of bounded
rescaled slow fluctuation, each fast mean $0\le y\le\rho$ determines
a unique parameter $\mu$ for contact at slow mean $B$ without an
earlier hit of the fast face $\rho$. For coupled reactions a cancellation
between mixed derivatives changes the sharp Galerkin cutoff according
to how far the fast field relaxes before the omitted waves decay.
For slow reactions flat at entry we give separate sharp tests for
direct Galerkin evolution and for prediction from the observed data.
They can differ at $\mu=1$ even at fixed relative margin. We also
obtain matching worst errors for stopped paths, including the effect
of recomputing an elliptic entrance. At the exact homogeneous center
we quantify the effect of an earlier return to the attracting branch.
\end{abstract}
\maketitle

\section{Introduction}
How many modes of two initial fields are needed to decide which
boundary their solution reaches first? Consider the transcritical
problem of Engel and Kuehn \cite[(1.2), (2.1)]{EK} on a fixed
interval $(0,L)$ with Neumann conditions,
\begin{equation}\label{e:pde}
 \begin{aligned}
 u_t&=\Delta u+f(u,v,\ep)+\ep\mu,\qquad f=u^2-v^2+H^u,\\
 v_t&=\ep(\Delta v+1+g(u,v,\ep)).
 \end{aligned}
\end{equation}
We take smooth pointwise reactions near zero with
\begin{equation}\label{e:orders}
 H^u=O(l^3+\ep l+\ep^2),\qquad
 g=O(l^2+\ep),\qquad l=|u|+|v|.
\end{equation}
Write $q=\sqrt\ep$ and $a,b$ for the spatial means of $u,v$.
Let $r(b)=b+O(b^2)$ be the root of $f(r(b),b,0)=0$ obtained
by putting $u=bz$ and solving near $z=1$. We enter at $b=-d$
near $u=r_-:=r(-d)$, with $d>0$ small. We stop the solution
at the first of
\begin{equation}\label{e:faces}
                    a=\rho:=3d,\qquad b=B,\quad 0<B<2d .
\end{equation}
A simultaneous hit counts as reaching $\rho$.

In the spatially homogeneous problem the change from exchange
of stabilities to fast departure is associated with a trajectory
that continues along the repelling branch \cite{KS}.
Engel and Kuehn \cite[Theorems 1.1 and 5.1]{EK} obtain passage
of attracting slow manifolds for a fixed Galerkin dimension and
fixed $\mu\ne1$. In \eqref{e:pde} modes of $v$ with frequency
much larger than $1/q$ decay in less than one unit of fast time.
Their products can generate a low mode that survives to $b=0$.
Even modes that have disappeared by then can affect which face
in \eqref{e:faces} is reached. We compare the full PDE with
projections at arbitrary ranks depending on $q$, including at $\mu=1$.

We first find the outcome at every fixed positive distance from
a variance threshold. To compute it, evolve the slow equation
in time $\theta=\ep t$ at $\ep=0$, solving the negative fast
elliptic equation at each instant. Denote the slow field when its
mean first vanishes by $\Zr$. With $\|\cdot\|_0$ the root mean
square, the sign to test is
\begin{equation}\label{e:sign}
                   \mu-1-\|\Zr\|_0^2/q^2 .
\end{equation}
At a fixed negative margin the fast field approaches the outgoing
attracting branch. At a fixed positive margin $a$ reaches $\rho$
at $b=O(q)$. On each band $\|\Zr\|_0\le C_0q$ we construct the
unique parameter $\mu_y(B)$ for which $a(B)=y$ with no earlier hit
of $\rho$, for $0\le y\le\rho$. Here and below $a(B)$ refers to
the value at slow mean $B$. At $\mu=\mu_\rho(B)$ the hits are
simultaneous. For larger $\mu$ in the bounded parameter interval
the stopped mean is still $\rho$, now by an earlier hit.
The contacts have exponentially small spacing in $\mu$. Their
location depends on the data at a much larger scale.

\subsection{Two consequences for prediction}
Suppose that $v$ starts in a fixed small Sobolev ball of integer
order $h\ge2$ about $-d$. Observe the first $N$ cosine coefficients,
including the mean. For clarity take $u=r_-$ at entry.
Call prediction at every fixed margin possible if a rule using
those observations gives the right sign whenever
$|\mu-1-\|\Zr\|_0^2/q^2|\ge\delta$, for each $\delta>0$ and all sufficiently
small $q$ depending on $\delta$. Here and below the equation and
parameters are known.

First suppose the derivatives at $(r_-,-d,0)$ satisfy
\[
 g_u=g_{vv}=g_{vvv}=g_{vvvv}=0,\qquad
 c=g_{uv},\qquad e=\tfrac12 g_{uvv},\qquad ce\ne0 .
\]
Write $\Gamma=c f_{vv}+2e f_v$ at the same point.
At any fixed $\mu>1$, prediction at every
fixed margin is possible precisely when
\begin{equation}\label{e:preview}
 N^{-2h-2}(\log(1/q))^{-p/2}=o(q),\qquad
 p=\begin{cases}
 h+3/2,&\Gamma\ne0,\\
 \min(h+5/2,2h),&\Gamma=0 .
 \end{cases}
\end{equation}
Direct Galerkin evolution of the reduced equation attains this
bound. For the actual contact decision the benefit of $\Gamma=0$
decreases as $\ep N^2$ increases. The slow reaction senses a
fast field which has had only time of order $1/(\ep N^2)$ to
relax. Theorem~\ref{t:mixed} gives the dependence at all relative
rates and allows nonzero $g_{vvv},g_{vvvv}$ and other fast entrances.

Next take $g=g(v)$ with
$g''(-d+z)=a_0\exp(-a_1/|z|^\nu)$ near entry for $z\ne0$,
where $a_0,a_1,\nu>0$. All the nonlinear Taylor coefficients
at entry vanish. Theorem~\ref{t:flat} gives sharp tests in
terms of three maxima over a single real variable. The
path estimate holds for every $\nu>0$ in the excess range
\eqref{e:wider}. The decision tests
require the comparison \eqref{e:flatmargin} between the
flat exponent and the requested accuracy. For the decision at level
$y$ we measure the excess $x=\mu-\mu_y^0(B)$ from the contact
of the spatially constant input at that same level.
When $x$ is of order $e^{-1/q}$,
the physical test weights the variance of the relevant
cosines of eigenvalue $\lambda$ by $e^{q^2\lambda^2}$.
Dropping this factor can change the required rank by
an unbounded ratio. For $1<\nu(h-1/2)<2$ the two decision tests can differ. In particular
there are ranks and parameters $q\to0$ with $\mu=1$ for which
the observed coefficients determine whether $\rho$ is reached
whenever $|\mu-\mu_\rho(B)|\ge c(\mu-\mu_\rho^0(B))$, for
each fixed $c>0$. Direct projection gives a wrong answer on
some inputs separated from their own contact by that order.
Both methods have the same order of worst error for predicting
the stopped path. For this continuous error the reference is
the homogeneous center $\mua_{\rm c}$, prescribed by
$a(2d)=r(2d)$ with the slow stop moved to $2d$.

When $H^u=\ep g(v)$, the homogeneous trajectory starting at
$u=v=-d$ follows $u=v$ exactly at $\mu=1$.
In Appendix~\ref{s:center} we allow an exponentially small
distance from an individual homogeneous contact, with its
exponent up to the incoming action $S(-d)$ in
\eqref{e:action}. In the limit when this exponent reaches
$S(-d)$, the dominant time for a high slow mode can
move all the way back to entry. A shift in
the mean at which the fast field returns to the attracting
branch can remain visible in the path long after the
terminal values have become close.

The proof uses two sets of frequencies. Small final variance
constrains the initial coefficients below a frequency of order
$\sqrt{\log(1/q)}$ at a fixed parameter above one. For a
smaller target fluctuation of size $Q_*$, the order becomes
$\sqrt{\log(1/Q_*)}$. We prescribe some of their values at a later
time while prescribing higher frequencies at entry. This allows
the initial field to approach its largest possible pointwise value
while the final variance stays adjustable. A second group beyond $N$
then tests the local reaction by concentrating its square near one
point. For the flat reaction a single integer frequency can contribute
both to the initial maximum and to the final variance. Which
completions of the observations remain possible depends on how
these two constraints share the radius of the ball.

\subsection{Relation with earlier passage results}
The squares of higher slow modes contribute to the fast mean
on a regular attracting section \cite[(3.22)]{EK}. At fixed
rank Engel and Kuehn choose the entry to their second chart
so that the signed higher-mode term is less than $|\mu-1|$
\cite[Proposition~4.11, (4.39)]{EK}. They sketch a PDE argument
there for rescaled data sufficiently close to constants
\cite[Appendix A.2]{EK}. Even for two modes the physical
fluctuation relative to $q$ matters.
Take $H^u=g=0$, $u_{\rm in}=-d$ and
\[
 v_{\rm in}=-d+q\eta e^{d\lambda_1}e_1,\qquad
 e_1=\sqrt2\cos(\pi x/L),\qquad \lambda_1=(\pi/L)^2 .
\]
The slow mean vanishes at slow time $d$, so $\Zr=q\eta e_1$.
For fixed $\mu>1$, fixed choices of $\eta^2$ on opposite
sides of $\mu-1$ give different first hits by Theorem~\ref{t:passage},
although both data converge to the same constant pair.

The finite slow parameter space of
\cite[Theorem 4.5]{ADVW} and the prescribed ramp in the scalar
transcritical problem of \cite[Theorem 3.2]{JKS} do not contain
the second diffusing field with the present range of initial
data. The fold transition in \cite[Theorem 4.3]{FoldSource}
has a different inner equation. For comparison with slow manifold
approximation on a chosen slow subspace see
\cite[Theorem 3.1]{EHK}. Our information question asks when
all inputs with the same observations and the required margin
agree on a first hit. We use physical sections and unchanged
diffusivities on a fixed interval.
The constants use the first positive spatial eigenvalue and the
growth of gaps between consecutive eigenvalues.

\head{Organization}
Section~\ref{s:statements} states the passage and prediction theorems.
Sections~\ref{s:orbits} and \ref{s:comparison} construct the contact
map and estimate its derivatives and differences. Section~\ref{s:entrance}
isolates the interactions during initial relaxation. Sections~\ref{s:mixed}
and \ref{s:flat} evaluate them and prove the decision criteria.
Section~\ref{s:paths} uses the inverse at successive sections to
compare physical paths. At fixed $\ep$, Section~\ref{s:selection}
selects locally invariant manifolds for any given positive
entrance tolerance. The selection may depend on that tolerance.
Appendix~\ref{s:center} treats the exact homogeneous center
by measuring the incoming modes in a weighted integral.

The accompanying supplement \emph{Fourier resolution for a
very flat slow reaction} gives further decision tests beyond
\eqref{e:flatmargin} when the curvature law holds over the
whole field range. Its Sections 1--5 treat $\nu>1$ and
$\nu(h-1/2)>2$, and Section 6 treats a borderline case.
Its Appendix A returns to $0<\nu(h-1/2)<2$ and continues
the analysis below the excess $e^{-S(-d)/\ep}$.

\head{Conventions and notation}
All fields are real. Use $\av w=L^{-1}\int_0^L w\dd x$,
$Qw=w-\av w$, $e_0=1$, $e_k=\sqrt2\cos(k\pi x/L)$ for $k\ge1$,
$\lambda_k=(k\pi/L)^2$ and $m_k=1+\lambda_k$. Write $w_k=\av{we_k}$
and use the even periodic Sobolev norm
$\nn ws^2=\sum_{k\ge0}m_k^s w_k^2$ in $X^s$. The orthogonal
projection $P=P_N$ keeps $0\le k<N$, with $P_\infty=I$.
At finite rank apply $P$ to each reaction after evaluation.
Put $M=m_N$, $R_N=M^{-h-1}$ at finite rank. Unless specified,
$\mu$ is bounded and $B$ varies in a compact subinterval of $(0,2d)$.
All estimates as $q\downarrow0$ are uniform in the indicated
data and ranks. We write $X\lesssim Y$ for $X\le C Y$ with
a uniform constant and $X\asymp Y$ for the two inequalities.

\section{The contact map and the sharp prediction tests}\label{s:statements}
We set up the same entrance experiment in the PDE and at every
finite rank. The equilibrium entrance requires a new elliptic
solve at each rank. Its fast mean can therefore differ from
the mean of the projected PDE entrance.

\subsection{Passage in physical variables}
Fix an integer $h\ge2$. Take $d>0$ sufficiently small in terms
of the local reaction bounds, $h$ and $L$, then take the two
positive radii $R,r_f$ sufficiently small for this $d$.
For $v=Pv$ near zero in $X^h$ let $\Us_P(v)$ be the small
negative solution of
\[
                \Delta u+P f(u,v,0)=0,\qquad u=Pu,
\]
continued by zero at $v=0$. We prove the required elliptic
properties in Section~\ref{s:orbits}.
\begin{definition}\label{d:data}
Our data are
\begin{equation}\label{e:data}
 \begin{aligned}
 v_{\rm in}&=-d+Pw_0,\qquad \av{w_0}=0,\qquad \nn{w_0}h\le R,\\
 u_{\rm in}&=
 \begin{cases}
  r_-,&\fixed,\\
  r_-+P\xi,\quad \nn\xi h\le r_f,&\fast,\\
  \Us_P(v_{\rm in}),&\stat .
 \end{cases}
 \end{aligned}
\end{equation}
The reduced field $\vr$ and its value $\Zr_P$ are defined by
\begin{equation}\label{e:reduced}
 \vr_\theta=\Delta\vr+1+P g(\Us_P(\vr),\vr,0),\qquad
 \vr(0)=v_{\rm in},\qquad \Zr_P=\vr\big|_{\av{\vr}=0}.
\end{equation}
A band is the set $\nn{\Zr_P}0\le C_0 q$ for a fixed $C_0>0$.
Here $w_0$ denotes the whole slow perturbation at entry.
We suppress $P$ when clear, in particular for the PDE.
\end{definition}

The rate of growth along the positive root and of decay along the
negative root of the same branch is measured by
\begin{equation}\label{e:action}
 H_0(b)=1+g(r(b),b,0),\quad
 S(b)=\int_0^b\frac{f_u(r(l),l,0)}{H_0(l)}\dd l,\quad
 w_b=q^{-1}e^{-S(b)/\ep}.
\end{equation}
Thus $S(b)=b^2+O(|b|^3)$. For a given band enlarge the bounded
parameter interval, if necessary, to contain a fixed neighborhood
of $[1,1+C_0^2]$. All statements are for sufficiently small $q>0$.

\begin{theorem}\label{t:passage}
Under \eqref{e:orders} and \eqref{e:data} the following hold,
including at $P=I$.
\begin{enumerate}
\item The solution exists uniquely up to \eqref{e:faces}, with
$b_\theta\ge1/2$. At each fixed negative margin in \eqref{e:sign}
it reaches $B$ with $\nn{u-\Us_P(v)}h=O(\ep)$ on compact
positive strips. At each fixed positive margin it first hits
$\rho$ at $b=O(q)$.
\item On a band the condition $a(2d)=r(2d)$ defines a unique
parameter $\muc$, using $2d$ in place of $B$. For $0\le y\le\rho$
the condition $a(B)=y$ without an earlier hit defines a unique
$\mu_y(B)$. With $a_{\rm end}$ the actual terminal mean,
\begin{equation}\label{e:event}
       a_{\rm end}\ge y\ \Longleftrightarrow\ \mu\ge\mu_y(B),
       \qquad
       \mu_y(B),\,\muc=1+\nn{\Zr_P/q}0^2+o(1).
\end{equation}
The minimum of each parameter occurs exactly at $Pw_0=0$
and, for $\fast$, $P\xi=r_f$. Denote these minima by
$\mua_y(B),\mua_{\rm c}$.
\item At a contact put $\Zh=Qv|_{b=0}$ on that solution.
The inverse derivative, continued locally at the endpoints,
satisfies
\begin{equation}\label{e:gain}
 \partial_y\mu_y(B)\asymp w_B
       \exp\left(\sum_{k\ge1}\frac{\Zh_k^2}{q^2}\log m_k\right).
\end{equation}
In particular $|\mu_y(B)-\muc|\lesssim q^{-C}w_B$ and
$|\mua_y(B)-\mua_{\rm c}|\lesssim w_B$.
The homogeneous contacts have the common expansion to every
fixed order in \eqref{e:series} below.
\end{enumerate}
\end{theorem}

The inverse in \eqref{e:gain} refers to contact at $B$.
At $y=\rho$ the event in \eqref{e:event} also includes earlier
hits. At $y=0$ it tests the signed mean $a_{\rm end}\ge0$.
For continuous prediction we use $\J_B=(a_{\rm end})_+$.
To include the entire path, fix a starting mean $b_s=-d$ or
$b_s=b_0:=-d/2$. Take the graph of $(b,\theta,u,v)$ from
$b_s$ to the first stop, with elapsed slow time measured from
entry. In $\R^2\times (X^s)^2$ with the sum norm, use Hausdorff
distance of these compact graphs plus the distance of their
last points.

\begin{definition}\label{d:risk}
A predictor knows the equation, parameters, sections, entrance
rule, $P_Nw_0$ and, only for $\fast$, $P_N\xi$. It can use any
function of that information. Direct Galerkin prediction uses
\eqref{e:data} and the projected equations at rank $N$. Worst
error means the supremum over all PDE inputs. Optimal error
is the infimum of this supremum over predictors, allowing any
compact set and designated last point for paths.

For a decision take $\mu=\mu(q)$, $y=y(q)$ and
$x=\mu-\mua_y(B)>0$. Given $0<m=m(q)\le x$, require the
correct truth value in \eqref{e:event} at
$|\mu-\mu_y(B)|\ge c_0m$ for every fixed $c_0>0$ and all
sufficiently small $q$, using one rule for all $c_0$.
Require the false decision also outside a sufficiently large
fixed band for the original parameter bound. For the reduced
sign \eqref{e:sign} take any one fixed $\mu>1$ and require
correctness at every fixed positive absolute margin.
\end{definition}

For comparison, \cite[Section 1]{MOT} minimizes the error
in a heat solution at a fixed time given finitely many Fourier
coefficients of the initial datum with a prescribed accuracy.
Postprocessing in \cite[Section 1]{MTW} uses low modes to improve
the high-mode approximation. Here even exact initial coefficients
can leave two completions with opposite answers outside the
margin. To disprove direct prediction alone, only the PDE input
has to meet the margin.

For continuous observations use $x=\mu-\mua_{\rm c}$, and for
the reduced sign use $x=\mu-1$. For the mixed reaction we assume
\begin{equation}\label{e:range}
 q^{C_1}\le x\le C_2,\qquad Q_*=q\sqrt x,\qquad
 \tau=\int_{-d}^0\frac{\dd b}{H_0(b)},\qquad
 j=\sqrt{\frac{\log(1/Q_*)}{\lambda_1\tau}},
\end{equation}
for arbitrary fixed $C_1,C_2>0$. We use the same $Q_*,\tau,j$
for the flat reaction, allowing a wider range of $x$.
There is no lower power
bound on $m$. We allow any sequence of finite ranks $N=N(q)$.
All necessity statements apply on subsequences of failure.

\subsection{Mixed Taylor coefficients}
Write $g_{ik}$ for the coefficient of $(u-r_-)^i(v+d)^k$
in $g(u,v,0)$, including $1/(i!k!)$. Derivatives without
arguments below are at $(r_-,-d,0)$. Assume
\begin{equation}\label{e:mixedhyp}
 g_u=g_{vv}=0,\qquad c=g_{11},\quad e=g_{12},\qquad ce\ne0 .
\end{equation}
Thus the slow field may depend on the fast one throughout the
passage. Define
\begin{equation}\label{e:powers}
 A=j^{-h},\quad W=\sqrt j A,\quad D=W/j^2,\quad
 \te=\ep M,\quad \Gamma=c f_{vv}+2e f_v .
\end{equation}
On a band in \eqref{e:range}, $A,W,D$ bound the $X^0$ size of
the incoming slow fluctuation, its maximum norm and the maximum
norm of its fast elliptic response. The quantities needed for the
reduced sign and for the actual observations are
\begin{equation}\label{e:cost}
 \begin{aligned}
 \red&=|g_{03}|W+|g_{04}|W^2+|\Gamma|D+D/j+A^2,\\
 \cost_{\fixed}&=\red+\frac{\te}{j^2+\te}D,\qquad
 \cost_{\fast}=\red+\min(1,\te),\\
 \cost_{\stat}&=\red+\te(D/j^2+A^2),\qquad
 U_N=R_N\cost ,
 \end{aligned}
\end{equation}
where $\cost$ is chosen by the entrance rule.

\begin{theorem}\label{t:mixed}
Under \eqref{e:mixedhyp} the following criteria are necessary
for arbitrary predictors and sufficient for direct Galerkin
prediction.
\begin{enumerate}
\item For the reduced sign the criterion is
$R_N\red=o(q)$.
\item For the actual contact decision it is
$\sqrt{x}\,U_N=o(qm)$.
\item For $\J_B$ and the path from $b_0$ in $X^h$ the optimal
and direct worst errors both have order
\begin{equation}\label{e:mixedpath}
                 \min(1,e^{S(B)/\ep}\sqrt{x}\,U_N).
\end{equation}
For the path from entry in $X^s$, $0\le s\le h$, add $N^{s-h}$
to this order.
\end{enumerate}
\end{theorem}

In \eqref{e:preview}, $g_{03}=g_{04}=0$ and
$j\asymp\sqrt{\log(1/q)}$. Thus \eqref{e:cost} gives order
$D=j^{-h-3/2}$ for $\red$ if $\Gamma\ne0$, and
$D/j+A^2=j^{-h-5/2}+j^{-2h}$ otherwise.

For instance, take
\begin{equation}\label{e:analytic}
 g=(u+d)v^2(v+d)(2d+5(v+d)),\qquad H^u=\ep g+\ep^2 .
\end{equation}
Here $c=2d^3$, $e=d^2$, $r(b)=b$, $\Gamma=0$ and
$\red=D/j+A^2$. For $\fixed,\stat$ the solution $u=v$
at $\mu=1-\ep$ gives $\mua_{\rm c}=1-\ep$. Thus at $\mu=1$
the continuous prediction uses $x=\ep$, and the contact decision
uses $x=\ep+O(w_B)$. Changing $+\ep^2$ to $-\ep^2$ gives
$\mua_{\rm c}=1+\ep$ with the same Taylor data in \eqref{e:cost}.
In this case no input reaches $\rho$ by $B$ at $\mu=1$.

\subsection{Flat slow reactions}
The next test singles out the integer part of $j$, even when
the next larger integer is closer.
Suppose $g=g(v)$ and in a neighborhood of entry
\begin{equation}\label{e:flat}
 g''(-d+z)=a_0\exp(-a_1/|z|^\nu)\quad(z\ne0),\qquad
 g''(-d)=0,\qquad a_0,a_1,\nu>0 .
\end{equation}
Put $\sigma=\nu(h-1/2)$ and $\alpha_*=\max(1,\sigma-1)/2$.
For this class replace the restriction on $x$ in
\eqref{e:range} by
\begin{equation}\label{e:wider}
             0<x\le C_2,\qquad qj^2=O(1),\qquad
                                  q^2 j^\sigma\to0 .
\end{equation}
For $\sigma<4$ this includes $x=e^{-a/q}$ with any fixed
$a>0$. On that scale diffusion during the crossing changes
the weight of a surviving cosine. The correction uses the
following coefficients at the crossing. Write $[b^i]$ for
the coefficient in the Taylor expansion at zero and put
\[
 \begin{aligned}
 a_\diamond&=r''(0)-f_{v\ep}(0,0,0),&
 b_\diamond&=\tfrac12[b]f_{vv}(r(b),b,0),&
 c_\diamond&=[b^2]f_u(r(b),b,0).
 \end{aligned}
\]
With $\mathcal P(t)=(a_\diamond+b_\diamond)t+
c_\diamond(t^3/3+t/2)$, define $\mathcal H_q e_k=\ell_k e_k$
by the positive square roots in
\begin{equation}\label{e:thermal}
 n=\lfloor j\rfloor,\qquad
 \ell_k^2=
 \begin{cases}
   \exp((q\lambda_k)^2)(1+q\mathcal P(q\lambda_k)),&1\le k\le n,\\
   1,&\text{otherwise}.
 \end{cases}
\end{equation}
For $qj^{\sigma-1}\to0$ the term $q\mathcal P$ may be omitted.
For the reduced sign take all $\ell_k=1$.
The multiplier of the linearized slow equation from $-d$ to
zero is $\ta_k=H_0(0)e^{-\tau\lambda_k}/H_0(-d)$ for $k\ge1$.
Use the following quantities with $j$ from \eqref{e:range},
\begin{equation}\label{e:integer}
 \begin{aligned}
 D_n&=\Big(2\sum_{k>n}m_k^{-h}\Big)^{1/2},
 & C_n&=\sqrt2\,m_n^{-h/2}/D_n,\\
 c_n&=Q_* m_n^{h/2}/(\ell_n\ta_n),&
 p_*&=\frac{R C_n}{c_n\sqrt{1+C_n^2}} .
 \end{aligned}
\end{equation}
Mode $n$ may carry an absolute coefficient $p Q_*/\ell_n$
at $b=0$. In units of $Q_*$ the radius remaining for the
other weighted modes is $\beta(p)=\sqrt{1-p^2}$ for $0\le p\le1$.
For $p\ge0$ set
\begin{equation}\label{e:budget}
 \begin{aligned}
 t(p)&=c_n\min(p,p_*),&
 W(p)&=D_n\big(C_n t(p)+\sqrt{R^2-t(p)^2}\big),\\
 E(p)&=a_1W(p)^{-\nu},&
 A_N(p)&=R_N e^{-E(p)}/(Q_* E(p)).
 \end{aligned}
\end{equation}
Here $W(p)$ is the maximum of the indicated expression over
$0\le t\le\min(R,c_n p)$. Define three maxima over $0\le p\le1$,
\begin{equation}\label{e:max}
 \begin{aligned}
 G&=\max_p\{\beta(p)A_N(p)+A_N(p)^2\},\\
 O_*&=\max_p\min\{\beta(p)^2,\beta(p)A_N(p)\},\\
 T&=\max_p\beta(p)m_n^{-x p^2/\ell_n^2}A_N(p).
 \end{aligned}
\end{equation}
We can restrict all three to $p\le p_*$. Only the equilibrium
rule incurs the additional error
\begin{equation}\label{e:memory}
                  K_N=q^{-1} e^{-S(-d)/\ep}M^{-h}.
\end{equation}
Write $\ind_{\stat}$ for its indicator.

\begin{theorem}\label{t:flat}
Assume \eqref{e:flat}. For the two decisions in (1) and (2)
assume also
\begin{equation}\label{e:flatmargin}
 \limsup_{q\downarrow0}
   \frac{E(0)}{\log(1/Q_*)+\log(x/m)}<1 .
\end{equation}
\begin{enumerate}
\item For the actual contact decision the necessary and sufficient
conditions for direct Galerkin prediction and for the existence
of a predictor are respectively
\begin{equation}\label{e:flatbinary}
        G+\ind_{\stat}K_N/x=o(m/x),\qquad
        O_*+\ind_{\stat}K_N/x=o(m/x).
\end{equation}
\item For the reduced sign use $x=\mu-1$, $m=x$ in
\eqref{e:flatbinary} and omit the $K_N$ terms.
\item For every $\sigma>0$, without \eqref{e:flatmargin},
the optimal and direct worst errors for $\J_B$ both have order
\begin{equation}\label{e:flatpath}
                    \min\{1,(xT+\ind_{\stat}K_N)/w_B\}.
\end{equation}
For the path from $b_0$ in $X^h$ add
$\ind_{\stat} q e^{S(b_0)/\ep} K_N$ to \eqref{e:flatpath}.
For the path from entry in $X^s$, $0\le s\le h$, add
$N^{s-h}$ to \eqref{e:flatpath}.
\end{enumerate}
\end{theorem}

If $x\ge q^{C_1}$, all the $\ell_k$ in Theorem~\ref{t:flat}
may be replaced by one. Indeed $qj^2$ then decays faster than
every power of $1/j$, and $c_n=O(j^h)$. Thus this change costs
$o(1)$ in $E(p)$ uniformly by \eqref{e:budget}, and all
three maxima change by relative $o(1)$.
More generally the $q\mathcal P$ term alone changes $E(p)$
by $O(qj^{\sigma-1})$. Indeed $t(p)=O(j^{-1/2})$ changes
by at most $O(qj^{-1/2})$ by the cap in \eqref{e:budget},
and $C_n=O(j^{-1/2})$. Its cost in $\log(m_n^{-x p^2/\ell_n^2})$
is $O(q\log j)$. This proves the simplification stated
after \eqref{e:thermal}.
By integral comparison, \eqref{e:flatmargin} holds for every
margin when $0<\sigma<2$, or when
\begin{equation}\label{e:border}
 \sigma=2,\qquad
 c_{\rm f}:=\frac{a_1}{\lambda_1\tau}
 \left(R\lambda_1^{-h/2}\sqrt{\frac{2}{2h-1}}\right)^{-\nu}<1 .
\end{equation}
For larger $\sigma$ the same test applies to sufficiently
small margins, for instance when $\log(x/m)\gg j^\sigma$
in the sense of a diverging ratio.

For either reaction class no finite rank schedule suffices for the
actual decision without a margin at an admissible positive $x$. Indeed one can
choose $m>0$ small enough to violate the necessary condition,
with \eqref{e:flatmargin} in the flat case. At
$x=0$ the minimizing entrance and its perturbation by a nonzero
omitted slow cosine give the same observations and opposite answers,
by strict minimality. At $x<0$ the decision is always false.
Section~\ref{s:selection} gives the transfer for $\stat$ to
selected locally invariant manifolds at positive tolerances.

\subsection{A separation at parameter one}
We give a sequence on which $G$ stays large and $O_*$ tends to
zero. The geometry of the two maxima is illustrated in
Figure~\ref{fig:margin}. Here $z$ is the norm in the other modes,
in units of $Q_*$. The shading denotes $|1-p^2-z^2|\le0.36$.
For $0\le p\le1$ the maximum of $1-p^2-z^2$ over $z\ge0$
is $1-p^2$, which vanishes at $p=1$.
In direct Galerkin prediction only the true PDE input must meet
the margin.

\begin{figure}
\centering
\begin{tikzpicture}[x=3.18cm,y=2.60cm,>=Stealth,
  every node/.style={font=\small},line cap=round]
\foreach \du/\p/\zlow/\zhigh/\captext in
  {0/.60/.35/1.09/{Two separated completions},
   2.15/.965/.18/.78/{Only the PDE input separated}}{
 \begin{scope}[shift={(\du,0)}]
  \fill[lake!10] (.8,0) arc[start angle=0,end angle=90,radius=.8]
       -- (0,{sqrt(1.36)}) arc[start angle=90,end angle=0,radius={sqrt(1.36)}] -- cycle;
  \foreach \r in {.8,1.166190379} \draw[lake,densely dashed]
                    (\r,0) arc[start angle=0,end angle=90,radius=\r];
  \draw[slate,thick] (1,0) arc[start angle=0,end angle=90,radius=1];
  \draw[->] (0,0)--(1.35,0) node[right] {$p$};
  \draw[->] (0,0)--(0,1.4) node[above] {$z$};
  \draw[slate,densely dotted] (\p,0)--(\p,\zlow);
  \draw[rust,line width=1pt,->] (\p,\zlow)--(\p,\zhigh);
  \fill[rust] (\p,\zlow) circle[radius=1.7pt];
  \fill[rust] (\p,\zhigh) circle[radius=1.7pt];
  \node[below] at (.68,-.10) {\captext};
 \end{scope}
}
\node[anchor=west,slate] at (.025,.50) {$z=\beta(p)$};
\draw[slate,->,thin] (.29,.59) -- (.38,.91);
\node[anchor=east,rust] at (2.15+.69,.18) {projection};
\draw[rust,thin] (2.15+.70,.18)--(2.15+.94,.18);
\node[anchor=west,rust] at (2.15+1.01,.81) {PDE};
\end{tikzpicture}
\caption{Two-sided and one-sided constraints in the variance test.}
\label{fig:margin}
\end{figure}

Uniformly in $p$, $E(p)\asymp j^\sigma$ and $C_n^2\sim(2h-1)/n$
by integral comparison. For $s=\min(p/p_*,1)$ we have
\begin{equation}\label{e:round}
 E(p)=E(0)\big(1-\nu C_n^2(s-s^2/2)+O(n^{-2})\big).
\end{equation}
When $\sigma\le1$, \eqref{e:round} gives $A_N(p)\asymp A_N(0)$
uniformly. Since $O_*\ge\min(1,A_N(0))$ at $p=0$ and
$G\lesssim A_N(0)+A_N(0)^2$, both tests in \eqref{e:flatbinary}
are equivalent to
\[
                   A_N(0)+\ind_{\stat}K_N/x=o(m/x).
\]
For the reduced sign take $\ell_k=1$, $m=x=\mu-1$ and omit $K_N$.

For $1<\sigma<2$, or under \eqref{e:border}, use $H^u=\ep g+\ep^2$ and $\fixed$ or
$\stat$. At $\mu=1$, $y=\rho$ we have $x=\ep+O(w_B)$ as
in \eqref{e:analytic}. Take successively large integers $n$ and set
\begin{equation}\label{e:gap}
 q^2=\frac{\ta_n R C_n}{2m_n^{h/2}\sqrt{1+C_n^2}},
                         \qquad A_N(1)\sim1 .
\end{equation}
Indeed $\log(1/Q_*)=\tau\lambda_n+(h+1/2)\log n+O(1)$,
so the floor in \eqref{e:thermal} is $n$ and $p_*=2+o(1)$.
The ranks exist because $\limsup E(0)/\log(1/Q_*)<1$
and $R_{N+1}/R_N\to1$. Differentiating \eqref{e:budget} gives
$(\log A_N)'(p)\asymp L_*:=n^{\sigma-1}$ on $[0,1]$.
Consequently
\[
                G\asymp1,\qquad O_*\asymp\log(L_*)/L_*\to0 .
\]
For the lower bound take $1-p$ a small positive multiple of
$\log(L_*)/L_*$. For the upper bound split at a large multiple.
The term $K_N/x$ is negligible. This proves the separation
claimed in the introduction, subject to Theorem~\ref{t:flat}.

\subsection{An exponential distance at parameter one}
The factor in \eqref{e:thermal} can change both rank tests.
Keep $1<\sigma<2$, $y=\rho$, $\mu=1$ and $\fixed$ or
$\stat$. Use the smooth reaction
\[
            H^u=\ep g+\ep e^{-1/q}
\]
with its smooth extension at $\ep=0$. Again $u=v$ gives
the homogeneous center, now $1-e^{-1/q}$. Hence
$x=e^{-1/q}+O(w_B)$. Choose the unique $q>0$ satisfying
\[
 q e^{-1/(2q)}=
   \frac{\ta_n R C_n}{2m_n^{h/2}\sqrt{1+C_n^2}}
\]
for each large integer $n$. The left side increases
strictly from zero. As in \eqref{e:gap}, the resulting
floor is $n$, and
\[
 q\lambda_n\to1/(2\tau),\qquad
 \ell_n\to\exp(1/(8\tau^2)).
\]
Write $\widetilde E,\widetilde p_*$ for the expressions
computed by replacing $\ell_n$ by one. Then
$\widetilde p_*\to2$ whereas $p_*\to2\exp(1/(8\tau^2))$.
Since $s-s^2/2$ is increasing on $[0,1)$,
\eqref{e:round} gives $E(1)-\widetilde E(1)\asymp n^{\sigma-1}$,
also with $\widetilde E(1)$ replaced by $\widetilde E(p_0)$
for a fixed $p_0<1$ sufficiently close to one. Take ranks
with
\[
 \log R_N=\log Q_*+\tfrac12(E(1)+\widetilde E(1))+o(1).
\]
More precisely choose $p_0$ so close to one that
$\widetilde E(p_0)-\widetilde E(1)\le
(E(1)-\widetilde E(1))/4$ for large $n$.
Then $A_N(1)\to0$ and the true direct test succeeds at
$m=x$. Replacing $\ell_n$ by one would give
$\widetilde A_N(p_0)\to\infty$ and reject even the
optimal test. This remains so after multiplying $N$
by any fixed constant.

Even the term $q\mathcal P$ can matter for smaller
margins. Take $3<\sigma<4$, add $u^2(u-v)$ to this
$H^u$, and retain the same $q$ sequence. Now $r(b)=b$
and $\mathcal P(t)=t^3/3+t/2$, with the same homogeneous
center. Let $E_{\rm G}$ use only the Gaussian in
\eqref{e:thermal}. Then
\[
                 E(1)-E_{\rm G}(1)\asymp q j^{\sigma-1}\to\infty .
\]
Indeed omitting the positive correction increases $t(1)$
by order $qj^{-1/2}$, and the logarithmic derivative
of $W$ in $t$ is positive of order $j^{-1/2}$ throughout
this change since both values of $p_*$ stay separated
above one. Put $u_0=m/x=e^{-2E(0)}$ and take
\[
 \log R_N=\log(Q_* u_0)+\tfrac12(E(1)+E_{\rm G}(1))+o(1).
\]
These ranks exist since $E(0)\to\infty$ and consecutive
ratios tend to one. Here \eqref{e:flatmargin} holds,
$K_N/x=o(u_0)$ by \eqref{e:wider}, and $A_N(1)=o(u_0)$.
With just the Gaussian, $A_N(1)/u_0$ would grow faster
than any power of $j$, since $qj^2$ tends to a positive
constant. This persists at $p=1-j^{1-\sigma}$ by
differentiating \eqref{e:budget}. There $\beta(p)^2$
also dominates $u_0$. Both simplified tests would
therefore reject ranks for which direct prediction works.

\section{Passage through the change of stability}\label{s:orbits}
We derive the passage criterion before estimating the effect of
projection. The mean of the fast field loses its spectral gap
at the crossing. The gap on its orthogonal complement remains
positive at every rank. We write
\[
 U=Qu,\quad V=Qv,\quad \mathcal W=(U,V),\quad
 H=1+\av{g(u,v,\ep)},\qquad \|z\|=\nn z0 .
\]
Norms on pairs are sums. In the mean coordinate $b$, primes
denote $\dd/\dd b$ and
\begin{equation}\label{e:clock}
 \theta'=H^{-1},\qquad
 \ep u'=(\Delta u+P f+\ep\mu)/H,\qquad
 v'=(\Delta v+1+P g)/H .
\end{equation}

\subsection{The elliptic root and tracking}
We record the estimates behind the use of \eqref{e:clock}.
On $Q$, the heat operator from $X^i$ to $X^{i+\alpha}$ has
norm at most $C_\alpha(1+t^{-\alpha/2})e^{-\lambda_1 t/2}$
for $t>0$, by the Fourier multipliers. On the full space add
the constant projection. Multiplication by $z\in X^h$ has
norm $O(\nn zh)$ on $X^i$, $|i|\le h$, by the product rule
and the one-dimensional $X^1$ embedding, interpolation and
duality. Also $\|z\|_\infty^2\lesssim\|z\|\nn z1$ and
$L^1\subset X^{-1}$. For integer orders $h+k$ we use the
product bound by
$C(\nn z{h+k}\nn wh+\nn zh\nn w{h+k})$.
It follows by placing the large weight on the larger index
in the Fourier convolution. For a smooth composition on a
bounded $X^h$ ball the corresponding bound is
$C_k(1+\nn z{h+k})$. Indeed, in a differentiated product
of total order $h+k$, place a factor of largest order in
$L^2$, the rest in $L^\infty$ using one more derivative,
and interpolate between $h$ and $h+k$. The sum of interpolation
exponents is at most one. These estimates hold with $P$
on the output.

For fixed $\ep>0$ the heat integral equations are contractions
on short time intervals in $X^h$, also after differentiating
with respect to the data and parameter. While $|a|\le3d$,
$-d\le b\le2d$, and $\nn{\mathcal W}h$ is small compared
with $d$, both nonconstant reactions have $X^h$ norm at most
$Cd\nn{\mathcal W}h$, by subtraction at the means.
The gap in each field in its own time gives by absorption
$\sup\nn{\mathcal W}h\lesssim\nn{\mathcal W_{\rm in}}h$.
Thus $1/2<H<2$, $b_\theta=H$ and $\|v_\theta\|\le C$.
At $a=\pm3d$ one has $\dot a\ge c d^2$ by \eqref{e:orders},
where the dot is a fast time derivative. The lower face is
inward and the upper face transverse. Taking the entrance
radii small proves continuation to the stop. At any fixed
positive slow distance from entry, one heat gain of one
derivative at a time on successively shorter strips gives
bounds in every fixed spatial norm. Use a fast interval of
length one for $u$, a fixed slow interval for $v$.
All these arguments apply to the mild PDE itself.

To justify the entrance and the reduction, put $R_v=\|v\|$
for $\nn vh\le C_*d$. At fixed $a$ solve
$Y=(-\Delta)^{-1}QP f(a+Y,v,0)$ by contraction in a small
$QX^2$ ball. The inverse gains two orders. By subtraction at
constant $v$, and differentiation,
\[
 \nn Y2\lesssim(a^2+\|v\|_\infty)\|V\|,\qquad
 \nn{Y_a}2\lesssim\|V\|,\qquad \|D_vY\|_{X^0\to X^2}\lesssim1 .
\]
Consequently $J(a,v)=\av{f(a+Y,v,0)}$ satisfies
\[
 \begin{split}
 J&=a^2-R_v^2+O((|a|+\nn v1)(a^2+R_v^2)),\\
 J_a&=2a+O(a^2+R_v^2),\qquad
 \|D_v J\|_{X^0\to\R}\lesssim R_v+|a|.
 \end{split}
\]
The negative root for $R_v>0$ exists by sign change and is
unique by the derivative estimate. It gives
\begin{equation}\label{e:elliptic}
 \|\Us_P(v)+R_v\|_\infty\lesssim \nn v1 R_v,\quad
 \nn{Q\Us_P(v)}2\lesssim d\|V\|,\quad
 f_u(\Us_P(v),v,0)\le-c R_v ,
\end{equation}
using $\|v\|_\infty^2\lesssim \nn v1 R_v$. The differential
is bounded $X^0\to X^2$ and $X^h\to X^{h+2}$, the latter by
successive elliptic gains. Integration on segments, splitting
at zero, gives Lipschitz bounds. Away from zero the map is
smooth. This proves the required smallness at entry and
well-posedness of \eqref{e:reduced}, with the same slow
bounds and smoothing by the elliptic estimates.

A nonconstant reduced input has $\Zr_P\ne0$. In fact
$z=Q\vr$ satisfies $z_\theta=-\mathcal L z+F$,
$\mathcal L=-\Delta$, $\|F\|\le C\|z\|$. Until a zero, the
quotient $D_z=\av{z\mathcal L z}/\|z\|^2$ satisfies
\begin{equation}\label{e:quotient}
 \partial_\theta D_z=
 2\frac{-\|(\mathcal L-D_z)z\|^2+\av{((\mathcal L-D_z)z) F}}
          {\|z\|^2}\le C,\qquad
 \partial_\theta\log\|z\|\ge-D_z-C .
\end{equation}
This excludes a first zero. In particular on bands
$\|Pw_0\|=o(1)$, since otherwise $D_z(0)$ stays bounded on
a subsequence. Hence on every interior strip
$\mathcal W=o(1)$ in every fixed spatial order on bands.
Indeed the fast initial transient on $Q$ has slow integral
$O(\ep)$ and the remaining fast convolution has norm $O(d)$
on the running supremum of $\|V\|$. Slow Gronwall and
interpolation give the assertion.

For the actual equation set $E_u=\|u-\Us_P(v)\|$. Where
$R_v>0$, testing the difference equation and using
\eqref{e:elliptic} gives
\[
 \ep D^+_\theta E_u\le-c R_v E_u+C E_u^2+C\ep .
\]
Here $\|\partial_\theta\Us_P(v)\|\le C$, and for
$z=u-\Us_P(v)$ we used
$\av{|z|^3}\le\|\grad z\|^2/2+C\|z\|^3$ for small $\|z\|$,
by the supremum estimate and Young's inequality.
On the interval from entry where $R_v\ge K q$,
with $E_u(0)$ denoting the initial error at $\theta=0$,
\begin{equation}\label{e:track}
 E_u\le C_3\ep/R_v+
             E_u(0)\exp\left(-c_3\ep^{-1}\int_0^\theta R_v\dd l\right).
\end{equation}
Indeed $|\partial_\theta R_v|\le C$, so the first summand
has derivative times $\ep$ bounded by $C C_3\ep/K^2$.
Choose $c_3<c/2$, $C_3$ large, then $K$ large.
The exponential stays small relative to $R_v$ since
$c_3 R_v/\ep>C/R_v$ there. This proves the barrier and
also permits a restart with small relative error.
On fixed strips away from $b=0$, an $O(\ep)$ bound improves
to $O(\ep)$ in $X^h$ on shorter strips by successive fast
heat gains applied to the difference equation. Its forcing
is $O(\ep)$ there in every fixed order by elliptic
differentiation. In particular incoming slow velocities
are bounded on interior negative strips in every fixed order.

Up to $b=-Kq$ we may integrate \eqref{e:track} using
$R_v\ge|b|$. Slow Gronwall first at common $\theta$, then
the bounded slow velocity and positive mean speed, give
\begin{equation}\label{e:slow}
                \|v(b)-\vr(b)\|\lesssim\ep(1+|\log q|).
\end{equation}
A second consequence of the fast gap, valid on every
interior strip, is
\begin{equation}\label{e:gapfast}
                     \|U(b)\|\lesssim d\|V(b)\|+O(\ep).
\end{equation}
Indeed the heat estimate for $U$ after absorbing $Cd\|U\|$
has an exponentially decreasing kernel in fast time. Within
it we use $\|V(t-l)\|\le\|V(t)\|+C\ep l$.

\subsection{Riccati passage and the shape of a contact}
The tracking estimate remains valid through zero if the surviving
slow fluctuation is much larger than $q$. Otherwise the fast mean
has a scalar limit on the scale $b=qs$.

\begin{proof}[Proof of Theorem~\ref{t:passage}\,(1)]
Consider arbitrary sequences of data and ranks and pass to a
subsequence on which $\mu$ and $\|\Zr_P\|/q$ have limits.
If the latter limit is infinite, \eqref{e:slow} and the
bounded slow velocity give $\|V(-Kq)\|\sim\|\Zr_P\|$.
While $|b|\le Kq$ this norm stays much larger than $Kq$.
Elsewhere $R_v\ge|b|$, so \eqref{e:track} continues through
zero and proves tracking on positive strips.

Otherwise set $\Lambda=\lim(\mu-\|\Zr_P\|^2/q^2)$.
On bounded $s$ intervals with $a/q$ bounded, starting at
any sufficiently large fixed negative $s=-K$,
\[
              V(qs)=\Zr_P+o_{X^0}(q),\qquad
              U(qs)=o_{X^0}(q).
\]
Indeed the fluctuation velocities $V'$ and $(Q\vr)'$ tend
to zero there by the interior bounds and interpolation.
Use \eqref{e:slow} at $-Kq$. For $U$ the coefficient of
$\|V\|$ in \eqref{e:gapfast} tends to zero because $f_v$
does, also on a preceding interval of length $q$ in $b$,
by \eqref{e:track}. The mean equation now gives the limiting
problem for $R(s)=\lim a(qs)/q$,
\begin{equation}\label{e:ric}
             R'=R^2-s^2+\Lambda,\qquad R-s=O(1/|s|)
                                         \quad(s\to-\infty).
\end{equation}
In fact at $-K$ the error from $-K$ is $O(1/K)+o(1)$ by
\eqref{e:track}, \eqref{e:elliptic} and $\|V\|=O(q)$.
For $x=R-s$ the integral
\[
          x(s)=\int_{-\infty}^s e^{s^2-l^2}
                         (x(l)^2+\Lambda-1)\dd l
\]
is contractive in a fixed large ball for $\sup |sx(s)|$
sufficiently far to the left. Thus the limit is unique.
One obtains convergence first by compactness on the negative
half-line where \eqref{e:track} applies, then by continuous
dependence up to any compact interval before the first pole.
In this last step one may stop where $|a/q|$ first exceeds
a bound strictly above that of the limiting solution.

For $\Lambda=1$ we have $R=s$. Otherwise $x$ has the sign of
$\Lambda-1$ by its asymptotic $(\Lambda-1)/(2|s|)$ at the
left and its derivative at zeros. If $\Lambda>1$ a pole
occurs since $x'\ge x^2+\Lambda-1$ for $s\ge0$ while the
solution exists. Starting at $a=A_0q$ near the pole, with
$A_0$ large, $\dot a\ge c a^2$ up to $\rho$ as long as $s$
changes by at most one. Indeed $b,V=O(q)$ in absolute value
or $X^0$ there, $U=O_{X^0}(q)$ by \eqref{e:gapfast}, and
the higher terms in the mean are bounded by
$O(d)(a^2+b^2+\|\mathcal W\|^2)+O(\ep)$. The remaining
change in $s$ is $O(1/A_0)$, proving the hit.

If $\Lambda<1$ the solution has no pole, by $R<s$ and the
positive derivative at sufficiently negative $R$ on bounded
intervals. It enters $R\le s/2$ for large positive $s$,
since otherwise $x'\le(3s/2)x+\Lambda-1$. In $|R|\le s/2$
we have $R'\le-s^2/2$ there. Below $-s/2$ the equation
$(R+s)'=(R-s)(R+s)+\Lambda+1$ gives $R=-s+O(1/s)$.
At $b=Kq$ with $K$ sufficiently large, \eqref{e:track}
can therefore be restarted with small relative error.
This proves the two margin assertions.
\end{proof}

For a fixed bounded band both alternatives occur as $\mu$
varies in the enlarged interval. By continuous dependence
and transversality at $\rho$, the stopped mean is continuous.
It attains each $0\le y<\rho$ at $B$. The set of parameters
giving a hit of $\rho$ by $B$ is closed. Its first point
gives a hit at $B$, since a transverse hit before $B$ persists
on an open parameter interval. We call solutions reaching
$a(B)=y$ without an earlier hit contacts, including the
simultaneous hit at $y=\rho$. We also use the contact defining
the center at $2d$. Write $b_e$ for the prescribed terminal
section, either $B$ or $2d$. We now derive uniform estimates
for every such solution before proving uniqueness.

\begin{lemma}\label{l:shape}
At any contact on a band,
$\mu=1+\|\Zr_P/q\|^2+o(1)$ and $a(qs)/q\to s$ locally
uniformly. On every interior interval $[b_1,b_e]$, $b_1<0$,
\begin{equation}\label{e:shape}
 \begin{aligned}
 \|\mathcal W(b)\|&\lesssim q+(-b)_+,\qquad
  \|\mathcal W(b)\|\lesssim q+|b|^{3/2}\quad(b\le0),\\
 a(b)&\le-c|b|\quad(b\le-Kq),\\
 |a(b)-r(b)|&\lesssim \ep/b+e^{-c(b_e-b)/\ep}\quad(Kq\le b\le b_e).
 \end{aligned}
\end{equation}
The estimate $a\le-c|b|$ extends to entry.
For $-Kq\le b\le b_e$ one has
$\|\Delta U+QP f\|\lesssim q$.
\end{lemma}
\begin{proof}
The leading parameter and inner limit follow from
Theorem~\ref{t:passage}\,(1) and \eqref{e:ric}, since each
fixed margin precludes contact. The negative mean bound
follows from \eqref{e:track}. For $b\le0$ the bounded
velocity and \eqref{e:gapfast} first give $O(q+|b|)$.
Interpolation with the interior $X^4$ bound gives
$\|V'\|\lesssim(q+|b|)^{1/2}$ and hence the improvement.
From $b=0$ use fast convolution and slow Gronwall for
$\mathcal W$. For the last assertion differentiate the
fast $Q$ equation in physical time. The coefficient of
$\dot U$ besides $\Delta$ is $O(d)$ and the source is
bounded in $X^0$ by $C(\|\mathcal W\||\dot a|+\ep)$.
Starting at $-(K+1)q$ and using the gap gives the bound.

At $a=0$, $b\ge Kq$, the fast mean velocity is strictly
negative for $K$ large by $\|\mathcal W\|\lesssim q$.
Thus $a$ stays nonnegative from $Kq$ to $b_e$.
Subtract $r$ in \eqref{e:clock}. The divided derivative of
$f(a,b,0)$ between $r$ and $a\ge0$ is at least $cb$,
and the residual after division by $H$ is $O(\ep)$ in
the equation for $\ep(a-r)'$. Backward integration gives
the last line of \eqref{e:shape} since
$b_e^2-b^2\ge b_e(b_e-b)$.
\end{proof}

\section{Contact parameters and their sensitivity}\label{s:comparison}
We compare trajectories at equal slow mean. A prescribed terminal value
gives a well-conditioned comparison of the two parameters.
Inverting that comparison to find the terminal value costs
an exponential factor and, for some data, a frequency-dependent
correction.

\subsection{A weighted identity at a common level}
Consider two contacts at the same $b_e,y$, possibly at different
ranks. Write $\delta$ for first minus second, $F=f-\ep a_2'g$
and
\begin{equation}\label{e:weight}
 \begin{aligned}
 A_{12}&=H_1^{-1}\int_0^1
      \av{F_u(a_2+t\delta a+U_1,b+V_1,\ep)}\dd t,\qquad
 \omega(b)=\exp\left(-\ep^{-1}\int_0^b A_{12}(l)\dd l\right),\\
 D_{12}&=\av{F(a_2+U_1,b+V_1,\ep)-F(a_2+U_2,b+V_2,\ep)} .
 \end{aligned}
\end{equation}
In the definition of $F$, $a_2'$ is held fixed when taking
field derivatives. Subtraction in \eqref{e:clock} gives for
$-d\le b_1<b_e$
\begin{equation}\label{e:pair}
 \delta\mu\int_{b_1}^{b_e}\frac{\omega}{H_1}\dd b
  =-\omega(b_1)\delta a(b_1)
    -\ep^{-1}\int_{b_1}^{b_e}\frac{\omega}{H_1}D_{12}\dd b .
\end{equation}
Since $\ep |a_2'|\lesssim d^2$, Taylor expansion after
subtraction of linear terms gives
\begin{equation}\label{e:quadratic}
 D_{12}=\delta(\|U\|^2-\|V\|^2)+
        O(d)(\|\mathcal W_1\|+\|\mathcal W_2\|)\|\delta\mathcal W\|.
\end{equation}
The coefficient $O(d)$ is bounded by a positive power of $q$
for $|b|\le 2q^{3/4}$ by \eqref{e:shape}, interpolation and
the mean equation.

We shall also use the weights for a differential of the
trajectory. In either case Lemma~\ref{l:shape} implies
\begin{equation}\label{e:gauss}
 0<\omega(b)\lesssim e^{-c b^2/\ep},\qquad
 \omega(qs)\longrightarrow e^{-s^2},\qquad
 \int_{b_1}^{b_e}\omega/H_1\dd b\sim q\sqrt\pi
\end{equation}
for fixed $b_1<0$. Indeed $A_{12}\le-c|b|$ on $b\le-Kq$,
$A_{12}(qs)/q\to2s$ on compact sets and
$A_{12}\ge cb-Ce^{-c(b_e-b)/\ep}$ on $b\ge Kq$,
increasing $K$ if needed. On the incoming interval use
$F_u=2u+O(u^2+v^2+\ep+\ep |a_2'|\,|g_u|)$,
\eqref{e:shape} and small radii near entry. On the positive
side the last exponential costs a bounded factor in the kernel.
More generally the forward kernel on the negative side and
backward kernel on the positive side, from $l$ to $b$ with
$|l|\ge|b|$ on the same side, are at most
$C\exp[-c(l^2-b^2)/\ep]$.

For comparison with the designated homogeneous entrance in
Theorem~\ref{t:passage}, write $\mathfrak d=a^0_{\rm in}-a_{\rm in}$.
It is zero for $\fixed$, equals $r_f-\av\xi$ for $\fast$, and
satisfies $\mathfrak d\asymp d^{-1}\|Pw_0\|^2$ for $\stat$.
Indeed \eqref{e:elliptic} and the averaged elliptic equation
give $f(a_{\rm in},-d,0)=(1+O(d))\|Pw_0\|^2$ for $\stat$.
Thus $\|U_{\rm in}\|^2\le C d^3\mathfrak d$ for $\stat$,
and $\|U_{\rm in}\|^2\le2r_f\mathfrak d$ for $\fast$.
Both hold with respect to the projected inputs.

The fast $Q$ estimate gives
\[
 \int_{-d}^{b_e}\omega\|U\|^2\dd b
 \le C\ep\omega(-d)\|U_{\rm in}\|^2+
                  Cd^2\int_{-d}^{b_e}\omega\|V\|^2\dd b .
\]
Indeed $|\partial_t\log\omega|\le Cd$ in physical time, so
multiplication by $\sqrt{\omega}$ preserves an integrable
fast kernel with uniform gap. Using \eqref{e:pair}--\eqref{e:gauss}
and absorbing these terms proves
\begin{equation}\label{e:energy}
 q(\mu-\mua)\asymp \omega(-d)\mathfrak d+
               \ep^{-1}\int_{-d}^{b_e}\omega\|\mathcal W\|^2\dd b .
\end{equation}
Here $\mua$ is the contact $\mua_y(B)$ or $\mua_{\rm c}$ of
Theorem~\ref{t:passage}\,(2) for the same prescription, with
$P\xi=r_f$ in case $\fast$.
This implies uniqueness at that entrance and strict minimality,
including equality only for the indicated data. Moreover
$\mua=1+O(q)$. To see this subtract $r$ in the homogeneous
equation and use the divided derivative of
$f-\ep r'g$ in $a$, with the same kernel bounds. The source
in addition to $\ep(\mua-1)$ is $O(\ep(|b|+\ep))$ by
\eqref{e:orders}, and both boundary terms are exponentially small.

We need an estimate relative to a small excess, even when
the data used to tune the contact depend on $q$.
\begin{lemma}\label{l:relative}
At a contact let $\Zh=V(0)$ in the mean coordinate, and use
\eqref{e:range}. If either $\mu-\mua=O(x)$ or
$\|\Zh\|=O(Q_*)$, then, for some $\delta_0>0$,
\begin{equation}\label{e:rel}
 \sup_{|b|\le q^{3/4}}\big(\|V(b)-\Zh\|+\|U(b)\|\big)
        \lesssim q^{\delta_0} Q_*,
 \qquad
 \frac{\mu-\mua}{x}=\|\Zh/Q_*\|^2+O(q^{\delta_0}) .
\end{equation}
For bounded fast entrances in the same small neighborhood
the second hypothesis suffices without minimality.
\end{lemma}
\begin{proof}
There is a point of $[-q,0]$ with $\|V\|=O(Q_*)$ by
\eqref{e:energy}, or by hypothesis. On any fixed interior
strip, $\|\Delta V\|\lesssim_\eta\|V\|^{1-\eta}$ for every
$0<\eta<1$ by interpolation. Put $r_q=q^{3/4}$ and
$L_k=\sup_{|b|\le kr_q}\|V(b)\|$. For fixed $k\ge2$ the
fast gap bounds $\|U\|$ there by $C L_{k+1}+Ce^{-c r_q/\ep}$.
Integration from the chosen point gives
$L_k\le C_k(Q_*+r_q L_{k+1}^{1-\eta}+e^{-c r_q/\ep})$.
Choose $\eta$ so small that
$r_q Q_*^{-\eta}\le q^{1/2}$, then iterate from a sufficiently
large fixed $k$. At each step a bound $O(q^\alpha)$ for
$L_{k+1}$ with $q^\alpha\ge Q_*$ improves to
$O(Q_*+q^{\alpha+1/2})$. Thus $L_3=O(Q_*)$.
Integration gives the variation bound, and the fast convolution
gains a positive power because $f_v$ is small of that order
on $|b|\le 2r_q$. Now \eqref{e:quadratic} against the
homogeneous solution is $-\|\Zh\|^2+O(q^{\delta_0} Q_*^2)$
on $|b|\le r_q$. In \eqref{e:pair} the same positive integral
occurs on both sides and the Gaussian tails are negligible
relative to every power of $q$. This proves \eqref{e:rel}.
\end{proof}

\subsection{A comparison with prescribed terminal mean}
The next lemma transfers an error on a regular incoming strip to
a difference of contact parameters. We state the spatial norms
explicitly since the error may be much smaller than any power
of $\ep$.

\begin{lemma}\label{l:transfer}
Let $b_1\in(-d,0)$ be fixed. Suppose that two inputs on bands,
at the same parameter of one of their contacts, differ at $b_1$
by $O(u_*)$ in the fields in every fixed spatial order.
They have the same terminal prescription. For different ranks
assume that omissions in the interior equations are $o(q^k u_*)$
in every fixed order for each fixed $k$. At the respective
contact parameters,
\begin{equation}\label{e:boundpair}
 q|\delta\mu|+\sup_{[b_1,b_e]}
 \left(|\delta a|+\nn{\delta\mathcal W}i\right)\lesssim_i u_* .
\end{equation}
If one contact satisfies the hypotheses of Lemma~\ref{l:relative}
and $u_*=O(Q_*)$, then with $\zeta_i=\Zh_i/Q_*$,
\begin{equation}\label{e:pairrelative}
 \frac{\delta\mu}x=\|\zeta_1\|^2-\|\zeta_2\|^2+
                        O(q^{\delta_0}u_*/Q_*).
\end{equation}
We allow a decrease of $\delta_0$. For each fixed $k\ge1$ retained in both systems,
\begin{equation}\label{e:transport}
 \begin{aligned}
 \delta\Zh_k&=\Tr_k(0,b_1)\,\delta V_k(b_1)+o(u_*),\\
 \Tr_k(b,z)&=\exp\int_z^b
   \frac{-\lambda_k+g_v+g_u f_v/(\lambda_k-f_u)}
         {1+g}\dd l,\qquad (u,v,\ep)=(r(l),l,0),
 \end{aligned}
\end{equation}
where on the right we can use the common parameter.
\end{lemma}
\begin{proof}
On a regular negative strip a change of parameter costs
$O(\ep|\delta\mu|)$ in both fields at $b_1$.
In fact at common time the fast equation for the variation
has negative potential bounded away from zero by tracking and
the small radii. Stable integration and slow Gronwall give
the bound in $X^0$, then heat gains give every fixed order
in the interior. The clock change uses bounded slow velocities.
Here and below the negative rate on a fixed negative strip
follows also for $b_1$ close to zero from \eqref{e:elliptic}
and interpolation in \eqref{e:track}.

Let $D_a,D_W$ be the suprema of $|\delta a|$ and
$\|\delta\mathcal W\|$ on $[b_1,b_e]$. We first have
\begin{equation}\label{e:paircoarse}
 D_W\lesssim u_*+\ep|\delta\mu|+o(1)D_a .
\end{equation}
Indeed the fluctuation equations in \eqref{e:clock} have scalar
diffusivities $1/(\ep H_1)$ and $1/H_1$. The differences of
the speeds multiply the second fluctuation numerators, which
are $o(1)$ in $X^0$ by interior smallness on bands. A mean
variation in the projected nonconstant reactions also has
coefficient $o(1)$. The fast $Q$ term in $\delta U$ has
unscaled coefficient $O(d)+o(1)$ and is absorbed by the gap.
Thus the running supremum of $\|\delta U\|$ is bounded by
the right side of \eqref{e:paircoarse} plus $C\sup\|\delta V\|$.
Slow Gronwall proves \eqref{e:paircoarse}.

By \eqref{e:quadratic}, $|D_{12}(l)|\lesssim(q+|l|)D_W$.
Use \eqref{e:pair} to bound $q|\delta\mu|$, then integrate
the scalar difference forward to zero from $b_1$ and backward
to zero from $b_e$. The kernels following \eqref{e:gauss}
integrate $q+|l|$ to $O(\ep)$, so
\[
 D_a+q|\delta\mu|\lesssim u_*+\ep|\delta\mu|+D_W .
\]
Absorption proves \eqref{e:boundpair} for $i=0$. Successive
heat gains give higher orders, since the individual interior
fields have two more bounded orders for the clock terms.
In particular $\|\delta V'\|\lesssim u_*$. On $|b|\le q^{3/4}$
this gives $\delta V=\delta\Zh+O_{X^0}(q^{3/4}u_*)$.
Also $\|\delta U\|=O(q^{\delta_0}u_*)$ there by the same gap
estimate, now with $f_v$, $Q f_u$ and $\Delta U+QP f$ small
by a power on twice this interval. The second input has
$\|\Zh\|\lesssim Q_*$, so \eqref{e:quadratic} on the inner
interval gives $D_{12}=-\delta\|\Zh\|^2+
O(q^{\delta_0}Q_*u_*)$. On its complement retain the factor
$u_*$ in the coarse estimate. Equation~\eqref{e:pair} proves
\eqref{e:pairrelative}.

Finally divide differences by $u_*$. On $[b_1,-\kappa]$ for
fixed $\kappa>0$ the coefficients converge to the homogeneous
ones. In mode $k$ the fast equation has rate
$-(\lambda_k-f_u)/H_0$ in units of $\ep$ and source
$f_v\delta V_k/(u_*H_0)+o(1)$. Its solution differs from
$f_v\delta V_k/((\lambda_k-f_u)u_*)$ by $o(1)$ in $L^1$
in $b$, by stable integration and the bound on $\delta V'$.
Substitution in the slow equation gives the exponential
in \eqref{e:transport} up to $-\kappa$. The remaining change
is $O_k(\kappa)$ in these units. Let $\kappa\downarrow0$
and use $\ep|\delta\mu|\lesssim q u_*$.
\end{proof}

\subsection{The slope of the inverse}
Strict increase is needed only near contacts. We compute the
derivative at a contact and then deduce the global ordering.
Write $G_a=\partial_\mu a$, $(G_U,G_V)=\partial_\mu\mathcal W$
at fixed $b$. Put $\alpha=A_{11}$ in \eqref{e:weight}. The
variational mean equation is
\begin{equation}\label{e:dmean}
 \ep G_a'=\alpha G_a+\ep/H+
                    O(\|\mathcal W\|\,\|(G_U,G_V)\|).
\end{equation}
The coefficient of the last term uses the zero means of
the two variations.

\begin{lemma}\label{l:slope}
At every contact $G_a(b_e)>0$ and
\begin{equation}\label{e:logslope}
 \log G_a(b_e)=\log q+S(b_e)/\ep-
              \sum_{k\ge1}(\Zh_k/q)^2\log m_k+O(1).
\end{equation}
\end{lemma}
\begin{proof}
We first estimate the variation on the incoming and outgoing
intervals, then compute the integral of its growth rate.

\step{1}{Incoming variation}
On fixed negative strips in the interior $G_a,G_U,G_V=O(\ep)$,
as in Lemma~\ref{l:transfer}. On $[-\kappa,0]$ put
$D_g=\sup\|(G_U,G_V)\|$. Forward integration of
\eqref{e:dmean} with \eqref{e:gauss} gives
\[
 |G_a(b)|\le C_\kappa\ep/(q+|b|)+C D_g .
\]
The coefficient of $G_a$ in each unscaled fluctuation equation
is bounded by $C(q+|b|)$ there. Indeed the differentiated
reaction on $Q$ contributes $O(\|\mathcal W\|)$, and
$H_a=O(q+|b|)$ multiplies bounded fluctuation numerators.
The estimates proving \eqref{e:paircoarse} therefore give
$D_g\le C_\kappa\ep+C\kappa D_g$ with $C$ independent of
small $\kappa$. We obtain $D_g=O(\ep)$ and
$|G_a|\lesssim\ep/(q+|b|)$. The same bounds hold through
$Kq$ with constants depending on fixed $K$, by integrating
over the bounded rescaled interval. More explicitly, the
fast gap and slow integration there bound the fluctuation
variations by $C_K(\ep+q\sup|G_a|)$ and the mean equation
bounds $\sup|G_a|$ by $C_K(q+\sup\|(G_U,G_V)\|)$.
Thus \eqref{e:gauss} and \eqref{e:dmean} give
\[
        G_a(Kq)/q\longrightarrow e^{K^2}
                                   \int_{-\infty}^K e^{-s^2}\dd s .
\]

\step{2}{Outgoing variation}
On $[Kq,b_e]$ write $G_*=\sup_{[Kq,b]}|G_a|$.
By Lemma~\ref{l:shape} the mean variation enters the
fast fluctuation equation with coefficient $O(q)$,
and the slow one with coefficient $O(q^{1/2})$ by
$\|\Delta V\|\lesssim q^{1/2}$. The same fast convolution
and slow Gronwall argument yields
\begin{equation}\label{e:running}
 \|(G_U,G_V)(b)\|\lesssim
    \ep+qG_*+q^{1/2}\int_{Kq}^b |G_a(l)|\dd l .
\end{equation}
Indeed the running fast bound is
$C(\ep+qG_*+\sup\|G_V\|)$, giving \eqref{e:running}
by substitution in the slow integral.

Until $a$ crosses $b/2$ downwards, $\alpha\ge cb$.
While $G_a$ is positive increasing, the last term of
\eqref{e:dmean} is $O(q^3+q^{3/2}G_a)=o(\ep+bG_a)$.
Thus $G_a'\ge cbG_a/\ep$ with a smaller $c$,
by continuation. The integral in \eqref{e:running} is
then at most $C q G_a(b)$. If $a$ crosses $b/2$ at $b_*$,
it reaches the end within $C\ep/b_*$ in $b$ because
$\dot a\le-c b^2$ for $0\le a\le b/2$. There $|\alpha|\le C b_*$
and \eqref{e:running} is $O(\ep+qG_*)$.
Variation of constants on this segment gives
$G_*\le C(G_a(b_*)+\ep/b_*)\lesssim G_a(b_*)$ and
$G_a\ge c G_a(b_*)-C(\ep/b_*)G_*>0$ for small $q$,
using the positive source $\ep/H$. Hence
$\|(G_U,G_V)\|\lesssim q G_a$ throughout, and
$\int_{Kq}^{b_e}1/G_a\dd b\lesssim1$ by the growth bound.
Dividing \eqref{e:dmean} by $\ep G_a$ gives
\begin{equation}\label{e:logfirst}
   \log G_a(b_e)=\log q+\ep^{-1}\int_{Kq}^{b_e}\alpha\dd b+O(1).
\end{equation}

\step{3}{The logarithmic contribution of the slow modes}
Let $z=a-r$, $P_0=S'$ and $Z_0=\Zh/q$. Taylor expansion at
the means gives
\begin{equation}\label{e:diffz}
 \begin{aligned}
 \alpha&=P_0+(2+O(b))z+O(z^2+\ep),\\
 \ep z'&=P_0 z+\ep\{\|Z_0\|^2-\|V/q\|^2+O(b+q^\delta)\}
                           +O(z^2)
 \end{aligned}
\end{equation}
for some $\delta>0$ on $Kq\le b\le b_e$.
Indeed the mean velocity times $\ep$ in the $b$ clock differs
from $f(a,b,0)/(1+g(a,b,0))$ by $O(\ep)$, also in the partial
derivative in $a$. Its second derivative at $r$ is $2+O(b)$.
In the second line use \eqref{e:rel} with $x=1$ and
$\mua=1+O(q)$. The mean fluctuation term is
$\|U\|^2-\|V\|^2$ up to $O(\ep(b+q^\delta))$.
Here the supremum norms of fluctuations are $O(q^\delta)$
by interpolation, and $\|U\|\lesssim q(b+q^\delta)$ by
fast convolution with $|f_v|\lesssim b+q^\delta$ up to
$b_e/2$, then $\|U\|\lesssim q$. The same splitting handles
$|a|$ in the Taylor errors.

By \eqref{e:shape},
$\int_{Kq}^{b_e}(b|z|+z^2)\dd b\lesssim\ep$.
In the integral of $2z/\ep$ use the second line of
\eqref{e:diffz}, dividing by $P_0=2b+O(b^2)$.
Integration of $2z'/P_0$ by parts costs $O(1)$ since
$|z|/b$ at the ends and
$\int_{Kq}^{b_e}(|z|/b^2+z^2/(\ep b))\dd b$ are bounded.
Thus
\[
 \ep^{-1}\int_{Kq}^{b_e}(\alpha-P_0)\dd b
   =-\int_{Kq}^{b_e}(\|Z_0\|^2-\|V/q\|^2)\,\frac{\dd b}{b}+O(1).
\]
We can replace $V/q$ by $e^{b\Delta}Z_0$ at bounded cost.
For $b\le b_e/2$ the slow elapsed time from zero is
$b+O(b(b^2+q^2))$, and $\|QP g\|\lesssim q$.
Use the heat formula and
$\sup_{\lambda\ge0}\lambda e^{-b\lambda/2}\lesssim1/b$.
On the remaining interval boundedness suffices.
Finally
\[
 \int_{Kq}^{b_e}(1-e^{-2\lambda b})\,\frac{\dd b}{b}
       =\log(1+\lambda)+O(1+\log^+(q\lambda)).
\]
This follows by splitting at $1/\lambda$.
The weighted error summed with coefficients $(Z_0)_k^2$
is bounded, since $\|Z_0\|\lesssim1$ and
$\nn{Z_0}4\lesssim q^{-1}$ by interior smoothing.
Equation~\eqref{e:logslope} follows from \eqref{e:logfirst}.
\end{proof}

\begin{proof}[Completion of Theorem~\ref{t:passage}]
\partlabel{2}
Fix the input on a band and $0\le y\le\rho$. The event
$a_{\rm end}\ge y$ is closed in the enlarged parameter interval.
Each boundary point is a contact at $B$, since earlier hits are
stable under small changes of $\mu$. Conversely, at each contact
$\partial_\mu a(B)>0$ by Lemma~\ref{l:slope}. For $y=\rho$
use the local continuation to $B$. Since $\dot a>0$ at the face,
the hitting mean moves to the left of $B$ as $\mu$ increases
through the contact. Thus every contact separates a false
interval on the left from a true one on the right. There is
exactly one such transition, giving \eqref{e:event}. The same
argument at $2d$ gives uniqueness for the center.
Minimality follows from \eqref{e:energy}.

\partlabel{3}
Local inversion of the continued value at $B$ gives
\eqref{e:gain}, also at $y=0,\rho$. The sum is $O(1+|\log q|)$
by the same tail estimate. The trajectory defining $\muc$
has $0<a(B)<\rho$ by \eqref{e:shape} at $b_e=2d$.
Integrate \eqref{e:gain} from that level, using $\Zh=0$
on homogeneous contacts.
\end{proof}

\subsection{The homogeneous threshold at parameter one}
The minimum in \eqref{e:energy} can be computed locally to
every fixed algebraic order. Write $r^{[0]}=r$.
For $k\ge1$ let $B_k(b)$ be the coefficient of $\ep^k$ in
\[
 \ep (r^{[k-1]})'(1+g(r^{[k-1]},b,\ep))
                             -f(r^{[k-1]},b,\ep)
\]
and set
\begin{equation}\label{e:series}
 r_k(b)=\frac{B_k(b)-B_k(0)}{f_u(r(b),b,0)},\quad
 r^{[k]}=r^{[k-1]}+\ep^k r_k,\quad
 \mua=\sum_{i=1}^k\ep^{i-1} B_i(0)+O_k(\ep^k).
\end{equation}
The quotient extends smoothly since its denominator has a
simple zero. Each update leaves the earlier coefficients
unchanged and replaces the current one by $B_k(0)$. Thus
the residual in the unscaled mean equation is $O_k(\ep^{k+1})$.
Subtract this approximate trajectory from a homogeneous contact.
The divided derivative of $f-\ep(r^{[k]})'g$ has the same
kernel bounds as in \eqref{e:gauss} since $r^{[k]}-r=O_k(\ep)$.
In the integrated difference both endpoint terms are exponentially
small and the residual is averaged with positive weights. Division
by $\ep$ proves \eqref{e:series}. In particular $B_1(0)=1$,
and at $(0,0,0)$,
\[
 B_2(0)=r_1'(0)+g_\ep-r_1(0)^2-f_{u\ep}r_1(0)-f_{\ep\ep}/2 .
\]

Even the entire sequence in \eqref{e:series} may leave a sign
undetermined. Take $H^u=\ep g+\ep e^{-1/q}\sin(1/\ep)$,
smoothly extended at zero, with $\fixed$ or $\stat$.
The homogeneous solution $u=v$ gives
$\mua_{\rm c}=1-e^{-1/q}\sin(1/\ep)$ exactly.
At $\mu=1$, on the subsequence $\sin(1/\ep)=-1$
no input reaches $\rho$ by $B$, since $w_B=o(e^{-1/q})$.
On $\sin(1/\ep)=1$ sufficiently small nonconstant inputs
do reach it by transversality and continuity from the
homogeneous solution. Thus a finite expansion cannot replace
the exact reference in a decision test. The positive
excesses here lie outside \eqref{e:range} but satisfy
\eqref{e:wider} for $\sigma<4$ in the flat case.

\section{The contribution of omitted waves at entry}\label{s:entrance}
We now estimate the discrepancy $u_*$ in Lemma~\ref{l:transfer}.
All the interactions needed at leading order occur while the
fast equation is uniformly stable. A second constraint comes
from the small fluctuation required much later, at the crossing.

\subsection{Restrictions on the common input}
Compare a PDE and its rank-$N$ projection, or two PDE inputs
with the same observations in Definition~\ref{d:risk}.
Write $K=\lfloor N^\vartheta\rfloor$ with $\vartheta<1$
sufficiently close to one. Both members have the same
$w=P_K w_0$. Round other integer cutoffs up unless specified.

For the mixed reaction the local estimates here and in
Section~\ref{s:mixed} use \eqref{e:range} and
$N\ge q^{-\alpha_0}$ for a fixed $\alpha_0>0$.
Constants may depend on $\alpha_0$. In this range, if either
member lies on the band of Definition~\ref{d:data}, then
with $A,W,D$ from \eqref{e:powers},
\begin{equation}\label{e:low}
 \nn wh\le R,\quad \|w\|\lesssim A,\quad
 \sum_k |w_k|\lesssim W,\qquad \nn{P_{\gamma j}w}{-1}
                      \lesssim A^2/j^2
\end{equation}
for a sufficiently small fixed $\gamma>0$.

Here is a proof using only the reduced equation. Let $\Theta$
be its time to mean zero. Then $\Theta\to\tau$ on bands by
\eqref{e:quotient} and slow continuity. For $m=\lceil\gamma j\rceil$,
$\nu_0=(\lambda_m+\lambda_{m-1})/2$, integrate the slow
fluctuation $z=Q\vr$ below $m$ backwards from $\Theta$ and
the other modes forwards from zero. In the norm
$\sup e^{\nu_0\theta}\|z\|$ both integral operators cost
$O(1/j)$ by the gaps. The source is $O(\|z\|)$ and the
two boundary terms are $O(e^{\nu_0\Theta}q+m^{-h})$.
Choose $\gamma$ so that the first is $O(e^{-c j^2})$ by
\eqref{e:range}. Thus $\|z\|\lesssim A e^{-\nu_0\theta}$.
For the low modes on $[0,\Theta/2]$ the linearized reaction
at the moving mean is diagonal with bounded coefficients.
The nonlinear remainder in $X^{-1}$ is $O(\|z\|^2)$, by
$X^0\cdot X^0\subset X^{-1}$ and elliptic inversion on
this regular strip. Indeed the fast field difference has
$X^2$ norm $O(\|z\|)$ and after linearization the elliptic
remainder gains two orders from $X^{-1}$. The terminal
term from $\Theta/2$ at zero is $O(A e^{-c j})$ by the gap.
The backward integral costs at most
$C A^2\int_0^\infty e^{-(2\nu_0-\lambda_{m-1}-C)t}\dd t$.
This proves the last bound of \eqref{e:low}. Splitting the
absolute sum at $j$ and using Cauchy--Schwarz gives the third.

For \eqref{e:flat} under \eqref{e:wider}, $j^2$ can be much
larger than $\log(1/q)$. Then $e^{\nu_0\Theta}q$ may diverge
for every fixed $\gamma>0$. Section~\ref{s:flat} uses
the same scales $A,W,D$ but derives \eqref{e:floor} from
$\|Z^{\natural}_P\|=O(Q_*)$ on one member.

\subsection{Weak observations on a negative strip}\label{s:tests}
Choose a fixed closed interval of slow times of positive length
strictly between entry and the passage through $b_0=-d/2$
for all the data. For example, a short interval near $\tau/3$
works for small radii. We may choose it earlier and shorten it
in the interior. The estimates use only positive time for
smoothing and a uniformly negative fast rate up to the interval.
For a sufficiently early fixed $b_1>-d$, the bounds
$1/2\le b_\theta\le2$ allow us to include all arrival times
at $b_1$ in the interior of such an interval.
For the background PDE apply \eqref{e:data} at $P=I$ to
$P_Kw_0$ and, in case $\fast$, $P_K\xi$. In particular
the background equilibrium is solved with $-d+P_Kw_0$.
Let $\phi$ test
the slow field at a time $T_{\rm test}$ in this interval. Along the
background solve the adjoint
\begin{equation}\label{e:adj}
 \begin{aligned}
 -\ep X_\theta&=\Delta X+f_uX+g_u\mathcal Y,\\
 -\mathcal Y_\theta&=\Delta\mathcal Y+f_v X+g_v\mathcal Y,\qquad
 (X,\mathcal Y)(T_{\rm test})=(0,\phi),\qquad Y=\mathcal Y(0).
 \end{aligned}
\end{equation}
For the reduced problem set $\ep=0$, solving the first equation
elliptically without terminal condition on $X$. Here and in
this section every estimate for tests holds uniformly on a unit
ball in $X^l$ for a sufficiently large fixed $l$.

The fast potential is a small $X^h$ perturbation of the
negative homogeneous rate $f_u(r(b),b,0)$ throughout this
interval and back to entry. This follows by the small radii,
\eqref{e:track} and the $Q$ estimates. Hence stable backward
integration in fast time and Gronwall in slow time give
$\nn Xh+\nn{\mathcal Y}h\lesssim1$.
The slow heat kernel then gives $\nn Y{h+7/4}\lesssim1$.
If $\|w\|=o(1)$, as under \eqref{e:low}, then for $\phi=e_k$,
$k\ge1$ fixed,
\begin{equation}\label{e:Y}
        Y\longrightarrow\Tr_k(b_T,-d)e_k\quad\text{in }C^1,
\end{equation}
where $b_T$ is the homogeneous reduced mean at $T_{\rm test}$.
Transport of the tested mode to zero then gives the product
$\Tr_k(0,b_T)\Tr_k(b_T,-d)=\Tr_k(0,-d)$.
Indeed away from a vanishing initial layer
the fields converge uniformly to the homogeneous branch by
tracking. For the slow adjoint replace the coefficients by
their limits with $o(1)$ error in $X^0$ by the integral
bounds, since the fast kernel has bounded time integral
also in the source variable. In the homogeneous fast equation
the response to $g_u\mathcal Y_k$ is
$g_u\mathcal Y_k/(\lambda_k-f_u)+o_{L^1_\theta}(1)$
by exponential relaxation from the terminal value. The
remaining scalar equation gives \eqref{e:transport}. Interpolation
proves \eqref{e:Y}.

To isolate the fast relaxation keep $v=-d+w$ fixed. Let
$\bar u_s$ denote the state at time $s$ of
\[
        \partial_s\bar u=\Delta\bar u+f(\bar u,-d+w,0)
\]
from the background fast entrance. Its limit is
$\bar u_\infty=\Us_I(-d+w)$ by the negative rate.
Denote the linearized propagator by $E(s+l,s)$.
In the following formulas functions with subscript $s$
are evaluated at $(\bar u_s,-d+w,0)$,
\begin{equation}\label{e:rows}
 \begin{aligned}
 X_s^*&=\int_0^\infty E(s+l,s)^*((g_u)_{s+l}Y)\dd l,\qquad
 \RR_w=(-\Delta-(f_u)_\infty)^{-1},\\
 H_s^*&=(g_{vv})_sY+(f_{vv})_s X_s^*,\qquad
 H_E^*=(f_{vv})_\infty\RR_w X_\infty^* .
 \end{aligned}
\end{equation}
Here $X_\infty^*=\RR_w((g_u)_\infty Y)$.
Put $w_H=(I-P_{\lceil N/2\rceil})w_0$,
$C(\theta)=e^{\theta\Delta}w_H$ and
$[C^2]=C^2-(P_N C)^2$, with the same convention for $w_H$.

\begin{lemma}\label{l:row}
Assume \eqref{e:range} and $N\ge q^{-\alpha_0}$ as above, or
take the scalar slow reaction \eqref{e:flat} under
\eqref{e:wider} and \eqref{e:flatrank}.
For the PDE minus its rank-$N$ projection at common $\mu,T_{\rm test}$
and any fixed $b_*>0$,
\begin{equation}\label{e:row}
 \begin{split}
 2\av{\phi\,\delta v(T_{\rm test})}
   ={}&\int_0^\infty\av{H_{\theta/\ep}^*[C(\theta)^2]}\dd\theta
      +\ind_{\stat}\ep\av{H_E^*[w_H^2]}\\
     &+o\big(R_N(1+\ind_{\stat}\te)j^{-b_*}\big).
 \end{split}
\end{equation}
For \eqref{e:reduced} use $H_\infty^*$ and omit all
$\ind_{\stat}$ terms. For \eqref{e:flat} the slow equation
coincides with its reduction. Two PDE inputs with common
observations may be compared by subtraction.
\end{lemma}
\begin{proof}
We subtract the backgrounds and linear responses first.
This is necessary even for two waves of which only one
is omitted.

\step{1}{Smooth inputs}
At both ranks the background fields and the adjoint, with
projections in the finite equations, have $X^{h+i}$ bounds
$C_i K^i$ for every required fixed $i$ and tests bounded
in $X^{h+i}$. To verify this induct on $i$. In a derivative
of a reaction the terms of highest order have the linearized
coefficients. The remaining differentiated products cost
$O(K^i)$ by placing a factor of highest order in $X^0$ and
the rest in $X^1$ as in Section~\ref{s:orbits}. Projection
on the even periodic extension commutes with differentiation
in the full Fourier series. Stable fast integration and
slow Gronwall give the induction step, also for the adjoint
in reversed time, using the field bounds first. At entry
or in the reduction use elliptic coercivity in the fast row.
Thus the high tails in $X^h$ cost $O_i((K/N)^i)$ and so do
the background differences by the same linear estimates.
This applies also to the adjoint of the entrance differential
for $\stat$, namely multiplication by $(f_v)_\infty$ after
$\RR_w$. The two background observations and the linear
terms in the perturbations therefore cancel up to $O(N^{-a_*})$
for any prescribed $a_*$ on choosing $i,l$ large. For a
linear term with an omitted input use the high tail of the
adjoint at entry.

\step{2}{The quadratic terms}
At each rank let $A_1,C_1$ be the free fast and slow heat
waves on all remaining initial modes $\ge K$, taking
$A_1=0$ for $\stat$ or the reduced problem. Write the field
perturbations about the background as $(A_1,C_1)+(D_u,D_v)$.
In $L^2_\theta X^0$ on $[0,T_{\rm test}]$, with $E_1=K^{-h-1}$,
\begin{equation}\label{e:free}
 \|A_1\|_{L^2_\theta X^0}\lesssim q E_1,\quad
 \|C_1\|_{L^2_\theta X^0}\lesssim E_1,\quad
 \|(D_u,D_v)\|_{L^2_\theta X^0}\lesssim E_1(K^{-2}+\ind_{\stat}q/K).
\end{equation}
The whole perturbation is $O(K^{1-h})$ in $X^1$ uniformly,
by stable integration. The first two bounds follow by
integration of exponentials. For the third, free waves
multiplied by averaged derivatives cost $O(E_1K^{-2})$ in
$L^2_\theta X^{-2}$ by $h\ge2$. Heat convolution for
$\delta z_\theta=(\Delta-c_d)z+F$, $\delta=1,\ep$,
$c_d>0$, gains two orders in $L^2_\theta$ because the
kernel in each mode has integral $1/(\lambda_k+c_d)$.
Use a large fixed weight $e^{-a\theta}$ to give the slow
row a large negative rate. For terms involving $D$ itself,
the fast diagonal perturbation about the homogeneous rate
is absorbed, the fast response to $D_v$ costs a fixed
constant, and the slow response to both costs $O(1/a)$.
At $\stat$ the initial fast change is $O(K^{-h-2})$ in
$X^0$ by the elliptic difference equation from $X^{-2}$,
with $L^2_\theta$ factor $q$ after relaxation. In the
reduced problem use elliptic inversion throughout without
this term.

Pair the perturbation equations with \eqref{e:adj} in
slow time, using the weight $\ep$ on the fast pairing.
After the linear terms only the Taylor remainders remain.
Replacing them by their quadratic parts on the free waves
costs $O(E_1^2(K^{1-h}+K^{-2}+\ind_{\stat}q/K))$
by \eqref{e:free}. For $\stat$, if $d_v$ is the slow
input perturbation at this rank, the initial nonlinear
fast remainder is
\[
 \tfrac12\RR_w((f_{vv})_\infty d_v^2)
         +O_{X^0}(K^{-2h}(K^{1-h}+K^{-2}))
\]
with the corresponding projected inverse at finite rank.
This follows by the $X^0$ bound on the fast change and
$L^1\subset X^{-1}$. Pair this remainder with $\ep X(0)$.

After subtraction at the two ranks at least one index in
each product is $\ge N$. If the other is below $N/2$,
only the coefficient tail above $N/2$ contributes. Its
supremum norm is $O(N^{1/2-h})$ by the $X^h$ bound.
All errors so far gain a fixed power of $N^{-1}$ over
$R_N$ or, for the static term, $\ep M^{-h}$, if
$\vartheta$ is close enough to one. In the remaining
pairs the integrated terms containing $A_1$ cost $O(qR_N)$.
The slow square satisfies
\begin{equation}\label{e:density}
 \|[C(\theta)^2]\|_{L^1}\lesssim M^{-h}e^{-c M\theta},
                    \qquad \|[w_H^2]\|_{L^1}\lesssim M^{-h}.
\end{equation}

\step{3}{Time dependence of the coefficient}
By \eqref{e:density} times $\theta>N^{-1}$ are negligible.
Up to $N^{-1}+q$ both $v$ and $\mathcal Y$ on the background
differ from their values at entry by $O(\theta)$ in $X^0$
by the equations, hence by $O(\theta^{1/2})$ in $X^1$.
The fast background differs from $\bar u_{\theta/\ep}$
in $X^1$ by $O(\ep+\theta^{1/2})$ by stability. In the
backward fast integral for $X(\theta)$ the part more than
$1/q$ fast units ahead costs $O(e^{-c/q})$. Thus replacing
$X(\theta)$ by $X^*_{\theta/\ep}$ costs a positive power
of $q+1/N$ in $X^1$, by the same stability. At $\stat$
the frozen orbit is constant. The reduced comparison follows
by the elliptic resolvent identity. Under \eqref{e:range},
$j^2\asymp\log(1/q)$, so both $q$ and $N^{-1}\le q^{\alpha_0}$
are $o(j^{-b})$ for every fixed $b>0$. This proves \eqref{e:row}.
For $g=g(v)$ the fast adjoint vanishes. Only the scalar
coefficients up to $\theta=N^{-1}$ need freezing, with cost
$O(N^{-1/2})$ by the same interpolation. Under \eqref{e:flatrank}
every positive power of $N^{-1}$ still suffices, even when
$q$ is of order $j^{-2}$.
\end{proof}

\subsection{From tests to fields and to point evaluation}\label{s:fields}
We give two details needed to use the weak estimate at very
different precisions. First, on the regular strip, without a
band, the discrepancy in both fields and the elapsed slow
time at equal mean is bounded in every fixed spatial order by
\begin{equation}\label{e:coarse}
                 G_N=R_N+\ind_{\stat}\ep M^{-h}.
\end{equation}
Use $G_N=R_N$ in the reduced equation and when the fast input
is prescribed and projected as data, even if originally found
by an elliptic solve.

To prove this, work at common time in $X^{-h}$. Both omitted
initial tails and omitted reaction sources cost $O(M^{-h})$
in that norm and have frequencies $\ge N$. Propagation of the
tails by free heat gives time integrals $O(R_N)$ in slow
time, and convolution of the sources costs $O(R_N)$ in
supremum over time, including the fast factor $1/\ep$.
One may include the homogeneous negative fast potential in
this heat kernel. For $\stat$, the discrepancy
\begin{equation}\label{e:staticbound}
 \nn{P_N\Us_I(-d+w_0)-\Us_{P_N}(-d+P_Nw_0)}{-h}
                          \lesssim M^{-h}
\end{equation}
has no frequency restriction. This follows by subtracting
the elliptic equations, moving the omitted tails to the
right and absorbing the small perturbation of $f_u(r_-,-d,0)$
by multiplication in $X^{-h}$. Its slow integral after fast
decay costs $O(\ep M^{-h})$. Subtract the free terms in
the two evolution equations. The fast remainder is bounded
in time integral by the integral of the slow discrepancy
plus $O(G_N)$ by absorption. Slow Gronwall gives a uniform
$O(G_N)$ bound for the slow remainder. On a shorter interior
strip fast stability gives the same bound for the fast
field, since the free tails there have decayed and
$e^{-c/\ep} M^{-h}\lesssim\ep M^{-h}$ for the static term.
For the reduction the elliptic fast response to a high tail
costs $O(R_N)$ in $X^{-h}$ by the two-order gain on
projected high sources, or the time integral bound for
the high slow input. On interior strips all omitted reaction
tails are $O_i(N^{-a_*})$ in each fixed $X^i$ for arbitrary
$a_*$. Successive heat gains now give \eqref{e:coarse} in
the asserted norms. The change of time uses $H\ge1/2$.

Suppose now that the slow tests on the interval cost $O(u_*)$
and that for some fixed $C$
\begin{equation*}\tag{5.9a}\label{e:improve}
          u_*\gtrsim N^{-C},\qquad \log^+(G_N/u_*)=o(1/\ep).
\end{equation*}
The tests give the slow bound in $X^{-l}$.
Fast stability in this norm on a slightly shorter strip
gives the same bound on the fast field. Indeed in $X^0$
the potential is negative, and over a unit fast interval
the propagator maps $X^{-l}$ to $X^0$ by successive heat
gains with smooth bounded coefficients. Thus the propagator
in $X^{-l}$ has exponential decay with a fixed prefactor.
The cost of the initial error after a fixed slow distance is
$O(e^{-c/\ep}G_N)=o(u_*)$.
The elliptic version follows by inversion. Successive gains
for both fields prove the $O(u_*)$ estimate in all fixed
orders on a shorter strip. The same precision holds at
equal means by $H\ge1/2$ and bounded interior velocities.
If $\|w\|=o(1)$, also $\|Pw_0\|\le\|w\|+O(K^{-h})=o(1)$.
The time adjustment in the slow fluctuation then costs only
$o(u_*)$ by interior smallness as after \eqref{e:quotient}.
For the reduced equation both \eqref{e:coarse} and its
improvement under \eqref{e:improve} continue to zero
by the Lipschitz bound on $\Us_P$,
slow Gronwall and interior smoothing. The tail of the
elliptic solution on a smooth interior input costs arbitrary
powers by \eqref{e:elliptic} and the elliptic equation.
In particular the reduced version of \eqref{e:transport}
holds, by linearizing up to $-\kappa$ and letting
$\kappa\downarrow0$.

Second, suppose the base input lies below $K$ and we add
only slow cosines starting at $n'=\lceil rN\rceil$, $1\le r\le2$.
To test a fixed point $z\in[0,L]$ take coefficients proportional
to $m_k^{-h/2}\cos(k\pi z/L)$ on $n'\le k<n'+\lfloor\sqrt N\rfloor$,
normalized to $X^h$ norm $b_2$. For the enlarged PDE minus
the base PDE the two leading terms in \eqref{e:row} are,
up to its stated error,
\begin{equation}\label{e:sample}
 \frac{b_2^2 R_{n'}}2\int_0^\infty 2t e^{-2ts} H_s^*(z)\dd s
         +\ind_{\stat} b_2^2\ep m_{n'}^{-h} H_E^*(z),
                       \qquad t=\ep\lambda_{n'} .
\end{equation}
In the reduction use $H_\infty^*(z)$ alone in the average.
Indeed the heat and Sobolev multipliers can be frozen at
$n'$ with relative $L^1$ error $O(N^{-1/2})$ in the square
integrated in scaled time, by the mean value theorem.
The normalized square has mass $O(1/(\sqrt N\,\delta))$
outside distance $\delta$ from $z$ by the geometric sum
on the even extension. Here the sum of squared cosines is
comparable to $\sqrt N$ for fixed $z$, also at the endpoints.
Use $\delta=N^{-1/4}$ and the uniform $X^1$ bound on
\eqref{e:rows}. This also proves the sampling estimate with
a power saving times any smaller $X^1$ bound on the coefficient.

\section{The mixed derivatives and the time of relaxation}\label{s:mixed}
We evaluate \eqref{e:rows} under \eqref{e:mixedhyp}.
The cancellation involves the response of the background
fast field and the subsequent transfer of a pair of slow
waves through the fast equation. Only the former response
starts at zero for $\fixed$.

\subsection{The leading coefficients}
Use the entrance derivatives
$p_-=f_u<0$, $v_*=f_v=2d+O(d^2)$,
$b_*=f_{vv}=-2+O(d)$, and put
\[
 \RR=(-\Delta-p_-)^{-1},\quad E_s=e^{-s\RR^{-1}},\quad
 \RR_s=(I-E_s)\RR,\qquad w^>=(I-P_{\gamma j})w .
\]
The mean is included in the inverse. Write
$z_s=\bar u_s-r_-$ for $\fixed$ and use $s=\infty$
for $\stat$ and the reduced problem.
By \eqref{e:low}, uniformly in $s$,
\begin{equation}\label{e:z}
 \begin{aligned}
 \|z_s\|&\lesssim A/j^2,\qquad \|z_s\|_\infty\lesssim D,\\
 z_s&=v_*\RR_s w^>+\tfrac12 b_*\RR_s(w^2)+o_{L^\infty}(A^2).
 \end{aligned}
\end{equation}
Indeed the high linear part has absolute coefficient sum
$O(D)$ and $X^0$ norm $O(A/j^2)$. The low part costs
$O(A^2/j^2)$ in $X^1$. The remaining source has $L^1$
norm at most $C(A^2+\|z_s\|^2)$, with integrable heat
kernel to $L^\infty$ since
$\|E_l\|_{L^1\to L^\infty}\le C(1+l^{-1/2})e^{p_-l}$
by the Fourier sum. Absorption and $A^2\le A/j^2$
give the first line. The discarded terms cost
$O(A\sup_s\|z_s\|+W A^2)=o(A^2)$ in $L^1$.

Define $K_s(Y,F)=\int_0^\infty E_l(Y\RR_{s+l}F)\dd l$.
Substitution in \eqref{e:rows} gives the following expansions
in the supremum norm,
\begin{align}
 H_s^*={}&Y(6g_{03} w+12g_{04}w^2)
          +\Gamma Y\RR w^>-2e v_*Y E_s\RR w^>
          +c b_*[\RR,Y]w^>\notag\\
 &+e b_*\{Y\RR_s(w^2)+\RR(Yw^2)\}
       +g_{20}b_*^2 K_s(Y,w^2)+o(A^2+D/j),\label{e:mix}\\
 H_E^*={}&b_*\big\{cY\RR^2 w^>+
         e\RR^2(Yw^2)+g_{20} b_*\RR^2(Y\RR(w^2))\big\}
                                  +o(A^2+D/j^2),\label{e:mixE}\\
 [\RR,Y]w^>={}&\RR(Yw^>)-Y\RR w^>
          =2(\grad Y)\grad\RR^2w^>+o(D/j).\label{e:comm}
\end{align}
We justify the remainders. In $g_{vv}$ retain
$6g_{03}w+12g_{04}w^2+2e z_s$ and in $g_u$ retain
$c w+e w^2+2g_{20}z_s$. All other terms are
$O(W^3+W D+D^2)=o(A^2)$ since $h\ge2$.
In the backward integral with constant potential $p_-$
the source $Yw^>$ gives $\RR(Yw^>)$. For outputs below
$\gamma j/2$, each coefficient of the product costs
$O(A j^{-h-7/4})$ by Cauchy--Schwarz and the bound on $Y$.
The inverse multipliers are summable. For higher outputs
each inverse gains $O(j^{-2})$ in absolute sum.
The resulting norm is $O(D)$. With $Y\RR_{s+l}w^>$
in place of $Yw^>$ the integral costs $O(D/j^2)+o(A^2)$
by the same split, and applying one further inverse gives
$O(D/j^4)+o(A^2)$. For these estimates use the absolute
coefficient bounds on $\RR_{s+l}w^>$ before integrating
in $l$. The low input in the linear source costs
$O(A^2/j^2)$. Replacing the potential by the actual one
in the integral or in the extra inverse costs $O(WD)=o(A^2)$
by Duhamel or the resolvent identity, since the perturbation
is $O(W)$ and the unperturbed response is $O(D)$.
The change of $f_{vv}$ costs the same.
This gives \eqref{e:mix} and \eqref{e:mixE} using also
$\RR^2(Yw^>)=Y\RR^2w^>+o(D/j^2+A^2)$.

For this last replacement and \eqref{e:comm}, on the even
extension set $d_n=\lambda_1 n^2-p_-$. For $|n|\ge\gamma j$
and $|k|\le\gamma j/2$,
\[
 d_{n+k}^{-1}-d_n^{-1}=-2\lambda_1 nk/d_n^2+O(k^2 j^{-4}),
 \qquad d_{n+k}^{-2}-d_n^{-2}=O(|k|j^{-5}).
\]
The second absolute Fourier moment of $Y$ is bounded.
For larger shifts use the low output bound just proved
and on high outputs use the tail of that moment.
The first linear term is precisely the product in
\eqref{e:comm}.

In \eqref{e:row} the absolute density after division by
$R_N$ is bounded by $C\te e^{-c\te s}$ in fast time.
The $E_s$ term of \eqref{e:mix} thus contributes at most
$C\te D/(j^2+\te)$ since the input frequencies are
$\ge\gamma j$. At $\stat$ the dynamic term uses $s=\infty$.
For $\fast$, the frozen orbit converges to $\bar u_\infty$
exponentially in $X^h$ by stable integration. Therefore
$\|H_s^*-H_\infty^*\|_\infty\lesssim e^{-c_d s}$ by
\eqref{e:rows}. Its contribution is $O(\min(1,\te))$.
Equations~\eqref{e:mix}--\eqref{e:comm} now give all the
upper bounds in \eqref{e:cost}. Under \eqref{e:range},
if $N\ge q^{-\alpha_0}$ for fixed $\alpha_0>0$ and at
least one member is on a band, then
\begin{equation}\label{e:mixedupper}
 \|\Zr-\Zr_N\|\lesssim R_N\red,\qquad
 \nn{\delta u}i+\nn{\delta v}i\lesssim_i U_N
\end{equation}
on a regular interior interval in the second estimate,
at common $\mu$ and equal means. Indeed \eqref{e:improve}
applies with $u_*=R_N\red$ in the reduction and $u_*=U_N$
otherwise. In both cases $u_*\ge R_N j^{-2h}$ and
$G_N/u_*\le j^{2h}$ by \eqref{e:cost}, \eqref{e:coarse}.
The reduced comparison continues to zero by
Section~\ref{s:fields}.

\subsection{Prescribing small final values with real data}
We construct two PDE inputs that agree through $N-1$.
A common part specifies a large coefficient in \eqref{e:sample}.
The remaining low modes set the distance to the contact.

Fix a mode $m\ge1$. Put $j_0=\lceil C_* j\rceil$ with
$C_*$ large. Take a real group $w_*$ on $2j_0\le k\le8j_0$
with coefficients bounded by $b_1 j_0^{-h-1/2}$,
$b_1>0$ small. We also allow the empty group.
For $\fast$ we will use a constant fast datum.
There is a correction $l=P_{j_0}Ql$ with
$\|l\|=O(A/j)$ and $\nn lh=o(1)$ such that the base
\begin{equation}\label{e:base}
             w_0=w_*+l+Q_* z e_m,\qquad |z|\le C
\end{equation}
has, at its own contact,
\begin{equation}\label{e:fill}
     \Zh/Q_*=\Tr_m(0,-d) z e_m+o_{X^0}(1),\qquad
     (\mu_{\rm base}-\mua)/x=\Tr_m(0,-d)^2 z^2+o(1).
\end{equation}
The first estimate holds in $X^1$ as well. For a separate
construction in the reduced equation replace $\Zh$ by $\Zr$
and omit the second estimate.

To construct $l$ work at $\mu=\mua$ and $z=0$ and prescribe
$P_{j_0}V(T_{\rm test})=0$. Given a slow fluctuation, solve forward
for both means and the fast fluctuation up to $T_{\rm test}$.
The negative fast rate and slow Gronwall give Lipschitz
dependence in the unweighted supremum norm in $X^h$.
For the fluctuation equation of $v$ integrate the high
coefficients forward from $w_*$ and the low ones backward
from zero. Use weight $e^{\nu_0\theta}$ as in
\eqref{e:low} with $m$ there replaced by $j_0$.
The fast $Q$ convolution has bounded norm in this weight
because $\ep\nu_0=o(1)$, and the slow integral operators
have norm $O(1/j)$. More explicitly the weighted fast
fluctuation is bounded by a constant times the weighted
slow one, including the initial value at $\stat$ by
elliptic Lipschitz continuity. In differences the change
in either mean multiplies a current fluctuation after $Q$.
Thus on a ball of weighted radius $C b_1$ the same
Lipschitz estimate holds for differences with a fixed
constant by unweighted control of the means. This proves
contraction for the slow fluctuation, with the low initial
part $O(b_1/j)$ in $X^h$. The weighted $X^0$ norm is
$O(b_1 A)$ by the same integral bounds and the size of
the given high part. Its low initial part is $O(b_1 A/j)$.
Use the instantaneous elliptic map in the reduction.
Choosing $C_*$ large makes both fluctuations after $T_{\rm test}/2$
up to $T_{\rm test}$ smaller than any preassigned fixed power of $q$.

On the regular strip the low addition in \eqref{e:base}
now gives the linear transport \eqref{e:transport} to
leading order in $Q_*$, uniformly for bounded $z$.
The linearized coefficients converge off the initial
layer as in \eqref{e:Y}. Stable integration bounds the flow
derivatives in a fixed low direction uniformly. The change
of time multiplies a vanishing fluctuation velocity.
The estimate is in every fixed order
in the interior by smoothing of the divided differences.
For the reduced continuation let $\kappa\downarrow0$ as
after \eqref{e:coarse}. For the actual construction a
bounded band follows from \eqref{e:slow} and the $O(Q_*)$
fluctuations at $T_{\rm test}$, by slow Gronwall in the reduction.
Changing the parameter to the base contact costs
$O(\ep|\mu_{\rm base}-\mua|)$ on the regular strip.
Thereafter the gap and slow Gronwall bound both fluctuations
by $C(Q_*+\ep|\mu_{\rm base}-\mua|)$ up to $b_e$.
Using this bound in \eqref{e:energy}, with an exponentially
small contribution before $T_{\rm test}$, gives
\[
 0\le x_0:=\mu_{\rm base}-\mua
           \lesssim x+\ep x_0^2+e^{-c/\ep}.
\]
Since $x_0$ is bounded, $x_0=O(x)$ and $\ep x_0=o(Q_*)$.
For the last part to zero mean, divide the fluctuation
equations by $Q_*$. They are bounded in every fixed order
on shorter intervals by heat gains, since the nonconstant
reactions vanish on constants. On fixed negative strips
the fast modes relax to the linear elliptic responses as
in \eqref{e:transport}. The divided slow derivative is
bounded in $X^1$ down to zero. This proves the first
estimate in \eqref{e:fill}, and \eqref{e:rel} gives the second.
The inputs vary continuously in $z$.

\subsection{Obtaining a nonzero leading coefficient}
For the reduced problem let $u_*=R_N\red$ and for the actual
one $u_*=U_N$. We show that, for a suitable base and a fixed
small omitted norm $b_2>0$, a slow coefficient at $T_{\rm test}$
changes by at least $c_1 u_*$ in absolute value, with fixed
sign throughout \eqref{e:base}. It suffices along every
sequence to obtain this on a further subsequence. We may thus
take limits of the relative sizes of the finitely many terms
of \eqref{e:cost}. Throughout, $Y$ tends to a positive
multiple of $e_m$ by \eqref{e:Y}.

First use the group in \eqref{e:base} with all coefficients
$b_1 j_0^{-h-1/2}$. At the spatial endpoint zero,
\[
 w_*(0)\asymp b_1 W,\qquad
        (\RR^i w_*)(0)\asymp b_1 W j^{-2i}\quad(i=1,2).
\]
Away from zero each estimate improves by a factor $O(1/j)$
on compact sets by summation by parts. Moreover
$w_*^2\dd x/(L A^2)$ converges weakly to a positive multiple
of the unit atom $\delta_0$, by the same bound and Parseval.
The correction to $w_*$ in \eqref{e:base} is $o(W)$ in
supremum norm and $o(A)$ in $X^0$. Above $\gamma j$ its
absolute coefficient sum is $o(W)$ by Cauchy--Schwarz
on the finite support. Thus these high contributions to
$\RR^i w^>$ or $\grad\RR^2 w^>$ are negligible in units
$Wj^{-2i}$ or $D/j$. Below $\gamma j$ use \eqref{e:low}.

\head{The mass of the square}
Suppose $A^2$ is comparable to the dynamic order in
\eqref{e:mix}. This requires $h=2$, $g_{03}=g_{04}=\Gamma=0$.
Sample at a fixed interior point. The commutator is $o(A^2)$.
For the averaged $E_s$ term the multiplier on a retained
frequency $k$ is $2t/(2t+d_k)$ by \eqref{e:sample}.
On the group its size is comparable with $\te/(j^2+\te)$
and it is decreasing. Thus summation by parts and the
correction estimates give $o(A^2)$ at that point.
For the remaining terms pass to a limiting averaging measure
on $[0,\infty]$ for $s$ in \eqref{e:sample}, using a point
mass at $\infty$ for the equilibrium and reduced cases.
Write a bar for averaging. Up to a common positive scalar
the limiting function after division by $A^2$ is
\[
 e b_*\{\RR(e_m\delta_0)+e_m\ol{\RR_s\delta_0}\}
             +g_{20}b_*^2\ol{K_s(e_m,\delta_0)} .
\]
Convergence holds in supremum norm by the summable inverse
multipliers or dominated convergence in the heat integral.
The first brace has coefficient at index $k$, multiplied
by $d_k$, tending to
$\sqrt2\, e_m(0)(1+\Pr\{s>0\})$. The second function
has coefficients $O(k^{-4})$ by the two inversions and
the fixed shifts $\pm m$. Since $e b_*\ne0$, some interior
point gives a nonzero value. In \eqref{e:mixE}, when $A^2$
is comparable to $D/j^2+A^2$, the mass function is proportional
to
\[
        \RR^2\{e\,e_m\delta_0+g_{20} b_* e_m\RR\delta_0\}.
\]
It is nonzero because the first term inside is a nonzero
atom and the second is continuous. The high linear term
is negligible at an interior point.

\head{Local evaluations}
If the mass terms are negligible, use the spatial endpoint
for any leading pure slow power. The terms with $g_{03}$
and $g_{04}$ have distinct orders. The first, if present,
dominates all other dynamic terms. The second can tie a
linear contribution, in which case a nonzero linear
coefficient and the nonzero quadratic coefficient cannot
cancel for every sufficiently small $b_1$.

More precisely the combined multiplier on $Y\RR w^>$ in
\eqref{e:mix} at retained index $k$ after averaging is
\begin{equation}\label{e:multiplier}
                    c b_*+2e v_*\,\frac{d_k}{d_k+2t}.
\end{equation}
For $\Gamma\ne0$ it is bounded away from zero with fixed
sign on the group when $\te/j^2\to0$ or $\infty$.
At a finite positive limiting ratio use $n'=N$ or $2N$.
The two multipliers differ with one sign by an amount
bounded away from zero throughout the group. For $\Gamma=0$
the averaged contribution at zero has magnitude comparable
to $b_1D\te/(j^2+\te)$ if $t>0$. The commutator there is
$o(D/j)$ by \eqref{e:comm} and Neumann symmetry.
These estimates also justify the possible linear term in
the preceding paragraph. In \eqref{e:mixE} the linear term
itself gives the bound at zero if it dominates.

When $\Gamma=0$ and $D/j$ is the leading contribution
with the other dynamic terms negligible, choose an interior
point $z_*$ with $e_m'(z_*)\ne0$. Multiply the group
coefficients by $\sin(k\pi z_*/L)$. Then
$|(\grad\RR^2 w_*)(z_*)|\asymp b_1 D/j$ by summing the
squared sines. Equation~\eqref{e:comm} gives the bound.
This exhausts the cases since $W^2$ has different order
from $D/j$ for integral $h$. For $\stat$ use the construction
for the larger of the dynamic and static terms. When they
are comparable, the same construction works at $N$ or $2N$,
since their factors in \eqref{e:sample} change in limiting
ratios $2^{-2h-2}$ and $2^{-2h}$ and the coefficients are
independent of $t$.

\head{Free fast data}
If $\red$ is comparable with $\cost_{\fast}$, then
$\te\to0$ and we can use $u_{\rm in}=r_-$ since
$\te D/(j^2+\te)=o(\red)$. Otherwise take the empty group
and $u_{\rm in}=r_-+\eta_f$ with $\eta_f>0$ small and fixed.
For $w=0$ this frozen orbit is constant in space with
$\bar u_s-r_-=z_f(s)>0$ between
$\eta_f e^{-C_d s}$ and $\eta_f e^{-c_d s}$.
We have $(g_{vv})_s=2e z_f(s)+O(z_f(s)^2)$ and
$(g_u)_s=O(z_f(s))$. With $Y$ replaced by its limiting
multiple of $e_m$, the backward integral at zero costs
$O(z_f(s)/\lambda_m)$ times that multiple.
Thus for $m$ fixed sufficiently large the limiting transient
at zero has one sign and its average has order $\min(1,\te)$.
For the actual inputs, $H_s^*-H_\infty^*$ converges locally
uniformly in $s$ to this transient and is bounded by
$C e^{-c_d s}$, by stability and \eqref{e:Y}.
For $t\to0$ divide the average by $t$ and apply dominated
convergence, and for $t\to\infty$ use continuity at zero.
The equilibrium term is $O(\red)$. This completes the
attainment of the stated orders.

The active perturbation in \eqref{e:sample} has squared
norm $b_2^2$. Thus its coefficient after division by $u_*$
has a nonzero limit proportional to $b_2^2$ along the
chosen subsequence. All the leading calculations are
uniform in bounded $z$ in \eqref{e:base}, since $Q_*$
is smaller than every fixed power of $1/j$. The slow
discrepancy in mode $m$ retains its order and sign at
zero by \eqref{e:transport} when both inputs are on
bands. Choose the sign of $z$ to agree with that change.
Whenever $u_*=O(Q_*)$, $|z|\asymp1$, and both inputs
are on bands, \eqref{e:fill} and \eqref{e:pairrelative}
then give
\begin{equation}\label{e:mixedlower}
 \mu_{\rm enlarged}-\mu_{\rm base}
             \gtrsim x\{u_*/Q_*+(u_*/Q_*)^2\}.
\end{equation}
Indeed the cross term of the two normalized fields has the
chosen positive sign and the norm square of their difference
is bounded below by its $m$th component squared. The same
calculation holds for the increase in $\|\Zr/q\|^2$ in
the reduced construction. The base can also be projected
at any rank $N\ge q^{-\alpha_0}$ at cost $O(N^{-a_*})$
in its regular observations for every fixed $a_*$, by
Step 1 of Lemma~\ref{l:row}. For contacts, \eqref{e:boundpair}
retains arbitrary powers on increasing $a_*$.

\subsection{Sharpness for both decisions}
The error estimates on a band suffice since a positive answer
for either trajectory puts that trajectory on a bounded band.
To apply them to arbitrary rank schedules, fix
$0<\alpha_0<1/(2h+2)$. By \eqref{e:range}--\eqref{e:cost},
\[
 N<q^{-\alpha_0}\quad\Longrightarrow\quad
 \frac{U_N}{q}\ge\frac{R_N\red}{q}
 \gtrsim q^{(2h+2)\alpha_0-1}j^{-2h}\longrightarrow\infty ,
\]
since $j\asymp\sqrt{\log(1/q)}$. Thus $R_N\red=O(q)$
already suffices for the rank hypothesis of \eqref{e:mixedupper}.
In proving necessity we may instead place the omitted waves
at a larger index $N'$. Two PDE inputs agreeing below $N'$
also agree below $N$.

\begin{proof}[Proof of Theorem~\ref{t:mixed}\,(1)--(2)]
\partlabel{1}
If $R_N\red=o(q)$, \eqref{e:mixedupper} gives correctness.
If the condition fails, pass to a subsequence
and increase the hidden index to $N'\ge N$ with
$R_{N'}\red\sim t_0 Q_*$ for a sufficiently small constant
$t_0>0$. Here $Q_*\asymp q$, so the crossing index
is at least $q^{-\alpha_0}$ and the consecutive ratios
of $R_N$ tend to one there.
Use \eqref{e:base} at this index and the reduced construction.
Both solutions are on bands by \eqref{e:mixedupper} applied
through the common projection. By continuity tune the base
squared norm in units of $Q_*^2$ to $1-c_1t_0$.
For sufficiently small $c_1>0$ the enlarged value exceeds
$1+c_1t_0$ by the reduced version of \eqref{e:mixedlower}.
The two inputs have the same observations and opposite signs
at fixed margins.

\partlabel{2}
The proposed criterion is $U_N/Q_*=o(m/x)$.
It implies $R_N\red\le U_N=o(q)$ since
$m\le x$ and $Q_*=O(q)$. If the decisions
differ, the smaller contact has excess at most $x$ and
both inputs are on bounded bands by \eqref{e:mixedupper}.
By \eqref{e:boundpair} and \eqref{e:pairrelative} with
$u_*=U_N$ their parameters differ by $o(m)$, proving
sufficiency. If the condition fails, on a subsequence
increase the hidden index until
$U_{N'}/Q_*\sim t_0m/x$ with $t_0>0$ sufficiently small.
Every nonzero summand of $U_N$ decreases with $N$,
with consecutive ratio $1+O(1/N)$ uniformly by \eqref{e:cost}.
At the first index below the target we have
$R_{N'}\red\le U_{N'}=O(q)$, hence $N'\ge q^{-\alpha_0}$
even for arbitrarily small $m/x$. This justifies the
asymptotic choice and \eqref{e:mixedupper} at $N'$.
Both inputs are again on bands.
Tune the base contact to $\mu-c_1t_0m$ by \eqref{e:fill}
and continuity. For $c_1>0$ sufficiently small the other
contact exceeds $\mu+c_1t_0m$ by \eqref{e:mixedlower},
giving the required indistinguishable inputs.
\end{proof}

\section{A flat reaction and the distinction between predictors}\label{s:flat}
We now assume \eqref{e:flat}. The slow field is independent of both
$\mu$ and the fast entrance, so $Z:=\Zr_P=\Zh$.
The band $\|\Zr_P\|=O(q)$ suffices for the contact inverse
in Theorem~\ref{t:passage}. At a contact with $0<x\le C_2$
and $qj^2=O(1)$, $\mu_y-\mua_y=O(x)$ if and only if
$\|Z\|=O(q\sqrt x)$ at $b=0$ (Lemma~\ref{l:thermal}).
For \eqref{e:thermalpair} we need this bound for both contacts
and the hypotheses of Lemma~\ref{l:transfer} on the regular
strip and omitted modes with $u_*=O(Q_*)$.
Under \eqref{c:model}--\eqref{c:interval}, \eqref{c:cap} gives
a weighted $L^2$ bound of order $q\sqrt x$ on $V$ along
the contact with $\mu_y-\mua_y=O(x)$.

Put $\zeta=\mathcal H_q Z/Q_*$ with \eqref{e:thermal}. In this section $O(j^{-\infty})$ means
$O_l(j^{-l})$ for every fixed $l>0$. By $n\le j$, \eqref{e:wider} and \eqref{e:round},
\begin{equation}\label{e:flatpowers}
 c_n\lesssim j^h,\qquad
        E(p)\le E(0)\asymp j^\sigma=o(1/\ep).
\end{equation}
The estimates of projection errors in this section will use
\begin{equation}\label{e:flatrank}
                      \log N\gtrsim j^2+E(0).
\end{equation}
In this range $e^{-E(p)}\ge N^{-C}$ for some fixed $C$,
so arbitrary powers of $1/N$ suffice for the smooth tails.
For a decision set $u=m/x$. Under \eqref{e:flatmargin},
$A_N(0)\lesssim j^C u$ already implies \eqref{e:flatrank}.
Indeed
\begin{equation}\label{e:rankreason}
 \log(A_N(0)/u)=
 \log(1/Q_*)+\log(1/u)-E(0)-(2h+2)\log N+O(\log j)
\end{equation}
and the first three terms together are bounded below by
a positive multiple of $j^2+E(0)$.

\subsection{The radius available for omitted waves}
For the single solution in \eqref{e:floor}--\eqref{e:tiny}
we need only $0<x\le C_2$ and $qj^2=O(1)$.
Since $q\lambda_n=O(1)$, the positive weights in
\eqref{e:thermal} are bounded above and away from zero.
Suppose $\|\zeta\|\le C$, or equivalently $\|Z\|=O(Q_*)$.
With $w'=Pw_0$,
\begin{equation}\label{e:floor}
 \nn{P_n w'}h=O(j^{-\infty}),\qquad
 m_n^{h/2}w'_n=c_n\zeta_n+O(j^{-\infty}) .
\end{equation}
For the second formula take a rank containing mode $n$.
We repeat the split integration used to prove
\eqref{e:low}, now with split at $0.9j$ and midpoint rate
$r\sim0.81\lambda_1j^2$. The terminal bound is now
$O(Q_*)$, so $e^{r\Theta}Q_*\le e^{-c j^2}$ and
$\|V\|\lesssim j^{-h}e^{-r\theta}$. Up to $\theta=1/j$
we have $\|V\|_\infty\lesssim W$ by interpolation and
$|b+d|\lesssim1/j$. By \eqref{e:flat}, the remainder
$F_2=g(b+V)-g(b)-g'(b)V$ has $L^1$ norm bounded by
$O(j^{-\infty})\|V\|^2$ there, and by $C\|V\|^2$
afterwards. Consequently
\begin{equation}\label{e:tiny}
 \int_0^\Theta e^{\lambda_{n+1}\theta}\|F_2\|_{L^1}\dd\theta
                    =O(j^{-\infty})
\end{equation}
since $2r-\lambda_{n+1}\gtrsim j^2$. In particular the mean
differs from the homogeneous mean by $O(j^{-\infty})$,
as do $\Theta-\tau$ and the difference in the integrals
of $g'(b)$. We also have \eqref{e:tiny} with $X^0$ in
place of $L^1$. Indeed
$\|V\|_\infty\lesssim\|V\|^{1-1/(2h)}$ by splitting
the Fourier sum at $\|V\|^{-1/h}$, and
$(2-1/(2h))r-\lambda_{n+1}\gtrsim j^2$. Integrating each mode through $n$ with diagonal
part $-\lambda_k+g'(b)$ gives
$w'_k=\ta_k^{-1} Z_k+O(j^{-\infty})$, since
$Q_*e^{\lambda_n\tau}\le1$. For $k<n$ even
$Q_*e^{\lambda_k\tau}\le e^{-cj}$, proving \eqref{e:floor}.

We now impose \eqref{e:wider} and \eqref{e:flatrank}.
For a PDE and its projection or two PDE completions of
the same observations in Definition~\ref{d:risk},
suppose one member has $\|\zeta\|\le C$ and put
$p=|\zeta_n|$ for that member. With the common $w=P_K w_0$
and $r_1=R^2-\nn wh^2$, Cauchy--Schwarz gives
\begin{equation}\label{e:budgetbound}
 \|w\|_\infty\le W(p)-D_n r_1/(2R)+O(j^{-\infty}),\qquad
 r_1\|g''(-d+w)\|_\infty\lesssim e^{-E(p)}/E(p).
\end{equation}
Indeed for $t=m_n^{h/2}|w_n|$ the frequencies above $n$
contribute at most $D_n\sqrt{R^2-t^2-r_1}$. Removing $r_1$
increases this by at least $D_n r_1/(2R)$. The remaining
maximum is bounded by \eqref{e:budget} and \eqref{e:floor}
even when $c_np$ exceeds $R$. Since $W(p)\asymp D_n$,
convexity gives an exponent at least
$E(p)(1+c r_1)-o(1)$ in absolute value. Use
$r_1 e^{-cE(p)r_1}\lesssim1/E(p)$.

\subsection{Diffusion during the loss of attraction}
For the smallest excesses in \eqref{e:wider} the slow
modes can change on the time scale of the Riccati equation.
We compute their effect before using the available radius
in \eqref{e:budget}. In this subsection all multipliers
are for the physical contact.

\begin{lemma}\label{l:thermal}
Take $0<x\le C_2$ with $qj^2=O(1)$. Write
\[
 \eta_j=j^{-h}e^{-\tau(\lambda_{n+1}-\lambda_1j^2)}
                                  +O(j^{-\infty}),
 \qquad
 r_q=\begin{cases}q^{\delta_0},&x\ge q^8,\\ q^2,&x<q^8,\end{cases}
\]
where the second summand of $\eta_j$ denotes a nonnegative
error with the indicated bounds. Under the full hypothesis
\eqref{e:wider} one has $r_q=o(j^{-2\alpha_*})$.
At a contact either $\mu_y-\mua_y=O(x)$ or $\|Z\|=O(Q_*)$
implies both and
\begin{equation}\label{e:thermalsingle}
         (\mu_y-\mua_y)/x=\|\zeta\|^2+O(r_q+\eta_j^2),
                 \qquad \|(I-P_{n+1})\zeta\|\lesssim\eta_j .
\end{equation}
For the second hypothesis the fast input can be any small
perturbation of $r_-$. For a pair with both normalized fields
bounded, suppose the hypotheses on the regular strip and
the omissions of Lemma~\ref{l:transfer} hold with $u_*=O(Q_*)$.
Then
\begin{equation}\label{e:thermalpair}
         \delta\mu_y/x=\delta\|\zeta\|^2+
                                   O((\sqrt{r_q}+\eta_j)u_*/Q_*).
\end{equation}
\end{lemma}
\begin{proof}
When $x\ge q^8$ the parameter estimates follow from
\eqref{e:rel} and \eqref{e:pairrelative}, since
$\sup_k|\ell_k-1|\lesssim q^2j^4$, decreasing
$\delta_0$ if necessary. For the higher modes
integrate forward from the initial data with the scalar
potential $g'(b)$ and use \eqref{e:tiny} in $X^0$. This gives
the stated bound on the tail at $\Theta$, in fact for
all $x$ under the second hypothesis. Under the first
hypothesis there is a point in $[-q,0]$ with
$\|V\|=O(Q_*)$ by \eqref{e:energy}, and $\|V\|$ is
nonincreasing by the slow gap.

Suppose $x<q^8$, so $Q_*\le q^5$. We use the coordinate
$b=qs$ on a small fixed interior interval $|b|\le b_2$.
Constants in $e^{C|s|}$ may increase. The following estimates
are in $X^0$. We claim
\begin{equation}\label{e:thermalfield}
 \begin{aligned}
 \|(I-P_{n+1})V(qs)\|&\lesssim Q_* (\eta_j+q|s|)e^{C|s|},\\
 \|V(qs)\|&\lesssim Q_* e^{C|s|},\\
 P_{n+1}V(qs)&=e^{qs\Delta}P_{n+1}Z+O_{X^0}(q^2 Q_*e^{C|s|}),\\
 \|U(qs)\|&\lesssim q Q_* e^{C|s|}.
 \end{aligned}
\end{equation}
Indeed on the negative side use the same high-mode
integration up to $\theta(qs)$ in place of $\Theta$.
The loss is at most $C e^{C|s|}$ since
$q\lambda_{n+1}=O(1)$ and $\Theta-\tau=O(j^{-\infty})$.
On the positive side use the slow gap and bounded source
in units of $Q_*$. On the low projection integrate
backward from $Z$ for $s<0$, with generator norm $O(1/q)$
and reaction of norm $O(\|V\|)$. The high-mode estimate
and Gronwall give the second line. In the low equation
replacing $1/H$ by one in front of $\Delta$ now costs
at most $C q^{-1}(b^2+\|V\|^2)\|V\|$ in the $b$ clock.
Also $\|V\|_\infty\lesssim Q_*^{1/2}e^{C|s|}$
by interpolation. Since $g'(0)=0$, the slow reaction on
$Q$ has norm $O(q Q_* e^{C|s|})$. Integrating from zero
gives the third line. The negative time exponential is
used only on the low projection.

For the fast fluctuation first use the heat gap with
forcing $O(\|V\|)$. A lag of $l$ in fast time changes
$s$ by $O(ql)$, so $\|U\|\lesssim Q_* e^{C|s|}$
on a shorter fixed interval. Earlier transients are
negligible since $|\log Q_*|=O(1/q)$. Now
$|a|\lesssim q+|b|$ there by tracking and
Lemma~\ref{l:shape}, and interpolation gives
$\|\mathcal W\|_\infty\lesssim q e^{C|s|}$.
Thus $f_v=O(q e^{C|s|})$ on the fluctuation segments.
A second use of the fast gap gives the last line of
\eqref{e:thermalfield} on shortening again.

Equations~\eqref{e:pair}--\eqref{e:gauss} against the
homogeneous solution first give
$|\mu_y-\mua_y|\lesssim x$, since Gaussian tails outside
a fixed neighborhood of zero are $O(e^{-c/\ep})$.
Thus $\mu_y=1+O(\ep)$ by \eqref{e:series}.
Subtract $r^{[1]}(b)$ of \eqref{e:series} from the mean
in \eqref{e:clock}. The residual in the equation for
$\ep(a-r^{[1]})'$ is $O(\ep^2+\|\mathcal W\|^2)$.
Integrating from the left up to zero and from the right
down to zero with the divided derivative kernels of
\eqref{e:gauss} yields $a(qs)=r^{[1]}(qs)+O(q^3 e^{C|s|})$
on a smaller fixed interval. Indeed for $|t|\ge|s|$
the integral of $e^{-c(t^2-s^2)+C|t|}$ is $O(e^{C|s|})$.

By \eqref{e:series},
$2r_1(0)+f_{u\ep}(0,0,0)=r''(0)-f_{v\ep}(0,0,0)$
since $g'(0)=0$. Expanding $A_{12}$ with $g_u=0$ gives
\[
 A_{12}(qs)=2qs+q^2(a_\diamond+c_\diamond s^2)
                                          +O(q^3 e^{C|s|}).
\]
Hence
\begin{equation}\label{e:thermalgauss}
 \frac{\omega(qs)}{H_1}=
 e^{-s^2}(1-q(a_\diamond s+c_\diamond s^3/3))
                                      +O(q^2 e^{-c s^2+C|s|}).
\end{equation}
Indeed the second-order Taylor error for the exponential
is at most half the squared change in the exponent times
the larger exponential. Use \eqref{e:gauss} and
$H_1=1+O(q^2 e^{C|s|})$. The first correction to the
denominator integral vanishes by oddness.

For a pair use just the coarse estimate \eqref{e:boundpair}
of Lemma~\ref{l:transfer}, whose proof does not use a
lower bound on $x$. It gives
$\|\delta V'\|+\nn{\delta Z}2\lesssim u_*$, hence
\[
 P_{n+1}\delta V(qs)=e^{qs\Delta}P_{n+1}\delta Z+
                                      O_{X^0}(q u_* e^{C|s|}).
\]
In \eqref{e:pair} put
$D_0=-(1-q b_\diamond s)\delta\|e^{qs\Delta}P_{n+1}Z\|^2$.
Then for a pair, and respectively against the homogeneous
solution,
\[
 \begin{aligned}
 |D_{12}-D_0|&\lesssim(q+\eta_j)Q_*u_* e^{C|s|},\\
 |D_{12}-D_0|&\lesssim(q^2+\eta_j^2)Q_*^2 e^{C|s|}.
 \end{aligned}
\]
For the pair use \eqref{e:thermalfield} on one factor in
the difference of squares and the $O(q e^{C|s|})$
remainder coefficient in \eqref{e:quadratic}. For the
second bound expand at the means. The coefficient of
$\|V\|^2$ is $-1+q b_\diamond s+O(q^2 e^{C|s|})$,
since $\ep |a'|=O(q^2 e^{C|s|})$. The mixed coefficient
is $O(q e^{C|s|})$, $\|U\|$ gains a factor $q$ and the
cubic terms gain $O(Q_*^{1/2}e^{C|s|})$ by interpolation.
Use the squared high tail in \eqref{e:thermalfield}.

For $t=q\lambda_k$, $k\le n$, completing the square gives
\[
 \frac1{\sqrt\pi}\int_\R e^{-s^2-2ts}(1,s,s^3)\dd s
                         =e^{t^2}(1,-t,-t^3-3t/2).
\]
Combining with \eqref{e:thermalgauss} gives precisely
$\ell_k^2$ through order $q$ with uniform error $O(q^2)$.
For the pair keep the factor $u_*$ on the exterior tails
by \eqref{e:boundpair}. Restoring the modes above $n$
with weight one costs at most the stated errors. This
proves \eqref{e:thermalsingle} and \eqref{e:thermalpair}.
\end{proof}

\subsection{The flat multiplier in the projection error}
We return to the one-member estimate \eqref{e:budgetbound}.
Assume \eqref{e:flatrank} and compare a PDE with its projection
or two PDE inputs sharing the observations in Definition~\ref{d:risk}.
Choose either member with $\|\zeta\|\le C$ and take $p=|\zeta_n|$
from that member alone. With $U_p=Q_*A_N(p)$ we claim
\begin{equation}\label{e:flatsignal}
 \nn{\delta Z}i\lesssim_i U_p,\qquad
                    |(\delta Z)_n|\le O(j^{-\infty})U_p
\end{equation}
for every fixed spatial order $i$. The first bound holds
also on a regular negative strip for the slow field and
for the elapsed slow time at equal mean.

Both inputs have the same $w=P_Kw_0$, and each has squared
norm at most $r_1$ above this cutoff. Thus \eqref{e:budgetbound}
controls the common background even when the other section
value is unknown. For two completions we subtract their
comparisons to the common projection using this same bound.

We use Step 1 of Lemma~\ref{l:row} for the scalar adjoint
with potential $g'(v)$, estimating the remainder anew.
By \eqref{e:flatpowers} and \eqref{e:flatrank},
$U_p=R_N e^{-E(p)}/E(p)\gtrsim N^{-C}$ for some fixed $C$,
so $O(N^{-a_*})=o(U_p)$ for $a_*$ large enough.
At either rank let $z$ be the slow difference from the
background with input $w$. Up to $\theta_1=N^{-1}$ the
segment between these two fields stays within $O(N^{-\delta_1})$
of $-d+w$ in supremum norm for some $\delta_1>0$.
Indeed the initial tail is $O(K^{1-h})$ in $X^1$, and
the bounded $X^0$ velocity gives $O(\theta_1^{1/2})$ in
$X^1$ by interpolation.
Thus by \eqref{e:budgetbound} on this time interval,
\begin{equation}\label{e:flattail}
       |g'-g'(-d)|+|g''|+|g'''|\lesssim j^{C}e^{-E(p)}.
\end{equation}
This follows by maximizing the differentiated exponential
on $|v+d|\le W(p)+O(j^{-\infty})$.

The scalar perturbation equation has bounded potential.
Writing $z_f=e^{\theta\Delta}z(0)$ we obtain
\[
 \sup_\theta\nn z1\lesssim K^{1-h},\quad
 \int_0^{T_{\rm test}}\|z\|\dd\theta+\|z-z_f\|_{L^2_\theta X^0}
                                                     \lesssim K^{-h-2}.
\]
The free wave has the asserted time integral by its frequency
support. Duhamel and Gronwall give the same for $z$ and
then the bound on the remainder. Moreover from $\theta_1$
onwards,
\[
 \|z\|\lesssim e^{-c K^2/N}K^{-h}
                      +j^{C}e^{-E(p)}K^{-h-2}.
\]
Indeed before $\theta_1$ use the linear rate $g'(-d)$
and \eqref{e:flattail} for the remaining integral, then
apply Gronwall. Thus the integrated nonlinear remainder
after $\theta_1$ is $o(U_p)$, since
$K^{-2h-4}/R_N$ gains a power of $N^{-1}$.
Before $\theta_1$ replacing $z^2$ by $z_f^2$ and omitting
higher terms cost $O(j^C e^{-E(p)}K^{-2h-3})$ by
\eqref{e:flattail}. Freezing $g''$ and the adjoint at
entry gains a fixed power of $N^{-1}$ on
$j^C e^{-E(p)}K^{-2h-2}$, by the time regularity used
in Step 3 of Lemma~\ref{l:row}. Take $\vartheta$ sufficiently
close to one in all these estimates.

Finally, in the difference of free squares a pair with one
index below $N/2$ uses a coefficient tail costing arbitrary
powers of $N^{-1}$ by the smooth background estimates.
Consequently, for the PDE minus projection,
\begin{equation}\label{e:flatrow}
 2\av{\phi\,\delta v(T_{\rm test})}
     =\int_0^\infty\av{Yg''(-d+w)[C(\theta)^2]}\dd\theta
                                      +o(U_p).
\end{equation}
In \eqref{e:density} the right side can now be multiplied
by $r_1$, since the entire squared norm above $K$ is at most
$r_1$. Equation~\eqref{e:budgetbound} gives the required
bound. Apply \eqref{e:improve} with $G_N=R_N$ and $u_*=U_p$.
The power bound was verified above, and
$\log(R_N/U_p)=E(p)+\log E(p)=o(1/\ep)$ by \eqref{e:flatpowers}.
The scalar equation therefore gives \eqref{e:flatsignal}
by the continuation in Section~\ref{s:fields}, with the
$n$th coefficient estimate obtained by taking $i$ arbitrarily
large. At common parameter the same improvement for prescribed
fast data and their projections gives $O_i(U_p)$ in both fields
at a fixed interior negative mean. For $\fast$ and two
completions, the projected fast data agree by observation.

\subsection{Attaining the radius with a separate first mode}
For the lower bounds it suffices to consider
\begin{equation}\label{e:allowedp}
 0\le p\le\min(p_*,1-j^{-2\alpha_*}),\qquad
                 p=0\ \text{if } j-n>1/2 .
\end{equation}
Indeed all three maxima in \eqref{e:max} are preserved up
to bounded factors. Near $p=1$ the logarithmic derivative
of $A_N$ is $O(j^{\sigma-1})$ if $p_*\ge1/2$ by
\eqref{e:budget}, and vanishes there otherwise.
Lowering $p$ increases $\beta(p)$ and $m_n^{-xp^2/\ell_n^2}$.
If $j-n>1/2$ then $c_n\le e^{-cj}$, so $E(p)=E(0)+o(1)$
uniformly. Thus we can use $p=0$ in that case.
In particular $\beta(p)\gtrsim j^{-\alpha_*}$.
Take a base with fast datum $r_-+r_f$ for $\fast$.
For $n<k\le j^{C_3}$ prescribe positive slow coefficients
proportional to $m_k^{-h}$ with total squared $X^h$ norm
\begin{equation}\label{e:alloc}
    R^2-t(p)^2-2r_2,\qquad r_2=c_3/E(p)
\end{equation}
for fixed small $c_3>0$ and fixed large $C_3$.
Set higher coefficients to zero. These coefficients maximize
evaluation at the left endpoint for their support and norm.

First determine the remaining coefficients by prescribing
only
\begin{equation}\label{e:terminal}
                        P_{n+1}V(\tau)=Q_* p e_n/\ell_n .
\end{equation}
Use weight $e^{r\theta}$ with $r=\lambda_n+\Lambda$ and
large fixed $\Lambda$. For a proposed fluctuation solve
the mean forward. The low modes through $n$ are integrated
backwards and higher modes forwards, with integral norms
$1/\Lambda$ and $1/(\lambda_{n+1}-r)$ as upper bounds.
The weighted $X^h$ terminal norm is at most
$C_\Lambda c_n p=O_\Lambda(j^{-1/2})$ by $p\le p_*$.
The mean is Lipschitz in the unweighted fluctuation
by Gronwall and its change in the $Q$ equation multiplies
a current fluctuation. Thus the two integral operators
give a contraction on a small fixed weighted $X^h$ ball,
first choosing $\Lambda$, then $j$ large. The weighted
$X^0$ norm is $O(j^{-h})$ by the same estimates since the
high initial data have this order and the terminal norm
gains $m_n^{-h/2}$.

The proof of \eqref{e:tiny} now holds with upper limit
$\tau$. It holds also in $X^1$ since the squared weighted
$X^h$ bound controls $e^{2r\theta}\nn{F_2}1$ and all fixed
derivatives of $g''$ gain every power of $1/j$ up to
$\theta=1/j$. We obtain
\[
 m_n^{h/2} w_n=t(p)+O(j^{-\infty}),\qquad
             \nn{P_n w}h=O(j^{-\infty}).
\]
Here $w$ denotes this finite input. The time $\Theta$ at
mean zero differs from $\tau$ by $O(j^{-\infty})$, by the
mean estimate and positive speed. At this section the
modes of $\zeta$ through $n$ equal $p e_n$ up to
$O(j^{-\infty})$ in $X^1$.
For the higher modes,
\begin{equation}\label{e:highbase}
  \nn{(I-P_{n+1})\zeta}i\lesssim
    j^{i-h}e^{-\tau(\lambda_{n+1}-\lambda_1 j^2)}
                 +O(j^{-\infty}),\qquad i=0,1.
\end{equation}
Indeed their diagonal propagator from entry is bounded by
$C e^{-\lambda_{n+1}\theta}$ and
$e^{-\lambda_{n+1}\tau}\le Q_*$. Apply the $X^1$ version
of \eqref{e:tiny} up to $\min(\Theta,\tau)$ with the
same estimate for the higher modes. If $\Theta<\tau$,
integrate the low modes back over the short difference,
using $e^{\lambda_{n+1}|\tau-\Theta|}=1+O(j^{-\infty})$
and $e^{-2r\Theta}=O(j^{-\infty})Q_*$. If $\Theta>\tau$,
use forward evolution from $\tau$ and the $O(Q_* j)$
bound in $X^1$ there. In both cases the nonlinear integral
in the higher modes costs $O(j^{-\infty})Q_*$ by
\eqref{e:tiny}, or by the short forward interval and
the $X^1$ bound there. The low modes on that interval
have $X^1$ derivative $O(j^3 Q_*)$.
In particular the higher tail in \eqref{e:highbase} is
$O(j^{-\infty})$ if $j-n\le1/2$.

We now add $Q_* z e_1/(\ell_1\ta_1)$ at \emph{entry}, with
$0\le z\le2\beta(p)$. Here $\ta_1=\Tr_1(0,-d)$ is the
first-mode multiplier from entry to zero mean.
Prescribing this low mode along
with \eqref{e:terminal} would incur the weight
$e^{r\tau}Q_*$, which need not be small when $j$ is near
an integer. To estimate the forward addition, the potential
$g'(v)$ of the original base differs from $g'(b^0(\theta))$
by $O(j^{-\infty})$ in $X^1$ through $\tau$, where $b^0$
is the homogeneous mean. Up to $1/j$ this follows from
flatness, and later from weighted decay and the mean estimate.
The same bound holds on the segment to the modified base
by its $O(Q_*)$ change in $X^1$ and smooth composition.
Thus Duhamel gives the change $Q_* z e_1/\ell_1+
O_{X^1}(j^{-\infty})Q_*$ at $\tau$ by the homogeneous
multiplier. The change in section time is
$O(j^{-\infty})Q_*$ since this leading term has zero mean.
The same calculation at the original $\Theta$ follows
by the bounded linear evolution over the small extra time
or restriction to a shorter interval. Bounded interior
velocity gives, on the modified base,
\begin{equation}\label{e:baseflat}
        P_{n+1}\zeta=p e_n+z e_1+O_{X^1}(j^{-\infty})
\end{equation}
and \eqref{e:highbase}. All estimates are uniform in $z$.

The squared radius remaining at entry exceeds $r_2$ and
the modified base has
\[
 w(0)=W(p)(1+O(1/E(p))),\qquad
                   g''(-d+w(0))\asymp e^{-E(p)} .
\]
Here zero denotes the spatial endpoint. Truncating $D_n$
at $j^{C_3}$ loses $o(1/E(p))$ relatively for $C_3$ large,
and the loss in \eqref{e:alloc} is $O(1/E(p))$.
Add omitted waves as in \eqref{e:sample} starting at $N$,
at the left endpoint, with squared norm $r_2$.
Equation~\eqref{e:flatrow} for the enlarged PDE minus the
base, \eqref{e:Y} for mode one, and \eqref{e:transport}
for the slow equation give
\begin{equation}\label{e:attain}
       (\delta Z)_1/Q_*\gtrsim A_N(p),\qquad
       \nn{\delta Z}i/Q_*\lesssim_i A_N(p).
\end{equation}
The sampling error gains a power of $N^{-1}$ on
$j^C e^{-E(p)}$ in the multiplier by \eqref{e:flattail}.
In applying \eqref{e:flatsignal} the $O(j^{-\infty})$
error in $p$ changes $E(p)$ by $o(1)$, since $c_n$
grows at most polynomially. The base has frequencies
only through $j^{C_3}$. At ranks satisfying \eqref{e:flatrank}
its regular projection errors are $O(N^{-a_*})$ for every
fixed $a_*$ by Step 1 of Lemma~\ref{l:row}. The same holds
for contacts by \eqref{e:boundpair}, increasing the power
first to absorb $1/q$.

\subsection{The effect of an elliptic fast entrance}
For $\stat$ compare first with the fast input prescribed as
data, then change the fast input at fixed slow field. The
first comparison uses \eqref{e:flatsignal}. The second can
be larger at very high ranks. Put $F_N=M^{-h}$.
The change $\psi$ of the fast input satisfies
$\nn\psi{-h}\lesssim F_N$ by \eqref{e:staticbound}.
The same bound holds for the difference of equilibria of
two PDE completions by inserting their common projection
and bounding their high tails.

\begin{lemma}\label{l:memory}
For $g=g(v)$, varying this fast input at fixed slow history
on a band changes the contact parameter by at most $C K_N$.
If $N\ge e^{c_1/\ep}$ for fixed $c_1>0$, add just
$b_2 m_N^{-h/2}e_N$ to a slow input $Q_* z e_1/\ta_1$
with bounded $z$ and small fixed $b_2>0$. Changing from
the old PDE equilibrium to the new one, with the enlarged
slow input fixed, increases the parameter by order $K_N$.

At common parameter, on any fixed interval $[b_0,-\kappa]$
without a band assumption, the change in $u$ at mean $b$
is bounded in $X^h$ by
\begin{equation}\label{e:incoming}
                   C_\kappa e^{(S(b)-S(-d))/\ep}F_N .
\end{equation}
For the recomputation at rank $N$ with the single omitted
cosine and $z=0$, the order is attained in the mean at $b_0$.
\end{lemma}
\begin{proof}
Interpolate linearly in the fast input with derivative $\psi$.
The contact construction and Lemma~\ref{l:slope} hold for
these small fast data independently of the entrance rule.
The arrival time $T_e$ in physical time is fixed by $v$.
For $h_*=f_u(u,v,\ep)$ the normalized backward adjoint satisfies
\[
 -\dot\phi=\Delta\phi+P((h_*-\ell)\phi),\qquad
 \ell=\av{h_*\phi},\qquad \phi(T_e)=1 .
\]
Its mean stays one. The gap on $Q$ bounds
$\nn{\phi-1}h\lesssim d$ by continuation while $\nn\phi h\le2$,
since $\nn{h_*}h\lesssim d$. Pairing the variational equation
with $e^{-\int_0^t\ell}\phi$ gives the derivative with respect
to the interpolation parameter $\eta$,
\begin{equation}\label{e:adjmemory}
 \partial_\eta\mu_y=-\frac{\av{\phi(0)\psi}}{I},\qquad
 I=\ep\int_0^{T_e}\exp\left(-\int_0^t\ell(l)\dd l\right)\dd t .
\end{equation}

\head{The incoming exponent}
We show $I\gtrsim q e^{S(-d)/\ep}$ without losing a power of
$q$. Write $p(b)=f_u(r(b),b,0)$ in this proof. The separate
slow equation gives
$\partial_\theta\|V\|^2\le-2(\lambda_1-Cd)\|V\|^2$.
On $b\le-Kq$ put $D_v=\|V\|^2-\|Z\|^2\ge0$,
$z_a=a-r$. We have
\begin{equation}\label{e:memscalar}
 \dot z_a=-k(t) z_a+F(t),\qquad
 c|b|\le k(t)\le C d,\qquad
 F(t)\le-\tfrac12 D_v+C\ep(|b|^\delta+q^\delta)+Ce^{-c_d t}
\end{equation}
for some $\delta>0$.
Indeed use the negative divided derivative of $f(a,b,0)$
between $r$ and $a$, and subtract $\ep r'H$.
The term $\ep(\mu-1)$ equals $\|Z\|^2+O(\ep q^\delta)$
by \eqref{e:rel} at $x=1$. The remaining constant terms
cost $O(\ep(|b|+\ep+\|V\|^2))$. In the fluctuation
terms the coefficient of $-\|V\|^2$ is $1+O(d)$ and its
error is $O(|b|^\delta)$ near zero by \eqref{e:shape}
and interpolation. Also
$\|U\|^2\le C d^2\|V\|^2+C\ep^2+Ce^{-c_d t}$ by
\eqref{e:gapfast} and its proof down to entry.
Near zero $d^2$ here can be replaced by $C |b|^\delta$
using the small $f_v$ over the preceding interval of
length $|b|$ in the mean coordinate. These bounds give
\eqref{e:memscalar} on writing $\|V\|^2=D_v+\|Z\|^2$.

The initial term and the positive error terms integrated
by the kernel of \eqref{e:memscalar} have bounded total
$L^1$ norm in physical time. In fact the integral in $t$
from a source at $l$ to $b=-Kq$ costs $C/|b(l)|$,
since $\int_l^t |b|\dd t'\gtrsim(t-l)|b(l)|$ by the
speed bounds. Use $\int_{Kq}^d(r^\delta+q^\delta)\dd r/r
\lesssim1$ and the exponential decay at entry. Conversely
the kernel has integral at least $c/d$ except on the last
$1/d$ units of physical time, by $k\le Cd$. Thus the
negative convolution of $D_v/2$ has integral at most
$-(c/d)\int D_v\dd t+C_d$ up to $-Kq$.

By the backward gap estimate on $Q$,
$\|\phi(t)-1\|\lesssim\int_t^{T_e}e^{-c(l-t)}\|Qh_*(l)\|\dd l$.
Consequently the integral of
$|\av{Qh_*(\phi-1)}|$ up to a time $T'$ costs at most
$C\int_0^{T'}\|Qh_*\|^2\dd t+C$, including the bounded
contribution from later times. Taylor expansion gives
\[
 \av{h_*}-p H/H_0=(2+O(d))z_a+O(\ep+\|\mathcal W\|^2),
           \qquad \|Qh_*\|\lesssim\|\mathcal W\|.
\]
The integrals of the errors are bounded by
$C_d+C\int D_v\dd t$, with the coefficient $C$ independent
of small $d$ by the fast gap. They are absorbed by the
negative term just obtained. On $-Kq\le b\le0$ both rates
are $O_K(q)$. Hence for $-q\le b(t)\le0$,
\[
             \int_0^t\ell\dd l
                  \le C+(S(b(t))-S(-d))/\ep .
\]
This proves the asserted lower bound on $I$.

\head{A single omitted mode}
For the indicated low datum plus a cosine at exponential
rank, $\|V\|\lesssim q$ and
$|\,\|V\|^2-\|Z\|^2|\lesssim \ep|b|+O(q^k)$ for any
fixed $k$ on the incoming interval. Indeed the low datum
alone has $\nn V2=O(q)$ by slow Gronwall, and the added
wave changes the field in $X^0$ by $O(N^{-h})$.
Thus the argument for \eqref{e:memscalar} now gives
$\int|z_a|\dd t=O(1)$ on the incoming interval, bounding
the source in absolute value. The preceding adjoint
calculation gives the reverse exponent bound at zero.
The weight in \eqref{e:adjmemory} relative to its value
at zero is bounded by $C e^{-c b^2/\ep}$ by
\eqref{e:shape}, since $\ell=2a+O(a^2+b^2+q)$ on this
input. Hence $I\asymp q e^{S(-d)/\ep}$.
Also $\nn{\phi(0)-1}h=o(1)$ since $\nn{Qh_*}{h-1}=o(1)$
by Gronwall and the fast gap from the small $X^{h-1}$
fluctuations, using one heat gain in the adjoint.

The fast mean change at entry is
\begin{equation}\label{e:cosmean}
        \av\psi=-\left(\frac{f_{vv}}{2p_-}+o(1)\right)b_2^2 F_N .
\end{equation}
Indeed the low background is bounded in every fixed order,
so its linear response in the mean to the omitted cosine
is $O(N^{-k})$ for each fixed $k$ by the adjoint elliptic
inverse. The fast change in $X^0$ is $O(N^{-h-2})$, so
all quadratic terms with a fast change are $o(F_N)$.
The remaining squared slow wave has mean $b_2^2F_N$ and
the elliptic mean inverse at the limiting constant is
$-1/p_-$. This gives \eqref{e:cosmean}. Pair with
$\phi(0)$ in \eqref{e:adjmemory}, using $\nn\psi{-h}\lesssim F_N$,
to obtain the positive lower bound.

\head{Incoming paths}
For \eqref{e:incoming} first smooth the fast difference
from $X^{-h}$ to $X^h$ over one fast unit, by successive
heat gains with $X^h$ multipliers. Its cost is $O(F_N)$.
At equilibrium $u_e=\Us_P(v)$ and negative $b$ the mean
satisfies $\av{u_e}-r\le-c d^{-1}\|V\|^2$, by averaging
as for \eqref{e:energy} and the upper bound $Cd$ on
the magnitude of the divided derivative.
Thus $h_e=f_u(u_e,v,0)$ satisfies
\[
 \av{h_e}\le p-c d^{-1}\|V\|^2,\qquad
                 \|Qh_e\|\lesssim d\|V\|
\]
by \eqref{e:elliptic} and $f_{uv}=O(d)$.
The quadratic form of $\Delta+P h_1$ on the unit sphere
in $PX^0$, for small real potential $h_1$, is bounded
above by $\av{h_1}+C\|Qh_1\|^2$ by splitting off the
mean and using the gap. Up to $-\kappa$ the divided
potential of the two fast solutions differs from $h_e$
by $O_\kappa(\ep+e^{-c_\kappa t})$ in $X^0$ by
\eqref{e:track}. Since $H-H_0=O(\|V\|^2)$ the form is
at most $p H/H_0+C_\kappa(\ep+e^{-c_\kappa t})$.
Integration and smoothing over a final fast unit prove
\eqref{e:incoming}. For a single omitted cosine without
low input, the PDE equilibrium has frequencies only at
multiples of $N$ by the elliptic contraction. Both projected
inputs are constant. Equation~\eqref{e:cosmean} and scalar
integration, with the same integrable rate error, give
the reverse bound.
\end{proof}

\subsection{Decision at an arbitrary positive margin}
Take a pair as in \eqref{e:flatsignal} with $A_N(p)=O(1)$.
The one bounded member suffices, since now
\[
 \|\zeta_2-\zeta_1\|\lesssim U_p/Q_*=A_N(p)=O(1).
\]
Thus both section values are $O(Q_*)=O(q)$, so both
contacts exist on a sufficiently large fixed band.
We first compare with prescribed fast data. In case $\stat$
use the full equilibrium and its projection, or keep one
equilibrium for both PDE completions. These are small fast
data as allowed in Lemma~\ref{l:thermal}, and $Z$ is
unaffected. The incoming estimate following \eqref{e:flatrow}
holds at the common parameter of either contact with
$u_*=U_p=O(Q_*)$. Interior omissions are $o(q^k U_p)$
for every fixed $k$, since they cost arbitrary powers of
$1/N$ and $\log(1/q)\le\lambda_1\tau j^2+O(1)=O(\log N)$.
We can therefore apply \eqref{e:thermalpair}. For $\stat$
we then change the prescribed fast datum to the required
equilibrium at fixed slow history. Lemma~\ref{l:memory}
bounds this last change, giving
\begin{equation}\label{e:flatdiff}
 \frac{\delta\mu}{x}=\delta\|\zeta\|^2+
              O((\sqrt{r_q}+\eta_j) A_N(p))+\ind_{\stat}O(K_N/x).
\end{equation}

For the base \eqref{e:baseflat} the normalized excess is
\begin{equation}\label{e:normalized}
        (\mu_{\rm base}-\mua)/x=p^2+z^2+O(\eta_j^2+r_q)
\end{equation}
by \eqref{e:highbase} and \eqref{e:thermalsingle}. For $p$ in
\eqref{e:allowedp} the error is $o(\beta^2)$ with
$\beta=\beta(p)$. Indeed $\eta_j=O(j^{-\infty})$ if
$j-n\le1/2$ and otherwise $\beta=1$, while
$r_q=o(j^{-2\alpha_*})$. Continuity permits tuning the
excess to $(1-\alpha_1)x$ with $z\asymp\beta$ for
$0\le\alpha_1\le\beta^2/4$. If the added block starts at
$N'$ satisfying \eqref{e:flatrank} and $A'=A_{N'}(p)=O(1)$, the
normalized increase is at least
\begin{equation}\label{e:flatlower}
        c_4(\beta A'+(A')^2)-C_4\ind_{\stat}K_{N'}/x .
\end{equation}
Indeed the cross term in \eqref{e:flatdiff} with the first
mode is at least $c\beta A'$ by \eqref{e:attain}, the
$n$th change is $O(j^{-\infty})A'$ and the remaining cross
terms cost $o(\beta A')$ by \eqref{e:highbase} and
\eqref{e:allowedp}. The square of the
change also has a positive lower bound in units of $(A')^2$.

For $\stat$ a separate construction applies if
$K_N/x\gtrsim A_N(0)$. This implies $N\ge e^{c/\ep}$ by
\eqref{e:flatpowers}, since $|\log x|=O(1/q)$. Use the low input and single cosine
of Lemma~\ref{l:memory}. The prescribed comparison costs
$o(x A_N(0))$ in parameter. In fact the multiplier at this
base in \eqref{e:flatrow} is $o(e^{-E(0)}/E(0))$, and
the remainder there is $o(Q_* A_N(0))$ since the normalized
$n$th mode of the low base is $O(j^{-\infty})$ by smooth
linearization. Use \eqref{e:flatdiff} before recomputation.
Consequently the net increase has order $K_N$ with positive
sign. The low coefficient again tunes the base near
normalized excess one.

\begin{proof}[Proof of Theorem~\ref{t:flat}\,(1)--(2)]
\partlabel{1}
Write $u=m/x$. We first prove sufficiency for the two
information requirements, then give the lower bounds.

\step{1}{Direct evolution}
Either condition in \eqref{e:flatbinary} implies
\eqref{e:flatrank} by \eqref{e:rankreason} at $p=0$. If the decisions differ,
the member with the event has contact excess at most $x$.
Use $p=|\zeta_n|$ for this member. By \eqref{e:thermalsingle},
$\|\zeta\|^2\le1+O(r_q+\eta_j^2)$. Put
\[
 p'=\begin{cases}
 \min(p,1-j^{-2\alpha_*}),&j-n\le1/2,\\
 0,&j-n>1/2,
 \end{cases}
                     \qquad \beta'=\beta(p').
\]
Then $\beta'\gtrsim j^{-\alpha_*}$,
$\|\zeta-\zeta_n e_n\|\lesssim\beta'$ and
$A_N(p)\lesssim A_N(p')$ by the derivative estimate
after \eqref{e:allowedp}. The direct criterion implies $A_N(p)=o(1)$.
We can now use \eqref{e:flatsignal} and \eqref{e:flatdiff}.
The cross term outside mode $n$ costs $O(\beta'A_N(p'))$,
and the change at $n$ costs $O(j^{-\infty})A_N(p')$. Hence
\begin{equation}\label{e:flatcompare}
 |\delta\mu|/x\lesssim
  \beta'A_N(p')+A_N(p')^2+\ind_{\stat}K_N/x .
\end{equation}
The right side is $o(u)$, excluding any wrong answer on
a required input.

\step{2}{All completions}
Suppose two PDE completions require opposite decisions at
distances at least $c_0 m$. Use the same $p,p'$ for the
one with the event. This time $\beta'^2\gtrsim u$ because
$\|\zeta\|^2\le1-c_0 u+O(r_q+\eta_j^2)$ and
$r_q+\eta_j^2=o(\beta'^2)$.
The optimal criterion implies $\beta'A_N(p')=o(u)$ and
therefore $A_N(p')^2=o(u)$. In particular $A_N(p)=o(1)$
and the same comparison \eqref{e:flatcompare}
excludes such a pair. One predictor works for all $c_0$.
For each answer take the supremal distance from contact
among all completions giving that answer, using zero for
an empty set and infinity for a completion off the band.
Both suprema cannot be infinite, since a true event
has distance at most $x$ by minimality. Choose the
answer with larger supremum, breaking ties arbitrarily. An error at distance at least $c_0 m$ would
supply an opposite completion at distance above $c_0m/2$.

\step{3}{Indistinguishable inputs}
On a subsequence of failure the maxima in \eqref{e:max}
may be taken up to fixed factors with
$p$ as in \eqref{e:allowedp}. First assume $\ind_{\stat}K_N/x=o(u)$.
If $O_*\gtrsim u$, choose such a $p$ with $\beta^2\gtrsim u$
and $\beta A_N(p)\gtrsim u$. Increase the omitted index
to $N'\ge N$ until $\beta A'\sim c_5u$ with a sufficiently
small fixed $c_5>0$. This is possible by consecutive ratios,
with \eqref{e:flatrank} at $N'$ by \eqref{e:rankreason}
since $A_{N'}(0)\lesssim j^{\alpha_*}u$. Thus $A'\lesssim\beta$. Use
\eqref{e:normalized} with $\alpha_1$ a small positive
multiple of $u$. Equation~\eqref{e:flatlower} gives opposite
decisions both at distances bounded below by a fixed
multiple of $m$. The observations agree even through $N'-1$.

\step{4}{A wrong projected answer}
Still assuming $\ind_{\stat}K_N/x=o(u)$ for \eqref{e:memory},
suppose $G\gtrsim u$ but $O_*=o(u)$. Then \eqref{e:flatrank} holds.
Choose $p$ for $G$ up to a constant factor and $N'=N$ if
$A_N(p)\le1$, increasing it to have $A'\asymp1$ otherwise.
Put $s_*=\beta A'+(A')^2\gtrsim u$ and take
$\alpha_1$ a small positive multiple of $\min(\beta^2,s_*)$.
The enlarged PDE input fails to have the event at distance
at least $c_6 m$ by \eqref{e:flatlower}. Its projected
input is the projection of the base. That contact lies below
$\mu$ by $(1+o(1))\alpha_1 x$, since the base projection
costs arbitrary powers of $1/N$ and $\alpha_1 x\gtrsim N^{-C}$
by \eqref{e:flatpowers}, \eqref{e:flatrank} and
$|\log x|\lesssim j^2$. This projected
contact need not meet the margin.

\step{5}{The equilibrium term}
If $K_N/x\gtrsim u$ for $\stat$, pass to a subsequence
with either $K_N/x=o(A_N(0))$ or $A_N(0)\lesssim K_N/x$.
In the first case use $p=0$ with
$A'\sim\sqrt{(K_N/x)\min(1,A_N(0))}$ at an increased index.
This is possible since $K_N/x=o(1)$ and $A_N(0)$ dominates
$K_N/x$. In fact $N'\ge e^{c/\ep}$ by \eqref{e:flatpowers},
and $K_{N'}/x\le K_N/x=o(A')$ in \eqref{e:flatlower}.
In the second case use the single cosine construction
following \eqref{e:flatlower}. In each case tuning the
base below $\mu$ by a small fixed multiple of $m$ gives
opposite decisions at the required distances.

\partlabel{2}
The normalized quantity for the sign is exactly $\|\zeta\|^2$.
The proof therefore applies with $u=1$, without the error
in \eqref{e:thermalsingle} or either error term in
\eqref{e:flatdiff}. Theorem~\ref{t:passage} gives the
physical alternatives at these fixed margins.
\end{proof}

\section{Errors up to the actual first hit}\label{s:paths}
We prove part (3) of Theorems~\ref{t:mixed} and \ref{t:flat}.
Up to a fixed small positive section we can afford a rough
forward estimate. Beyond it we invert the contact map at
every intermediate section, including sections where one
solution has already stopped.

\subsection{The positive part of the fast mean}\label{s:positive}
For a prescribed parameter with $x=\mu-\mua_{\rm c}$ put
\begin{equation}\label{e:pathscale}
 \mathcal E_N=
 \begin{cases}
 e^{S(B)/\ep}\sqrt{x}\,U_N,&\eqref{e:mixedhyp},\\
 (xT+\ind_{\stat}K_N)/w_B,&\eqref{e:flat}.
 \end{cases}
\end{equation}
For the upper bound it suffices by boundedness to consider
$\mathcal E_N\to0$. Then $N\ge e^{c_1/\ep}$ for some
$c_1>0$ by \eqref{e:range} and \eqref{e:cost}, or by
$T\ge A_N(0)$, \eqref{e:wider} and \eqref{e:flatpowers}. Thus $U_N/Q_*$
in the mixed case or $\sup_p A_N(p)$ in the flat case is
exponentially small. For $\kappa\le b\le B$ with $\kappa>0$
fixed define $\J_b$ as for $\J_B$, using $\rho$ after a
prior hit.

If $\J_b^{(1)}>\J_b^{(2)}$ for the PDE and its projection
in some order, then for any strictly intermediate $y$,
\[
      \mu_y^{(1)}(b)\le\mu<\mu_y^{(2)}(b),\qquad
      \mu_y^{(1)}(b)-\mua_y(b)\le x+O(w_b).
\]
Indeed the first input is on a band by Theorem~\ref{t:passage}\,(1).
The reduced estimate in \eqref{e:mixedupper}, or
\eqref{e:coarse} continued to zero as in Section~\ref{s:fields}
for $g=g(v)$, gives $\|\delta\Zr\|=o(q)$. Hence both inputs
lie on a fixed band.
The second inequality uses Theorem~\ref{t:passage}.
For the mixed reaction \eqref{e:pairrelative} bounds the
difference in the two parameters by $C x U_N/Q_*$.
The lower slope $c w_b$ in \eqref{e:gain} gives
$|\delta\J_b|\lesssim\mathcal E_N$ by integration between
$y$ and each of the two values, also for clipped endpoints.

In the flat case use $p,p'$ from Step 1 of the proof of
Theorem~\ref{t:flat}\,(1) for the lower contact. The additional
$O(w_b/x)$ is negligible there. Equation~\eqref{e:flatcompare}
bounds the difference in parameters by
$C x\beta(p') A_N(p')+C\ind_{\stat}K_N$.
For both inputs and every level, \eqref{e:gain} gives
\[
                     \partial_y\mu_y(b)\gtrsim w_b m_n^{x(p')^2/\ell_n^2}.
\]
In fact $Z$ is independent of the level and the two normalized
$n$th coefficients differ by less than every power of $q$.
The replacement of $p$ by $p'$ can only
decrease the factor. Integration of this lower slope gives
the same bound $|\delta\J_b|\lesssim\mathcal E_N$ by
\eqref{e:max}.

Conversely, increase the hidden frequency to $N'\ge N$
if necessary so that $\mathcal E_{N'}$ is at most a small
constant and comparable with $\min(1,\mathcal E_N)$.
This is possible by consecutive ratios since $T$ scales
exactly with $R_N$. The rank used is at least exponential.
In the mixed case tune \eqref{e:base} to
$\mu_{\rho/2}(B)=\mu$ by \eqref{e:fill}, since the required
excess is $x+O(w_B)$. The increase in contact is bounded
below by \eqref{e:mixedlower}. Both $\Zh/q$ have bounded
$X^1$ norm at this contact level by \eqref{e:fill} and
\eqref{e:boundpair}. To use the reverse slope over a range
of levels, compare each trajectory to another level on
the same input. On $[b_1,0]$ the argument of Step 1 of
Lemma~\ref{l:slope} applies to their finite differences.
Indeed \eqref{e:gauss} and the same bounds on the
coefficients use only \eqref{e:shape} on this interval.
It gives $\|\delta V(0)\|\lesssim\ep|\delta\mu|$.
Here $|\delta\mu|\lesssim q^{-C}w_B$ by Theorem~\ref{t:passage},
so by interpolation with the interior bounds the change
in $\Zh/q$ is negligible in $X^1$. Thus the slope is
$O(w_B)$ throughout. Inverting up to $\rho/2$ gives
a separation of at least $c\mathcal E_{N'}$ in $\J_B$,
including when the smaller value vanishes.

For the flat case, if $\ind_{\stat}K_{N'}=o(xT)$ at the
new rank, choose $p$ giving a fixed fraction of $T$ with
$p$ as in \eqref{e:allowedp}.
Tune \eqref{e:baseflat} to the same level. This is possible
with $z\asymp\beta(p)$ since $w_B/x=o(j^{-2\alpha_*})$.
Equation~\eqref{e:flatlower} gives a contact increase
at least $c x\beta(p)A_{N'}(p)$. The normalized fields
apart from mode $n$ are bounded in $X^1$ by
\eqref{e:highbase} and \eqref{e:attain}. Thus the upper
slope is $Cw_B m_n^{xp^2/\ell_n^2}$, giving the required separation.
On any subsequence with $K_{N'}\gtrsim xT$ for $\stat$
we have $K_{N'}/x\gtrsim A_{N'}(0)$. Use the single
cosine after \eqref{e:flatlower}, tuning the base as
before. Both normalized fields now have bounded $X^1$
norm, and the contact increase has order $K_{N'}$.
These pairs have identical observations, so half their
separation bounds the worst error of every predictor.
The last point controls $\J_B$ with Lipschitz constant one.

\subsection{The remaining coordinates and the stopping time}\label{s:remaining}
For $\mathcal E_N\to0$ compare at equal $b$ up to the
earlier stop. On $[b_0,-\kappa]$ use the estimate
\eqref{e:coarse} in every fixed order, continuing it by
stable integration and slow Gronwall from the regular
interval. Here the potential between the two fast fields
is negative and bounded away from zero by tracking,
\eqref{e:elliptic} and interpolation while the difference
is small. The change in speed multiplies a fast numerator
of size $O_\kappa(\ep)$ in the interior by tracking,
so its fast self-interaction can be absorbed. This gives
the $X^0$ estimate by continuation and the higher orders
by smoothing. The time coordinate follows by integration.
For \eqref{e:flat} and $\stat$ use \eqref{e:coarse} for
prescribed inputs, then add \eqref{e:incoming}. Thus
with $G_N=R_N$ in the flat case, the total bound here is
\[
 C_\kappa G_N+
 C_\kappa\ind_{\stat} q e^{S(b)/\ep}K_N
\]
with the second term only in the flat case.

On $[-\kappa,\kappa]$ up to a stop, \eqref{e:clock}
in $X^h$ costs at most a factor $C_\kappa e^{C\kappa/\ep}$.
Indeed the Laplacians have positive scalar diffusivities,
the unscaled sources are uniformly Lipschitz and the
differences of the reciprocal speeds multiply bounded
numerators by interior smoothing. Omitted reactions cost
arbitrary powers of $N^{-1}$. Since
$G_N/\mathcal E_N\le e^{(-S(B)+o(1))/\ep}$ by
\eqref{e:cost} or \eqref{e:flatpowers}, the contribution
is $o(\mathcal E_N)$ for
$C\kappa+S(-\kappa)<\min_B S(B)$, including the second
term at $-\kappa$.

If both solutions reach $\kappa$ outside a sufficiently
large band they track their negative equilibria and the
negative-rate argument applies through $B$. Otherwise
both lie on bounded bands by \eqref{e:coarse} continued to
zero in the reduction (Section~\ref{s:fields}). Their
fluctuations are $o(1)$ in every fixed order by the argument
after \eqref{e:quotient}. On each subsequent common interval
starting at $b_2\ge\kappa$ the proof of \eqref{e:paircoarse}
in $X^h$ gives
\begin{equation}\label{e:other}
 \sup\nn{\delta\mathcal W}h\lesssim
    \nn{\delta\mathcal W(b_2)}h+G_N+\sup|\delta a|.
\end{equation}
Here the fast heat gap absorbs the $O(d)+o(1)$ reaction
coefficient and the clock change multiplies fluctuation
numerators of size $o(1)$.

While both means are nonnegative they differ by
$O(\mathcal E_N)$ by the bound on $\J_b$. At the first
nonpositive value, including one already at $\kappa$,
both means are at most $O(\mathcal E_N)$. In
$-b/3\le a\le b/2$ one has $\dot a\le-c b^2$ for small
$q$. Both means therefore reach the forward invariant
region $a\le-b/3$ in at most $C_\kappa\ep$ of mean
distance unless stopped earlier. The rough exponential
bound on this short interval costs a fixed factor. In
the negative region the mean rate in \eqref{e:clock}
in units of $\ep$ has derivative in $a$ at most $-c_\kappa$
and fluctuation derivative $o(1)$ by subtraction at the
means. Hence
$\sup|\delta a|\lesssim_\kappa \mathcal E_N+
o(1)\sup\nn{\delta\mathcal W}h$. Combining with
\eqref{e:other} proves the estimate to the earlier stop,
including the time coordinate by \eqref{e:clock}.

If one solution reaches $\rho$ first, the other mean is
within $O(\mathcal E_N)$ there. Since $\dot a\ge c d^2$
near this face, the remaining physical time is
$O(\mathcal E_N)$ even if $B$ intervenes. Physical velocities
in $X^h$ are bounded by interior smoothing. This proves
the stated bounds for Hausdorff distance and the last
points. For a lower bound from the extra term at $b_0$
in the flat equilibrium case, compare a homogeneous
input to the single omitted cosine of Lemma~\ref{l:memory}.
When this term dominates and $\mathcal E_N\to0$, the
prescribed comparison at $b_0$ costs $O(R_N)=o(\mathcal E_N)$.
Recomputation changes the mean there by order
$q e^{S(b_0)/\ep}K_N$. The homogeneous trajectory has
bounded mean slope on a fixed neighborhood of $b_0$,
so the other starting point is separated from that graph
by at least this order.

From entry to the regular strip compare first at common
time. The $X^0$ discrepancy is $O(N^{-h})$ by the input
and reaction tails, elliptic Lipschitz continuity and the
$X^{h+2}$ equilibrium bound, stable fast integration and
slow Gronwall. Interpolation gives $O(N^{s-h})$.
On an overlap around $b_0$ the slow velocities are bounded
in $X^h$, so the two comparisons join with that accuracy.
The extra term \eqref{e:incoming} is bounded by $C N^{s-h}$.
An omitted slow cosine of fixed small $X^h$ norm at entry
has distance comparable to $N^{s-h}$ in the slow coordinate
from the entire homogeneous graph. The triangle inequality
gives the information lower bound. This finishes the proof
of the two path statements.

For fixed small $\ep>0$ and individual data, Galerkin
solutions converge in $X^h$ up to the stop by the mild
equations, strong projection convergence on compact sets,
and transversality of both faces. For a simultaneous hit
the minimum of the two nearby hitting times still converges.
The term $N^{s-h}$ describes uniform accuracy over the ball,
which fails in $X^h$ from entry at every finite rank.

\section{Locally invariant manifolds with all slow directions}\label{s:selection}
The transition maps so far act on prescribed data. We now
construct a choice of locally invariant manifolds on which
the equilibrium entrance estimates apply. Kuehn and Sulzbach
use a spectral splitting of the slow space in their
thin-domain problem to obtain
a graph over one summand \cite[(4.11), Theorem 4.9]{KSThin}.
Their spectral renormalization modifies high frequencies
to create a gap \cite[abstract]{KSRen}. Here we keep both
diffusion operators unchanged and allow all slow directions
at entry. Under coupling we do not assume that the current
slow projection gives local coordinates.

\begin{theorem}\label{t:selection}
Fix a compact parameter interval. For each small $\ep>0$
and any positive tolerance there are locally forward invariant
$C^1$ embedded manifolds modeled on $PX^h$ for every rank,
including infinity. On a fixed small ball of slow data their
entrances at $b=-d$ are graphs, within the given tolerance
of $\Us_P$ in $C^1$ in the slow field and $\mu$, with values
in $X^h$. Solutions from these entrances stay on the manifolds
through the first stop. For $g=g(v)$ the manifolds can be
written as graphs over the current slow field in the passage region.

For convergence as $N\to\infty$, fix $\ep$, the cutoffs and
the splitting index $J$ chosen for the tolerance. In the charts
$\Phi_N$ of \eqref{e:chart}, let $\beta$ denote the mean in
the finite flow, $\sigma$ its low slow fluctuation at entry,
and $x=(I-P_J)x$ the added slow coordinates. Compare
$\Phi_\infty(\beta,\sigma,x)$ with
\[
       \Phi_N(\beta,\sigma,P_Nx)+(0,(I-P_N)x).
\]
On bounded sets a positive distance inside the common chart
domain these extended charts converge in $C^1$.
At corresponding points the orthogonal projections in $(X^h)^2$
onto the tangent spaces converge uniformly in operator norm,
adjoining the missing slow axes to the finite tangent spaces.

Given a rank schedule and a positive margin as in
Definition~\ref{d:risk}, the choice can be made so that
the positive-margin criteria and path orders for $\stat$
hold at those ranks using the homogeneous references of
$\stat$. The choice may depend on both schedules.
\end{theorem}

A large gap in the combined diffusion spectrum first permits
a finite set of fast and slow coordinates. We then add one
slow direction at a time, estimating the change in the
slow mean more accurately than the other coordinates. This
will permit a restriction to the prescribed entrance section.
The construction uses no uniform domination of all slow
rates by the fast rates.

\subsection{The finite group and its extension}
Fix $\ep$ and use slow time on $[-T,T]$, $T=16d$.
Constants $C_\ep$ here may depend on $\ep$. In the
orthonormal $X^h$ coordinates $\varphi_j=m_j^{-h/2}e_j$,
write $[z]_j$ for the coefficient of $\varphi_j$.
For $z\in QX^h$ define
\[
 C_r(z)=\sum_{j\ge1}[z]_j\varphi_j\,
    \chi\left(\nn{P_{j+1}z}h^2/r^2\right),
\]
where $0\le\chi\le1$ is smooth, one through 1 and zero
from 4 on. The map commutes with $P_N$, has norm of its
values at most $2r$, and has bounded derivatives, the
first independently of $r$. Indeed all active prefixes
have norm at most $2r$. Differentiating gives inner
products on those prefixes times the coefficient of
$z$ or a direction, so Cauchy--Schwarz and the squared
sum through the active indices give the bounds.
These estimates on finite sums are uniform. For fixed
arguments the sums converge by the same tail estimate.
The next derivative bound gives a uniform Taylor remainder,
which justifies differentiation in the infinite space.

In the reactions replace $Qv,Qu$ by $C_{r_c}(Qv),C_{2d}(Qu)$,
with $r_c$ small after $d$. Smoothly clip $a$ outside
$[-4d,4d]$ to values of magnitude at most $5d$. Multiply
$f+\ep\mu,g$ by a smooth cutoff equal to one for
$|b|\le3d$ and zero for $|b|\ge4d$, with derivative
$O(1/d)$. Denote the modified reactions by $F_e,G_e$.
Thus in $\mathcal X=(X^h)^2$ the extended equation is
\begin{equation}\label{e:extended}
 Z_\theta=-\Del Z+\mathcal F(Z,\mu),\qquad
 \Del=(-\Delta/\ep,-\Delta),\qquad
 \mathcal F=(P F_e/\ep,1+P G_e).
\end{equation}
The source and its derivatives are bounded at fixed $\ep$,
$\|DG_e\|\lesssim d$, and $3/4\le b_\theta\le5/4$.
Let $\xi$ be a unit field direction supported at frequencies
$\ge j$ and let $\eta$ be any direction of norm at most one,
including a parameter variation. For either component,
\begin{equation*}\tag{9.1a}\label{e:lowrows}
 |[D\mathcal F\,\xi]_k|+
 |[D^2\mathcal F(\xi,\eta)]_k|\le C_\ep j^{-h},
                          \qquad k\le j/2 .
\end{equation*}
Indeed any differentiated
cutoff with this direction vanishes below $j$. In its
product with a bounded $X^h$ multiplier both indices
contributing to such a row are at least $j/2$, giving
$O(j^{-2h})$ before the weight $m_k^{h/2}$.

First work at finite rank. Choose arbitrarily large $J$
with no $\lambda_k/\ep$ strictly between $\lambda_{J-1}$
and $\lambda_J$, possible since $k/q$ has spacing greater
than two. Let $K_f$ count the fast rates through
$\lambda_{J-1}$. Write $\mathsf P=(P_{K_f},P_J)$,
$\mathsf Q=I-\mathsf P$, restricted to the given rank.
Prescribe $\mathsf P Z^J(0)=y$ with $|\av{y_v}|<3d$ and
$\mathsf Q Z^J(-T)=0$. On $[-T,0]$ the low backward
and high forward integrals in weight $e^{\omega\theta}$,
$\omega=(\lambda_{J-1}+\lambda_J)/2$, each cost
$O(1/J)$. Thus there is a unique solution by contraction.
Continue forward from zero. With $w_J=e^{\omega\min(\theta,0)}$,
$H_N(y)=\mathsf Q Z^J(0)$,
\[
 \sup w_J\|D_{y,\mu} Z^J\|_{\mathcal X}\le C_\ep,\qquad
 \|H_N\|_{\mathcal X}\le C_\ep/J^2,\qquad
 \|D H_N\|\le C_\ep/J .
\]
Use the unweighted high integral for values and the weighted
one for derivatives. Both reactions vanish near the endpoints
by the mean speed. Time translation preserves the past zero
conditions on the high rows, so the graph is locally invariant
and its low equation is
\begin{equation}\label{e:finite}
            y_\theta=-\Del y+\mathsf P\mathcal F(y+H_N(y),\mu).
\end{equation}
This finite flow exists in either direction between slow
means in $(-3d,3d)$ by bounded forcing and positive speed.

For $x=(I-P_J)x\in PX^h$, $\nn xh<r_c$, add each remaining
slow coordinate $x_j=[x]_j$, $J\le j<N$, by setting
$Z^{j+1}=Z^j+W_j$ with
\begin{equation}\label{e:add}
 (W_j)_\theta=-\Del W_j+\mathcal F(Z^j+W_j)-\mathcal F(Z^j),
                     \qquad [(W_j)_v(0)]_j=x_j .
\end{equation}
Prescribe zero in each other row of rate $\nu$ at $-T$
if $\nu\ge\lambda_j$ and at $T$ otherwise. Weight by
$e^{\lambda_j\theta}$, denoting weighted quantities by hats.
The kernels now decay in the prescribed directions.

Besides the prescribed slow row $A_j$ of $\widehat W_j$,
at most one fast row $B_j$ has $|\nu-\lambda_j|<c_\ep j$
for small fixed $c_\ep>0$, by factoring $k^2-\ep j^2$.
That row has index at most $j/2$. Write $R_j$ for the
remaining rows. All norms in the next estimates include
the time supremum. Given $A_j,R_j$, the scalar equation
for $B_j$ is a one-sided initial or terminal value problem,
including at exact resonance. By \eqref{e:lowrows} and
Gronwall,
\[
 \|\delta B_j\|\le C_\ep(\|\delta R_j\|+j^{-h}\|\delta A_j\|).
\]
After substitution the equation for $A_j$ is contractive
given $R_j$, since its integral from zero has length at
most $T$ and Lipschitz constant in the source at most
$Cd+C_\ep j^{-h}$. Both rows now depend Lipschitz
continuously on $R_j$ with constant $C_\ep$. On $R_j$
the integral operator has norm at most $2/(c_\ep j)$
by splitting at $\lambda_j$. This gives a final contraction
for large $J$, with $C^1$ dependence throughout and
\begin{equation}\label{e:rowvalue}
 \|A_j\|\le C_\ep|x_j|,\qquad
                \|B_j\|+\|R_j\|\le C_\ep|x_j|/j .
\end{equation}
These estimates follow by comparison with zero, using
the small integral norm on $R_j$.

\subsection{Summation and recovery of coordinates}
To pass to infinitely many slow directions we need summable
bounds on the derivatives off the prescribed rows. For
$i>J$ let $w_i=e^{\lambda_{i-1}\min(\theta,0)}$.
For a unit derivative $\partial$ in $(y,x,\mu)$ put
$L_i=1+\sup w_i\|\partial Z^i\|_{\mathcal X}$. In the
differentiated equation for $\widehat W_j$ the extra source is
\[
 e^{\lambda_j\theta}
 (D\mathcal F(Z^{j+1},\mu)-D\mathcal F(Z^j,\mu))
                                  [\partial Z^j,\partial\mu].
\]
For $\theta\le0$ its norm is at most $C_\ep L_j e^{c j\theta}$
by the weight gap. For $\theta\ge0$ it is at most
$C_\ep L_j|x_j|$ by \eqref{e:rowvalue}. In $B_j$ the latter
bound gains $1/j$ by \eqref{e:lowrows}, since the only
large component of the weighted
increment is in the prescribed slow mode. Consequently
\begin{equation}\label{e:rowderivative}
 \begin{aligned}
 \|\partial A_j\|&\le C_\ep(|\partial x_j|+(j^{-1}+|x_j|)L_j),\\
 \sup|(\widehat{\partial W_j})_\nu|&\le
 C_\ep L_j/(j+|\nu-\lambda_j|)\qquad\text{off the prescribed row}.
 \end{aligned}
\end{equation}
Indeed solving successively for $B_j,A_j,R_j$ as in
\eqref{e:rowvalue} gives $O_\ep(L_j)$ for the
whole derivative, then $O_\ep(L_j/j)$ on $R_j$. For $B_j$
use the improved future source and
$\int_{-T}^0e^{cj\theta}\dd\theta\le C/j$.
Substitution gives the first line, and integration with
each actual rate gives the second.

For $a=1,1/\ep$ the elementary sum
\begin{equation}\label{e:sum}
 \left(\sum_{k\ge0}
 \left(\sum_{j\ge m}\frac{1}{j+|a\lambda_k-\lambda_j|}\right)^2
 \right)^{1/2}\le C_\ep m^{-1/2}\log(2m)
\end{equation}
follows by splitting at $j=\sqrt a k/2,2\sqrt a k$.
For $\sqrt a k<m/2$ the inner sum is $O(1/m)$.
Otherwise the outer ranges cost $O_\ep(1/k)$ and the
middle uses $C_\ep/(k(1+|j-\sqrt a k|))$.
Since $w_i e^{-\lambda_j\theta}\le1$ for $i>j$, sum
prescribed rows by orthogonality and the others by
\eqref{e:sum}. With $L_*=\max_i L_i$ this gives
\[
 L_i^2\le C_\ep\left(1+J^{-1}\log^2(2J)L_*^2+
              \sum_{J\le j<i}(j^{-2}+|x_j|^2)L_j^2\right).
\]
Discrete Gronwall multiplies the first two terms by at
most $\exp(C_\ep(1+r_c^2))$. Increase $J$ to absorb
the term in $L_*^2$.

Write $\mathcal Z_N(y,x)$ for the final evaluation at
time zero and $\Theta_N=(\mathsf P\mathcal Z_N,
(I-P_J)(\mathcal Z_N)_v)$. Put $\beta=\av{y_v}$,
$b=\av{(\mathcal Z_N)_v}$. At zero each increment contributes exactly $x_j$ in its
own prescribed row. Thus in $C^1$ including $\mu$,
\begin{equation}\label{e:coords}
 \|\Theta_N-\id\|+\|(I-P_{K_f})(\mathcal Z_N)_u\|
     \le C_\ep J^{-1/2}\log(2J),\qquad
              \|b-\beta\|\le C_\ep J^{-3}.
\end{equation}
For the first bound use \eqref{e:rowvalue}--\eqref{e:sum}.
For the second, all weighted increments and derivatives
together at indices $k\le c'_\ep j$ have norm $O_\ep(j^{-2})$
for each $j$, by the integral bound on rates below
$\lambda_j/2$. In the slow mean source on $\theta\ge0$,
the remaining high part costs $O_\ep(j^{-h})$ by
\eqref{e:lowrows} with cutoff $\lceil c'_\ep j\rceil$. Integrating
this row backwards to zero gains $1/\lambda_j$, so we
sum $O_\ep(j^{-4})$. These arguments hold for every
intermediate evaluation as well.

By contraction $\Theta_N$ has a $C^1$ inverse for
$|b|<5d/2$, $\nn{(I-P_J)v}h<r_c/2$, with arbitrary
remaining low coordinates. Each intermediate mean is
therefore bounded by $4d$ at zero, and both modified
reactions vanish near $\pm T$. Translation by a small
positive time preserves all the endpoint conditions
in \eqref{e:add} because the constrained rows vanish
near their endpoints. The new $y$ follows \eqref{e:finite}
and the new $x_j$ is the corresponding translated slow
increment at time zero. Uniqueness gives local invariance.

\subsection{Imposing the entrance and passing to the PDE}
Use the finite flow \eqref{e:finite} at slow mean $\beta$
starting at mean $-d$ with
\[
 y^{\rm in}(\sigma)=
      (P_{K_f}\Us_P(-d+C_{r_c}(\sigma)),-d+\sigma),\qquad
                \sigma\in P_J QPX^h .
\]
Denote its value by $Y_N(\beta,\sigma)$.
The desired chart is
\begin{equation}\label{e:chart}
        \Phi_N\colon(\beta,\sigma,x)\longmapsto
                        \mathcal Z_N(Y_N(\beta,\sigma),x).
\end{equation}
We take $|\beta|<3d$, $\nn xh<r_c$ and restrict the image
to the cylinder $|b|<5d/2$, $\nn{(I-P_J)v}h<r_c/2$ of
\eqref{e:coords}. Here $b$ is the actual mean, which may
differ from $\beta$. The physical flow agrees with the
extended flow while $|a|\le4d$, $|b|\le3d$,
$\nn{Qu}h\le2d$ and $\nn{Qv}h\le r_c$.
Inside the cylinder we recover $(y,x)$ by $\Theta_N^{-1}$,
read $\beta$ and return by the finite flow to $-d$. The low fast
deviations from $y^{\rm in}$ there and the complementary
high fast directions supply transverse coordinates.
Thus \eqref{e:chart} is an embedding and translation
preserves its defining condition.

At actual mean $b=-d$, \eqref{e:coords} requires
$|\beta+d|\le C_\ep J^{-3}$. On twice this interval
for bounded $\sigma$, the finite flow differs from
$y^{\rm in}$ by $O_\ep(J^{-1})$ in $C^1_{\sigma,\mu}$
because its equation and differential in mean time cost
$O_\ep(J^2)$ on bounded sets. The derivative of $b$ in
$\beta$ is $1+O_\ep(J^{-1})$ by \eqref{e:coords}.
Thus there is a unique $\beta$ for the actual section,
with derivatives in $\sigma,x,\mu$ of order
$O_\ep(J^{-3})$. Substitution retains the $O_\ep(J^{-1})$
estimate. All possible preimages near the entrance have
bounded $\sigma$, by returning over the same short time
from bounded low coordinates. Consequently
\[
          Qv=\sigma+x+O_{C^1_{\sigma,x,\mu}}
                           (C_\ep J^{-1/2}\log(2J)).
\]
Invert on a fixed ball of radius below $r_c/8$ by
contraction. The cutoff on $\sigma$ is then inactive.
The omitted fast equilibrium tail and the effect on it
of the omitted slow argument above $J-1$ cost
$O_\ep(J^{-2})$ in $C^1$. Indeed $K_f\asymp_\ep J$,
the regular elliptic map gains two orders, and its first
two differentials with one $X^{h-2}$ argument and the
others in $X^h$ take values in $X^h$ by differentiating
the elliptic equation. This proves the claimed entrance
accuracy on increasing $J$, uniformly in rank.

For convergence keep $\ep,J$ and the cutoffs fixed and take
$N\ge J$. Extend the chart
$\Phi_N$ in \eqref{e:chart} by appending the missing
slow coordinates with zero fast component.
The base solutions and first derivatives converge on
bounded sets a positive distance inside the common chart
domain. In the past contraction the
omitted integrals have norm at most $1/(\lambda_N-\omega)$
on the omitted high rows for large $N$ and the same
bound applies to the differentiated source. Use forward
Gronwall for the future. For each subsequent fixed $j$
the omitted integral norm is at most
$1/(\lambda_N-\lambda_j)$ once all backward and exceptional
rows are retained. Thus the solves for $B_j,A_j,R_j$ converge in
$C^1$ for every fixed number of additions. At time zero,
after removing the identity on the prescribed rows,
the tail from $j\ge m$ costs at most
$C_\ep m^{-1/2}\log(2m)$ in $C^1$ by
\eqref{e:rowderivative}--\eqref{e:sum}. Hence the extended
evaluations converge in $C^1$. Their limiting derivatives
are uniformly continuous on bounded sets inside the chart
by approximation with the finite corrections. The inverse
differential formula gives convergence of the recovered
coordinates. The low flows and $y^{\rm in}$ converge in
$C^1$ as well by the regular elliptic bounds. This proves
chart convergence and the same embedding property in the
limit. The differentials have uniformly bounded left
inverses on these sets by coordinate recovery. Thus a
unit tangent vector has a preimage of bounded norm,
so its distance to the other tangent space is bounded by
a constant times the differential difference. Applying
this in both directions gives convergence of the orthogonal
projections.

Approximate a point of the limiting chart by its finite
evaluations. Their physical extended flows converge on
bounded times by the mild formula and strong projection
convergence. In the interior of the coordinate cylinder
their recovered coordinates are bounded at fixed $\ep,J$
by \eqref{e:coords} and the finite return flow. Hence the
entrance condition passes to the limit, proving forward
invariance in the PDE. Choose the physical ball small enough
that $\nn{Qv}h<r_c/2$ and all field cutoffs remain inactive
to the stop, by the estimates of Section~\ref{s:orbits}.
If $g=g(v)$, the slow coordinates $(y_v,x)$ can be recovered
from $v$ alone by the same contractions. Returning the
finite slow flow to $-d$ determines $\sigma$, so the
remaining low fast flow gives a graph over $v$.

Finally, for fixed $q>0$ the mild flow and its first
variations are bounded on the passage box over a bounded
time depending on $q$, uniformly in rank. At interior
sections use smoothing and $b_t\ge\ep/2$, and at $\rho$
use transversality. Thus the entrance tolerance can give
any positive tolerance for paths and for contacts and
their local parameter derivatives. For the latter use
the uniform positive lower bound on $G_a$ at a contact
from Lemma~\ref{l:slope}, and the uniform second variation
bound from differentiating the mild equations at fixed $q$.
The ordering persists by the same local crossing argument,
using a slightly enlarged band and the strict alternatives
away from it. Take the errors smaller by a vanishing factor
than the prescribed $m$ and every positive path order in
use. In Step 4 of the proof of Theorem~\ref{t:flat}\,(1)
also take the
contact error $o(\alpha_1 x)$ at the projection, possible
since that distance is bounded below by a power of $1/N$.
Equivalently one can include $e^{-1/q-N}$ in the tolerance
minimum. The upper and lower comparisons then persist by
the triangle inequality, using the same observations.
For a tighter tolerance we may have to increase $J$ before
taking a new fixed-$\ep$ limit. This proves Theorem~\ref{t:selection}.

\appendix
\section{The exact center at parameter one}\label{s:center}
The path bounds of Section~\ref{s:paths} use a positive
excess over the homogeneous center. At the center itself
there can be a return to the negative branch close to $B$.
A high mode can then have its largest effect on a contact
well before the slow mean reaches zero. In this appendix
we find its frequency and quantify the resulting change
of the stopping path.

\subsection{The incoming frequency and the rank tests}
Keep the fixed interval, entrance ball and stopping rule.
Assume \eqref{e:flat} and
\begin{equation}\label{c:model}
       H^u=\ep g(v),\qquad 0<\sigma=\nu(h-1/2)<2,\qquad
                         \fixed\ \text{or}\ \stat .
\end{equation}
Here $H_0=1+g$, $r(b)=b$ and $\mua_{\rm c}=1$ exactly.
The homogeneous trajectory at this parameter has $a=b$.
For the decision let $x=\mu-\mua_y(B)>0$ and suppose
\begin{equation}\label{c:interval}
 Q_*=q\sqrt x,\quad Y_*=-\ep\log Q_*^2\ge c_0 q,\qquad
 x\ge q w_{-d}=e^{-S(-d)/\ep}
\end{equation}
for a fixed $c_0>0$. With
$\Theta_0(b)=\int_{-d}^b H_0^{-1}\dd l$, where the
integrand is evaluated at $l$, define for $0\le r_*\le d$
\begin{equation}\label{c:saddle}
 J(r_*)=\min_{-d\le b\le0}\{S(b)+2r_*\Theta_0(b)\}
               = S(-r_*)+2r_*\Theta_0(-r_*) .
\end{equation}
Indeed the derivative in $b$ is $2(b+r_*)/H_0$.
Thus $J'=2\Theta_0(-r_*)>0$ before $d$ and
$J([0,d])=[0,S(-d)]$. For this appendix replace
the frequency and normalization in \eqref{e:range}
and \eqref{e:integer} by
\begin{equation}\label{c:weights}
 \begin{aligned}
 r_*&=J^{-1}(\min(Y_*,S(-d))),\quad
 j=\sqrt{r_*/(\ep\lambda_1)},\quad
 n=\lfloor j\rfloor,\quad c_k=\frac{Q_* m_k^{h/2}}{\sqrt{I_k}},\\
 L_k(b)&=\frac{H_0(b)}{H_0(-d)}e^{-\lambda_k\Theta_0(b)},\qquad
 I_k=\frac1{q\sqrt\pi}\int_{-d}^{2d} e^{-S(b)/\ep}L_k(b)^2
                                             \frac{\dd b}{H_0(b)} .
 \end{aligned}
\end{equation}
The integral extends past zero since the minimum can
be within $O(q)$ of zero. Near the other endpoint
$J'(d)=0$, so more than one mode may affect the test.
Take $\mathcal K=\{n-l+1,\ldots,n\}$, $l=\lceil\log j\rceil$.
If $r_*$ stays bounded away from $d$, one may use $l=1$.
For $p\ge0$ put
\begin{equation}\label{c:evaluation}
 \begin{aligned}
 W(p)&=D_n\max\left\{\sum_{k\in\mathcal K} C_{k,n} z_k+
          \sqrt{R^2-|z|^2}:
       z\ge0,\ |z|\le R,\ \sum_{k\in\mathcal K} z_k^2/c_k^2\le p^2\right\},\\
 C_{k,n}&=\sqrt2\,m_k^{-h/2}/D_n,\qquad
 D_n=\Big(2\sum_{k>n}m_k^{-h}\Big)^{1/2}.
 \end{aligned}
\end{equation}
Here $|\cdot|$ is Euclidean. For $l=1$ this is
\eqref{e:budget} with the new $c_n$. Use $E,A_N,G,O_*$
from \eqref{e:budget}--\eqref{e:max} with \eqref{c:evaluation},
writing $E(p;x)$, $A_N(p;x)$ and $O_*(x)$ when needed.
The finite maximum can be computed with one scalar.
For $p>0$ set
\[
 u_k(s)=\frac{C_{k,n}}{1+s/c_k^2},\qquad
 z(s)=\frac{R u(s)}{\sqrt{1+|u(s)|^2}} .
\]
Use $s=0$ if feasible. Otherwise choose $s>0$ with
$\sum z_k(s)^2/c_k^2=p^2$, possible by continuity
and decay. The gradient of the objective divided
by $D_n$ is then $(s u_k(s)/c_k^2)_k$, an outward
normal, so strict concavity proves optimality.
For $p=0$ use zero.

For the path take $\mu=1$, and for $B/2\le t\le B$ put
\begin{equation}\label{c:path}
 \begin{aligned}
 x_t&=1-\mua_0(t)\asymp w_t,\qquad h_N(t)=A_N(1;x_t),\\
 D_N&=\sup_{B/2\le t\le B}
 \left\{\frac{w_B}{w_t}\min(1,h_N(t))+\ep\log(1+h_N(t))\right\}.
 \end{aligned}
\end{equation}
The estimate for $x_t$ follows by integrating
\eqref{e:gain} from level zero to $t$, where the
homogeneous contact equals one. Assume $x_B\ge q w_{-d}$,
which includes $S(B)\le S(-d)$. Then
\eqref{c:interval} holds throughout, since $\mua_0(t)$
increases with $t$ by the negative fast velocity at $a=0$
and \eqref{e:gain}.

\begin{theorem}\label{t:center}
Under \eqref{c:model} the following conclusions hold.
\begin{enumerate}
\item For \eqref{c:interval} and any $0<m\le x$, the two
necessary and sufficient tests are \eqref{e:flatbinary}
with \eqref{c:weights}--\eqref{c:evaluation}.
\item For $\mu=1$, \eqref{c:path} and $x_B\ge q w_{-d}$ the direct and optimal worst errors
for $\J_B$ both have order
\[
                 \min(1,O_*(x_B)+\ind_{\stat}K_N/x_B).
\]
For the path in $X^h$ from $b_0$ their order is
\[
 \min(1,D_N+\ind_{\stat} K_N/x_B)+
                   \ind_{\stat}q e^{S(b_0)/\ep}K_N .
\]
For the path in $X^s$ from entry replace the last summand
by $N^{s-h}$, $0\le s\le h$.
\end{enumerate}
\end{theorem}

At $\mu=1$ we have $\mua_B(B)=1$ since the homogeneous
solution has $a=b$. By \eqref{e:gain}, $1-\mua_y(B)$
is positive for $0\le y<B$, zero at $y=B$ and negative
for $B<y\le\rho$. Thus no input hits $\rho$ by $B$, and
equality $a(B)=B$ holds exactly for $Pw_0=0$.
Part (1) applies to $0\le y<B$ subject to \eqref{c:interval},
including the signed test $a(B)\ge0$. In (2) the first term
in $D_N$ measures the distance still visible at the
terminal section after a return. The logarithm measures
the change in the slow mean at the return itself.

\subsection{The constraint before zero mean}\label{c:early}
We develop estimates uniform for \eqref{c:interval},
including when the terminal section $b_e$ varies on
a compact positive strip. For a contact with
$\mu_y-\mua_y=O(x)$ define
\[
  \dd\pi=\frac{e^{-S(b)/\ep}}{q\sqrt\pi H_0(b)}\dd b,\qquad
  \|V\|_\pi^2=\int_{-d}^{b_e}\|V\|^2\dd\pi .
\]
The frequency satisfies $j\gtrsim q^{-1/2}$,
$j\lesssim q^{-1}$ and $-\log Q_*\asymp j^2$ since
$J(r_*)\asymp r_*$. Set
\[
 p=\|P_{\mathcal K}V\|_\pi/Q_*,
 \quad V^\perp=V-P_{\mathcal K}V,\qquad
             V_{\rm av}=\int_{-d}^{b_e} V^\perp\dd\pi ,
\]
where $P_{\mathcal K}$ projects onto the indicated group.
We will use
\begin{align}
 \nn{P_{n-l+1} w}h&=O(j^{-\infty}),\qquad
 m_k^{h/2}|w_k|=c_k\|V_k\|_\pi/Q_*+O(j^{-\infty})
                                      \quad(k\in\mathcal K),\label{c:floor}\\
 \|V\|_\pi&\lesssim Q_*,\qquad
 \frac{\mu_y-\mua_y}{x}
       \ge p^2+c\|V^\perp\|_\pi^2/Q_*^2-O(q),\label{c:cap}
\end{align}
where $w=Pw_0$ and absent modes are zero.
The exponent $E(p)$ has order $j^\sigma=o(1/\ep)$.

\head{Recovery near the minimum}
By \eqref{e:energy} and slow decay, $\|Z\|\lesssim Q_*$
at zero. Choose a small fixed $\delta>0$ and use the
interval $-(1-\delta)r_*\le b\le-(1-2\delta)r_*$.
There $Y_*-S(b)>1.9\,r_*\Theta_0(b)$ by \eqref{c:saddle},
since the increase from the minimum is $O(\delta^2 r_*^2)$
while $\Theta_0(b)\gtrsim\delta r_*$.
On this interval $\omega=\exp((-S+o(r_*))/\ep)$ in
\eqref{e:energy}. For $r_*$ bounded below use tracking
and interior convergence on bands, integrating the
coefficient up to zero. If $r_*\to0$, \eqref{e:shape}
gives $|\ep\log\omega|+S=O((r_*+q)r_*)$ directly.
At some point $b_*$ there $\|V\|\le e^{-0.9r_*\theta/\ep}$
by \eqref{e:energy} since $\theta=\Theta_0(b)+o(1)$
and the interval has length at least a constant times $q$.
Repeat the split integration in the proof of \eqref{e:low}
up to this point with the preceding exponential bound in
place of the terminal bound $O(q)$. Take the rate
$\omega_*=(0.81+o(1))r_*/\ep$ midway
between consecutive eigenvalues. This gives
$\|V\|\lesssim j^{-h}e^{-\omega_*\theta}$ until that
point. Afterwards use the slow gap. As in
\eqref{e:tiny}, first using flatness up to $1/j$,
the errors in $\theta-\Theta_0(b)$ and the integrated
linear potential are $O(j^{-\infty})$. The squared
reaction remainder has time integral $O(j^{-\infty})$
in $X^0$ with weight $e^{\lambda_n\theta}$ up to the
chosen point, by the same interpolation estimate.
Hence on $[-d,b_*]$
\[
             V_k=L_k(b)(w_k+O(j^{-\infty})),\qquad k\le n .
\]
For $n-l\le k\le n$,
\begin{equation}\label{c:laplace}
 I_k\asymp e^{-J(\ep\lambda_k)/\ep},\qquad
    \int_{-d}^{b_*} L_k^2\dd\pi\asymp I_k .
\end{equation}
Indeed the exponent difference from the minimum is
comparable to $(b+\ep\lambda_k)^2$. Integrate over a
right interval of length $q$ or a small fixed multiple
of it. It fits since $b_*+\ep\lambda_k\gtrsim\delta r_*
\gtrsim q$. Also
\[
 \max_{k\in\mathcal K}c_k\lesssim j^h,\qquad
 Q_*/\sqrt{I_{n-l}}=O(j^{-\infty}),\qquad
                  j^{-h}\sqrt{I_{n+1}}\lesssim q Q_* .
\]
For the second estimate integrate $J'=2\Theta_0(-r_*)$.
The exponent gain divided by $\ep$ is at least $cjl$
away from $d$ and at least $c l^2$ near $d$ since
$J'(s)\asymp d-s$ and $j\asymp1/q$ there. For the
third, $I_{n+1}\lesssim e^{-J(r_*)/\ep}$ by monotonicity
and the quadratic bound. If $Y_*>S(-d)$ this can cost
a factor $q^{-2}$ over $Q_*^2$ by \eqref{c:interval},
but then $j\asymp1/q$.

For $b\ge b_*$ the nonlinear source on $\mathcal K$ has
norm $O(j^{-\infty})\|V\|$ by decay.
After multiplication by $e^{-S/(2\ep)}$ its linear
propagator has rate in slow time at most
\[
       -\lambda_{n-l+1}-bH/(\ep H_0)+C\le -c j^2
\]
by $b\ge-(1-\delta)r_*$ and $H-H_0=O(j^{-\infty})$.
Thus the integrated source costs
$O(j^{-\infty})\|V\|_\pi$ in the weighted norm.
For $k\in\mathcal K$ linear propagation from $b_*$
gives $L_k(b)(w_k+O(j^{-\infty}))$ as before.
Extending the linear weight integral from $b_e$ to
$2d$ changes it by a relative $O(e^{-c/\ep})$.
These estimates and $L_k\ge L_{n-l}$ for $1\le k\le n-l$
prove \eqref{c:floor} once $\|V\|_\pi\lesssim Q_*$
has been shown.

\head{Accuracy of the weight}
For our reactions the exact scalar equation is
\begin{equation}\label{c:scalar}
 \ep H(a-b)'=(a+b)(a-b)+\ep(\mu-1)+\|U\|^2-\|V\|^2 .
\end{equation}
Both fluctuations have norm $O(j^{-h})$ everywhere
and $O(e^{-c j^2})$ after any fixed positive slow
time, by the preceding decay, elliptic Lipschitz
continuity and fast convolution. Their squared norms
have integrals $O(j^{-2h-2})$, using $\ep=O(j^{-2})$
for the initial fast contribution. Also
$|\mu-1|\lesssim x+w_{b_e}\lesssim e^{-c j^2}$.
For the homogeneous reference use \eqref{c:scalar}
with zero fluctuations. Integrate from entry on the
negative side and from the prescribed level on the
positive side with the kernels of \eqref{e:gauss}.
Here $(a+b)/H$ satisfies the same kernel bounds by
\eqref{e:shape}. On $[-d,-d/2]$ this gives
\[
 \ep^{-1}\int |a-b|\dd b\lesssim
       j^{-2h}+\ep^{-1} j^{-2h-2}+e^{-c j^2}=O(q)
\]
by the initial mean estimate preceding \eqref{e:energy}.
On $[-d/2,b_e/2]$ one has $|a-b|\lesssim e^{-c j^2}$
with a smaller $c$, integrating over a slightly larger
interval. Beyond $b_e/2$ add $C e^{-c(b_e-b)/\ep}$.
Since $|H-H_0|\lesssim\|V\|^2$, the weight of
\eqref{e:pair} is comparable to $e^{-S/\ep}$ throughout
and differs by a relative $O(q)$ up to $b_e/2$. This proves the required
norm bound by \eqref{e:energy}, also for $U$.
In $[-q,0]$ there is therefore a point where both
fluctuations are $O(Q_*)$. By slow decay and the
fast gap they remain $O(Q_*)$ thereafter. In particular the terminal half
contributes exponentially little in the weighted norms.

In \eqref{e:pair} against the homogeneous solution the
only extra quadratic term beyond the two squares is
$\ep(1-(a^0)')(\av{g(v)}-g(b))$ by \eqref{c:scalar}.
Its coefficient is $O(e^{-c j^2})$ up to $b_e/2$.
The denominator after division by $q\sqrt\pi$ is
$1+O(q)$ by $S(b)=b^2+O(|b|^3)$. The entry term
in units of $x$ costs $O(w_{-d}j^{-2h}/x)=O(q^3)$,
by \eqref{c:interval} if $Y_*\ge S(-d)/2$, and
exponential decay otherwise.
We obtain
\begin{equation}\label{c:r}
 \frac{\mu_y-\mua_y}{x}
       =\frac{\|V\|_\pi^2-\|U\|_\pi^2}{Q_*^2}+O(q).
\end{equation}
In the fast equation on $Q$ the linear source $-2bV$
on $\mathcal K$ contributes $O(q p Q_*)$
in the weighted norm by the gap $\lambda_{n-l+1}\gtrsim1/q$.
Indeed the coefficient $2a$ is scalar and
$|\partial_t\log(e^{-S/\ep})|\lesssim d$ in fast time.
On the other modes use the ordinary gap. The term $U^2$
is absorbed by smallness, and
$\|V\|_\infty=O(j^{1/2-h})=O(q^{3/4})$ by interpolation.
Thus
\[
             \|U\|_\pi\lesssim d\|V^\perp\|_\pi+q^{3/4} Q_*,
\]
with uniform coefficient of $d$, since the squared initial
contribution costs $O(q^3 Q_*^2)$ by the same entry
bound and the fast gap. This proves
\eqref{c:cap}. Conversely, for any constructed slow
input with $\|V\|_\pi=O(Q_*)$ and the same initial
decay and integral bounds, \eqref{c:r} still holds. The slow gap gives a band.
For the same weight calculation first obtain
$\mu_y-\mua_y=O(e^{-c j^2})$ from \eqref{e:energy}.
Indeed on $[-d,-d/2]$ use the Gaussian bound, and
afterwards the exponential decay of both fluctuations. Then the argument gives \eqref{c:r}.

\subsection{Comparison and real inputs at the new frequency}\label{c:compare}
We need the contact difference to much higher accuracy
than the absolute remainder in \eqref{c:r}. For
$N\ge e^{c_1 j^2}$ with any fixed $c_1>0$, put
\[
                U_*=Q_* A_N(p;x),\qquad A'=U_*/Q_* .
\]
Take a PDE and its projection or two completions with
common observations, the first with contact excess
$O(x)$. Use $\delta$ for second minus first. Then
\begin{equation}\label{c:difference}
 \frac{\delta\mu_y}{x}=
  \frac{2\av{V_{\rm av}\delta Z}+\|\delta Z\|^2}{Q_*^2}
  +O\big(q^{3/4}(A'+(A')^2)\big)+\ind_{\stat} O(K_N/x),
                 \qquad \nn{\delta Z}i\lesssim_i U_* .
\end{equation}
Here $V_{\rm av}$ uses the first contact, and $A'$ may
be large.

To recover \eqref{e:budgetbound} for this group, note that the vector $(m_k^{h/2}|w_k|)_{\mathcal K}$
is within $O(j^{-\infty})$ of a feasible vector by
\eqref{c:floor}, scaling down if needed to fit the ball.
The loss from reserving squared radius $r_1$ above
the common input still costs at least $D_n r_1/(2R)$
in height, since it comes from modes above $n$.
Any square root error is still $O(j^{-\infty})$.
Since $E(p)=o(j^2)$, the remaining proof of
\eqref{e:flatsignal} applies at these ranks. Choose a fixed
$b_1>-d$ so early that $S(b_1)>3S(-d)/4$ and use the
test interval around its arrival times in
Section~\ref{s:tests}, with \eqref{e:Y} at those times.
For prescribed fast data the field discrepancy is
$O_i(U_*)$ there since $\log(R_N/U_*)=o(1/\ep)$.
Both inputs are on bands since $\|Z\|\lesssim Q_*$
on the first and $U_*$ is exponentially small in $j^2$. Use Lemma~\ref{l:transfer} for
\eqref{e:boundpair} only. The $K_N$ term in \eqref{c:difference}
arises solely from recomputation. For $\stat$ hold the first
fast datum fixed, projecting when necessary, then
use Lemma~\ref{l:memory} for the recomputation.
If the first solution is projected and the second
is full, one can take the projected fast datum itself
in the full system. The difference from the full
equilibrium is $O(M^{-h})$ in $X^{-h}$ by
\eqref{e:staticbound} and the omitted tail.

In \eqref{e:pair} on $[b_1,b_e]$ the weight still has
the relative estimate used in \eqref{c:r}, since the
change of its exponent is $O(U_*/\ep)$.
On $|b|\le q^{3/4}$ we have
\[
        \delta V=\delta Z+O_{X^0}(q^{3/4}U_*),
        \qquad \|\delta U\|\lesssim q^{3/4}U_* .
\]
For the first bound use $\|\delta V'\|\lesssim U_*$.
For the second, both fluctuations in every fixed order
are smaller than every power of $q$ near zero by the split
and interior smoothing, also for the second input by
\eqref{e:boundpair}. Thus the fast forcing in differences
there is $O(q^{3/4} U_*)$ apart from the absorbed fast
term, using $f_v=-2v+\ep g'$ on twice the interval.
Use the fast gap. The extra coefficient
$\ep(1-a')$ is $O(e^{-c j^2})$ there by \eqref{c:scalar}.
Outside this central interval the difference of squares
retains one factor $O(U_*)$. Its integral costs at most
$O(q^\infty)(Q_* U_*+U_*^2)$ by Cauchy--Schwarz in
$\pi$ and \eqref{c:cap}, where $O(q^\infty)$ denotes
every positive power. The boundary at $b_1$ contributes
at most $Cq^{-1}e^{-S(b_1)/\ep}U_*$ in parameter.
The cross term on $\mathcal K$ costs
$O(j^{-\infty})Q_* U_*$ by the higher norms in
\eqref{e:flatsignal}.
Substitution proves \eqref{c:difference}.

\head{A base attaining the constraint}
For the maximizer $z^*$ in \eqref{c:evaluation}, put
$p_0^2=\sum_{k\in\mathcal K}(z_k^*/c_k)^2$.
The maximum is attained by compactness. We have
$W(p_0)=W(p)$ and $p_0\le p$, so in the lower bounds
we can restrict to $p=p_0\le1$. Comparison with the
zero vector gives $|z^*|\lesssim\sqrt{l/j}$ since
$\sum C_{k,n}^2\lesssim l/j$.
Also $|z^*|\le p\max c_k\lesssim p j^h$.
Scaling $z^*$ by $p'/p$ for $0\le p'\le p$, $p>0$,
therefore gives $0\le (W(p)-W(p'))/D_n\lesssim j^h(p-p')$.
In particular errors $O(j^{-\infty})$ in $p$ change
$E(p)$ by $o(1)$ even for very small $c_k$.

Take the high group of \eqref{e:alloc} with $|z^*|^2$
in place of $t(p)^2$. Prescribe
\[
 P_{n+1}V(\tau)=\sum_{k\in\mathcal K}
                       L_k(0)m_k^{-h/2}z_k^* e_k .
\]
We give the modification of the contraction after
\eqref{e:terminal}. Use weight $e^{\omega_1\theta}$,
$\omega_1=0.9\lambda_n$. For a trial fluctuation
solve the mean forward and include $g'(b)$ in the
diagonal linear propagators. The weighted boundary
terms then cost $O(\sqrt{l/j})$ in $X^h$ on the
low modes, since $\lambda_{n-l+1}>\omega_1$, and
$O(R)$ on the high ones. The remaining source is
quadratic, of norm at most $C R^2 e^{-2\omega_1\theta}$
on a ball of weighted radius $C_1 R$. In differences
use the same exponential with $C R$ times the weighted
difference, by the product bound and unweighted
Lipschitz dependence of the mean. Each low integral
thus costs $O(1/j^2)$ in this norm since
$2\omega_1-\lambda_n\gtrsim j^2$, and each high
integral does also. The change of a propagator factor
from $g'(b)$ is bounded relatively by $C$ times the
unweighted mean difference, so in the boundary terms
its Lipschitz cost is $O(R+\sqrt{l/j})$.
This proves contraction for small $R$. The same
estimates give weighted $X^0$ size $O(j^{-h})$
by putting only one factor in $X^0$.

After this solve add $Q_*z e_1/L_1(0)$ at entry,
$0\le z\le3$. We claim
\begin{equation}\label{c:base}
 \begin{aligned}
 \|P_{\mathcal K} V\|_\pi/Q_*&=p+O(j^{-\infty}),&
        V_{\rm av}/Q_*&=z e_1+O_{X^0}(q),\\
 (\mu_{\rm base}-\mua_y)/x&=p^2+z^2+O(q),&
 w(0)&=W(p)(1+O(1/E(p))) .
 \end{aligned}
\end{equation}

Before the first-mode addition the clock and integrated
linear potential differ from the homogeneous ones by
$O(j^{-\infty})$ as in \eqref{e:tiny}. Backwards from
$\tau$ each prescribed term therefore contributes
$L_k(b)m_k^{-h/2} z_k^*$ up to relative $O(j^{-\infty})$.
The nonlinear integral through mode $n$ has $X^h$ norm
\[
                 O(j^{-\infty})e^{-1.6\lambda_n\theta}.
\]
Indeed up to $1/j$ use flatness of the second derivative
in the composition estimate, and later retain the factor
$e^{-0.2\lambda_n\theta}$ from the squared bound.
The $\pi$-norm of $e^{-1.6\lambda_n\theta}$ is
$O(Q_*/q)$, by minimizing as in \eqref{c:laplace}.
The minimum is at least $J(r_*)$ since
$1.6\ep\lambda_n\ge r_*$, and if at entry the same
quadratic lower bound suffices. For $k>n$ the forward
bound is $C j^{-h}e^{-\lambda_{n+1}\theta}$ in $X^0$
by the weighted source bounds. Its $\pi$-norm is thus
$O(q Q_*)$. At $\tau$ the prescribed group is $O(Q_*)$
since $L_k(0)^2\lesssim I_k$ and the higher modes
cost $O(q Q_*)$ by the same quadratic bound.
Continue the linear terms past zero with relative error
$O(j^{-\infty})$, adding a nonlinear error
$O(Q_*^{3/2})$ by interpolation and the slow gap.
The time displacement at zero costs $O(j^{-\infty})Q_*$
as in \eqref{e:highbase}. This proves the weighted
estimates for the base before addition.

The first-mode addition contributes
$Q_* z L_1(b)e_1/L_1(0)+O_{X^0}(j^{-\infty})Q_*$
by the argument for \eqref{e:baseflat}, valid on the
whole interval since the linearized potential differs
from the homogeneous one by $O(j^{-\infty})$.
The mean clock change is $O(j^{-\infty}) Q_*$.
The backward estimate at entry gives
$m_k^{h/2}w_k=z_k^*+O(j^{-\infty})$ on $\mathcal K$
and $\nn{P_{n-l+1}w}h=O(j^{-\infty})$.
In \eqref{c:r} the fast term costs $O(q^{3/2})$
since the first mode enters its convolution through
$bV_1$ of $\pi$-norm $O(q Q_*)$. The other modes use
the bound after \eqref{c:r} and the high tail estimate.
This proves \eqref{c:base}.

Add the real block at $N'\ge N$ from \eqref{e:attain}.
As there, $(\delta Z)_1\gtrsim U_*$ and
$\|\delta Z\|\lesssim U_*$ with $N'$ in $U_*$.
Thus for $z\gtrsim\sqrt q$ the increase in normalized
contact is at least
\begin{equation}\label{c:increase}
 c\big(z A_{N'}(p;x)+A_{N'}(p;x)^2\big)
                             -C\ind_{\stat}K_{N'}/x .
\end{equation}
For the separate recomputation example of Lemma~\ref{l:memory}
with a first mode of size $O(Q_*)$ and a single omitted
cosine, the prescribed part is $o(x A_N(0;x))$ in
parameter when $A_N(0;x)=o(1)$. Indeed the curvature
at the small base is $o(e^{-E(0)}/E(0))$ and
\eqref{e:flatrow} has relative error $o(1)$ on scale
$U_*$. Apply \eqref{c:difference} before recomputation.

\begin{proof}[Proof of Theorem~\ref{t:center}\,(1)]
Write $u=m/x$. If either size test holds,
$A_N(0;x)=o(u)$ and $N\ge e^{c_1 j^2}$ for some $c_1>0$
by \eqref{c:interval}. For an input with the event take
$p$ in \eqref{c:cap} and set
\begin{equation*}\tag{A.14a}\label{c:truncate}
        p'=\min\{p,1-(2+2l j^{\sigma-1})^{-1}\}.
\end{equation*}
Then $\beta(p')^2\gg q$ in the sense of a diverging
ratio, $\|V_{\rm av}\|\lesssim Q_* \beta(p')$, and
$A_N(p;x)\lesssim A_N(p';x)$.
Indeed $p\le1+O(q)$ by \eqref{c:cap}. When truncating,
scale the maximizing vector by $p'/p$. The loss in
height relative to $W$ is at most $C(l/j)(p-p')$
since $|z^*|\lesssim\sqrt{l/j}$. Hence the change
in exponent is $O(1)$.
If the true answer is positive at the
required margin, $\beta(p')^2\gtrsim u$. Therefore
\eqref{c:difference} gives \eqref{e:flatcompare}
with these quantities. The two upper implications,
including the single rule for all margins, follow
exactly as in Steps 1 and 2 of the proof of
Theorem~\ref{t:flat}.

For the lower bounds the same cutoff of $p$ preserves
the maxima up to fixed factors. Reducing further to
the attained constraint only increases $\beta$.
By \eqref{c:base} the base excess can
be tuned to $(1-\alpha)x$ with $z\asymp\beta(p)$
for $0\le\alpha\le\beta(p)^2/4$. Now \eqref{c:increase}
gives the lower bound of \eqref{e:flatlower}.
In Steps 3 and 4 of the proof of Theorem~\ref{t:flat}\,(1)
any raised index with
$A_{N'}(0;x)$ polynomially bounded in $j$ is at least
exponential in $j^2$ by \eqref{c:interval}. The base
projection in Step 4 still costs arbitrary powers of
$1/N$ by the smooth bounds and \eqref{e:boundpair}.
For necessity one may suppose $N\ge e^{c_1 j^2}$
with small fixed $c_1$. Below this range use the
two completions at $\lceil e^{c_1 j^2}\rceil$,
where $A_N(0;x)$ diverges and failure already
holds for $u=1$. At these and larger ranks
$K_N/x\le M^{-h}/q\le e^{-c j^2}$ and
\[
   \frac{K_N}{x A_N(0;x)}
       = M \exp\{(-S(-d)+Y_*/2+o(1))/\ep\}.
\]
Since $Y_*\le S(-d)+O(\ep|\log q|)$, the single cosine
of Lemma~\ref{l:memory} in Step 5 of the proof of
Theorem~\ref{t:flat}\,(1) is used only at $N\ge e^{c/\ep}$.
In the other branch of Step 5, $K_N/x=o(A_N(0;x))$.
Thus for $a_*=\sqrt{(K_N/x)\min(1,A_N(0;x))}$ we have
$K_N/x=o(a_*)$ and $a_*=o(\min(1,A_N(0;x)))$.
The raised index therefore satisfies the required
$N'\ge e^{c_1j^2}$ and the recomputation term is negligible.
This verifies every comparison used in the lower
implications.
\end{proof}

\subsection{The return to the negative branch}
Write $K=\ind_{\stat}K_N$
in this subsection only. All statements about a contact
at $t$ refer to the section $b=t$, with the physical
evolution parameter fixed at one unless a contact
parameter is specified.

\begin{proof}[Proof of Theorem~\ref{t:center}\,(2)]
We estimate the clipped mean first, and then compare
the times of the returns and the remaining negative
parts of the two paths.

\step{1}{The clipped value}
Write $\Omega=O_*(x_B)$. We have $x_B\asymp w_B$,
$j\asymp q^{-1}$ and $\min(1,A_N(0;x_B))\le\Omega\le1$.
For any index $N'$ with $A_{N'}(0;x_B)=O(1)$,
\[
 N'\ge e^{c_1/\ep},\qquad
 K_{N'}/x_B\le m_{N'}^{-h}/q=o(1).
\]
Indeed $\ep\log(1/Q_*)=S(B)/2+o(1)$ at $x_B$,
whereas $\ep E(0)=o(1)$, and $x_B\ge q w_{-d}$.
In particular these estimates hold at $N$ if $\Omega\to0$.

Since $0\le\J_B\le\rho$, it suffices to prove the upper
bound when $\Omega\to0$. If one clipped value is larger, use that
member in \eqref{c:cap} at level zero, with $x=x_B$.
With $p'$ from \eqref{c:truncate}, its distance above
the zero contact is at most $C x_B\beta(p')^2$ by
\eqref{c:cap} and $\beta(p')^2\gg q$. Its clipped value is
therefore at most $C\beta(p')^2$ by \eqref{e:gain}.
For any intermediate level $y$
the excess is still at most $x_B$ by
$\mua_y(B)\ge\mua_0(B)$. Use the same $p$ since
the slow problem is independent of $y,\mu$.
If $A_N(p';x_B)\ge\beta(p')$ the first bound suffices.
Otherwise \eqref{c:difference} and the lower slope
bound in Section~\ref{s:positive} give an error at
most $C(\beta(p')A_N(p';x_B)+K/x_B)$. This proves
the upper bound.

For the lower bound we work on subsequences. First suppose
that $\Omega$ is bounded below, allowing even $K/x_B\to\infty$,
or that $\Omega\to0$ and $K/x_B=o(\Omega)$.
Use \eqref{c:truncate} and the attained constraint in part (1)
to choose $p$ with $\beta^2\gtrsim\Omega$ and
$\beta A_N(p;x_B)\gtrsim\Omega$, where $\beta=\beta(p)$.
Take the first index $N'\ge N$ with
$\beta A_{N'}(p;x_B)\le c_2\Omega$, choosing $c_2>0$
small enough that $N'>N$. At this index
$A_{N'}(0;x_B)\le c_2\Omega/\beta\lesssim1$.
Hence $N'$ is at least exponential in $1/\ep$.
Since $A_{N'}$ is proportional to $R_{N'}$ and
$R_{N'}/R_{N'-1}\to1$, we have
$\beta A_{N'}(p;x_B)\sim c_2\Omega$.
Also $\ind_{\stat}K_{N'}/x_B=o(\Omega)$, by the exponential
rank bound when $\Omega$ is bounded below and by monotonicity
in the other case.

At level zero tune the base as in part (1) to
$\mu_0(B)=1-c_3\Omega x_B$ with $z\asymp\beta$.
For $c_3>0$ small enough, \eqref{c:increase} gives
$\mu_0(B)\ge1+c_3\Omega x_B$ after adding the block at $N'$.
The two PDE inputs have the same observations through $N-1$.
On the positive member $\|Z\|\lesssim Q_*$, so interpolation
with the interior $X^2$ bound gives $\nn Z1=o(q)$.
Since $Z$ is independent of the level, \eqref{e:gain} gives
$\partial_y\mu_y(B)\lesssim w_B$ throughout.
Integration yields clipped separation $\gtrsim\Omega$.
This gives order one in the first case.

It remains to treat $\Omega\to0$ with $K/x_B\gtrsim\Omega$
for $\stat$. Now $A_N(0;x_B)\le\Omega$ and $K/x_B=o(1)$.
Take the homogeneous input and the single omitted cosine of
Lemma~\ref{l:memory} with $z=0$. Compare contacts at level
$y=B$, where $\mua_B(B)=1$. With the fast input held fixed,
use \eqref{c:difference} at scale $x_B$ and $p=0$.
Since $V_{\rm av}=0$ on the base, the change costs
\[
 O\big(x_B(A_N(0;x_B)^2+q^{3/4}A_N(0;x_B))\big)=o(K).
\]
Recomputation increases the contact by order $K$.
The enlarged member has $\nn Z1\lesssim Q_* A_N(0;x_B)$
by \eqref{c:difference}. Its inverse slope is therefore
$O(w_B)$ too. Its clipped value differs from $B$ by at
least $c K/x_B$, also if it vanishes. Again the observations
agree. Half the separation in each case bounds every
predictor's worst error from below. Together these bounds give
$\min(1,\Omega+K/x_B)$ up to constants.

\step{2}{Reduction to a positive strip}
For the upper path bound let $E_*=D_N+K/x_B\to0$.
Since $E_*\ge\min(1,A_N(0;x_B))$,
\[
 N\ge e^{c_1/\ep},\qquad R_N/E_*
              \le \exp\{(-S(B)/2+o(1))/\ep\}.
\]
Thus the incoming comparison and the estimate across
$[-\kappa,\kappa]$ in Section~\ref{s:remaining} apply with
$C\kappa+S(-\kappa)<\min_B S(B)/2$. The error at
$\kappa$ is $o(E_*)$, and the extra incoming term
on $[b_0,-\kappa]$ is as stated. For $\kappa\le t\le B$
define $x_t,h_N(t)$ as in \eqref{c:path}. On
$[\kappa,B/2]$ we have
$h_N(t)\le e^{-c/\ep} A_N(0;x_B)$ since
$E(p)=o(1/\ep)$ uniformly there. The estimate for the
clipped means in Step 1 therefore gives
\begin{equation}\label{c:positive}
 |\delta\J_t|\lesssim\min(1,h_N(t))+K/x_t
                                      \lesssim E_*/\ep .
\end{equation}
Also $a(t)\le t$ on this strip by minimality of the
homogeneous level $t$ at section $t$. If a mean is
already nonpositive at $\kappa$, the other is at most
$o(E_*)$. As in the argument after \eqref{e:other} both enter
$a\le-b/3$ within $O_\kappa(\ep)$ and remain close
there. This uses the band comparison if one input
is on a band, and stable tracking otherwise.

Suppose then that both means are positive at $\kappa$.
By \eqref{c:cap} at the two zero-level contacts there,
$\|Z\|\lesssim q\sqrt{x_\kappa}$ for both.
On $[\kappa,B]$ all fluctuations and their derivatives
in $b$ are $O_i(e^{-c/\ep})$ in every fixed order,
by the slow gap, fast relaxation from zero and interior
smoothing, decreasing $c$ for derivatives.
The slow fields and clocks differ by $O_i(R_N)$ by
\eqref{e:coarse} and the separate equation.
At common $b$ the fast gap as in \eqref{e:other} gives
\begin{equation}\label{c:rough}
 \sup\nn{\delta U}h
       \lesssim o(E_*)+e^{-c/\ep}\sup|\delta a|.
\end{equation}
Here the high-mode omissions cost arbitrary powers of
$1/N$. As in the argument after \eqref{e:other},
\eqref{c:positive} first gives
$\sup|\delta a|\lesssim E_*/\ep$, since at the first
zero both means are within this distance and, if the
bound is small, both enter the negative region within
$O_\kappa(\ep)$. Thus the common-mean error of all
coordinates except $a$ is $o(E_*)$ on the strip.

\step{3}{Time displacement and distance at the end}
Each mean can cross zero only downwards, since there
$\dot a\le-c_\kappa$. On this strip the zero-level
contacts have
\begin{equation}\label{c:zeroder}
    \frac{\dd\mu_0(t)}{\dd t}
       =-a'(t)\left.\partial_y\mu_y(t)\right|_{y=0}
                  \asymp w_t/\ep .
\end{equation}
Here $a'$ is along the contact. The upper slope
bound follows from the exponentially small $Z$ as
in Step 1. Suppose the first zero occurs at $t_f$
and the later at $t_s$, setting $t_s=B$ if the latter
does not occur. At $t_s$ the later member has contact
excess at most $x_{t_s}$. By \eqref{c:difference},
with $h_s=h_N(t_s)$,
\[
  0\le\mu_0^{f}(t_s)-1
          \lesssim x_{t_s}(h_s+h_s^2)+K .
\]
We used $A_N(p;x_{t_s})\lesssim h_s$
by \eqref{c:truncate}. Integration of
\eqref{c:zeroder} gives
\begin{equation}\label{c:delay}
 \Delta_t=t_s-t_f
       \lesssim \ep\log(1+h_s+K/x_{t_s})\lesssim E_*,
 \quad |a_f(t_s)|\lesssim\min(1,h_s)+K/x_{t_s}.
\end{equation}
Indeed the integral is comparable to $w_{t_f}-w_{t_s}$
since $S'$ is bounded above and below by positive
constants. The second bound uses $|a'|\le C/\ep$.

If both means have reached zero, integrate the scalar
difference from $t_s$ to $B$. Its coefficient in units
of $\ep$ is $(a_f+a_s)/H_f$ and the residual source
is $o(E_*)$ by \eqref{c:rough} and \eqref{c:scalar}.
For a mean that crosses at $t_i$,
\begin{equation}\label{c:tail}
                |a(b)+b|\lesssim \ep+e^{-c(b-t_i)/\ep}
                                       \quad (b\ge t_i).
\end{equation}
This follows by subtracting $-b$ with divided rate
$(a-b)/H\le-c_\kappa$. Hence the propagator from $t_s$
to $B$ is comparable to $w_B/w_{t_s}$ and its time
integral from sources is $O(\ep)$. We get
\[
       |\delta a(B)|\lesssim
       (w_B/w_{t_s})\min(1,h_s)+K/x_B+o(E_*)\lesssim E_* .
\]
If the later member stays positive at $B$, the same
conclusion follows from \eqref{c:positive} at $B$
and \eqref{c:delay}. If both stay positive, use just
\eqref{c:positive} at $B$.

\step{4}{Distance between the two graphs}
With both zeros present compare $a_f(b)$ to
$a_s(b+\Delta_t)$ on $[\kappa,B-\Delta_t]$.
They coincide at $b=t_f$. In the scalar equation the
change of $b$ in the coefficients and the translation
of the fluctuations together cost $O(\Delta_t+E_*)$
in the unscaled numerator by \eqref{c:rough} and
the velocity bounds. The divided rate is bounded
away from zero in the stable direction outside an
interval of length $O(\ep)$ about $t_f$. On the
negative side of the means this follows from
\eqref{c:tail}, and before the zero integrate backwards,
using $\dot a\le-c_\kappa$ for $0\le a\le b/2$.
Thus stable integration in the two directions gives
an $O(E_*)$ discrepancy. The other coordinates have
the same bound by their bounded derivatives and
\eqref{c:delay}.

On the two remaining intervals of length $\Delta_t$
the fast mean satisfies $a'\le C_\kappa$. Indeed
$-b-C_\kappa\ep\le a\le b$ by an inward barrier and
minimality, with exponentially small fluctuations.
Thus the values lie between the two endpoint values
up to $C_\kappa\Delta_t$. The aligned comparison at
the inner ends and the comparisons at $\kappa,B$
give Hausdorff error $O(E_*)$ there as well.
If the later zero is absent but the first exists,
$\Delta_t=O(\ep E_*)$ by \eqref{c:delay} at $B$.
Use the velocity bound $C/\ep$ on this interval and
integrate backwards on the common positive part.
If neither zero occurs, integrate backwards from $B$.
This proves the upper bounds, using the common-time
$O(N^{s-h})$ comparison from entry in Section~\ref{s:remaining}.

\step{5}{Sharpness of the path error}
The last point controls $\J_B$ in every stated norm.
If $\Omega$ is bounded below, Step 1 gives constant
separation regardless of $K/x_B$. This suffices since
$N^{s-h}\le1$ and $q e^{S(b_0)/\ep}K\le1$.
Otherwise we can pass to subsequences with $\Omega\to0$.
Then $N\ge e^{c_1/\ep}$, $K/x_B=o(1)$ and
\[
 R_N/\Omega\le q\sqrt{x_B}\, E(0;x_B)e^{E(0;x_B)}
             =\exp\{(-S(B)/2+o(1))/\ep\}.
\]
For the term $q e^{S(b_0)/\ep}K$ from $b_0$, we need
only consider the case when it is at least comparable to
$\Omega$. The prescribed discrepancy $O(R_N)$ is then
negligible in the single-cosine comparison at $b_0$ in
Section~\ref{s:remaining}. From entry the omitted cosine
there gives $N^{s-h}$ at every rank.

Since $D_N\ge\min(1,h_N(B))\ge\Omega$, Step 1 suffices
for the remaining bound on subsequences with
$\Omega+K/x_B\gtrsim\min(1,D_N)$.
Suppose then that $\Omega+K/x_B=o(\min(1,D_N))$.
We have $A_N(0;x_B)\to0$
and $\sup_t\log^+ h_N(t)=o(1/\ep)$ by
$x_t\ge x_B$ and $E(0;x_B)=o(1/\ep)$.
Take $t$ attaining at least half the supremum in
\eqref{c:path}. Necessarily $B-t=o(1)$, since on a
fixed earlier strip $h_N$ is exponentially smaller
than $A_N(0;x_B)$.

Choose $t_s<t$ with $x_{t_s}=4x_t$ by
\eqref{c:zeroder} for the homogeneous input. Then
$t-t_s=O(\ep)$. Figure 2 of the supplement illustrates
the two distances, the shift between zeros and the residual
separation at $B$. Use \eqref{c:base} with scale $x_t$,
$p$ the attained constraint for $W(1)$, and prescription $y=0$
at $t_s$. By continuity choose $z\asymp1$ so this
contact occurs at parameter one. Add the omitted
block starting at $N$. By \eqref{c:increase} and
\eqref{c:difference} the increase in parameter is
comparable to $x_t(h_N(t)+h_N(t)^2)$, since
$K/x_B=o(\min(1,D_N))$ and
$D_N\lesssim h_N(t)$. Both $Z$ are exponentially small
by \eqref{c:cap} on the base and \eqref{c:difference}.
Consequently \eqref{c:zeroder} applies on $[\kappa,B]$
for both inputs. The increase is exponentially smaller
than $w_\kappa$, so the enlarged input has its zero at
some $t_f\in(\kappa,t_s)$. Integrating in both directions
of \eqref{c:zeroder} gives
\[
       \Delta_t\asymp\ep\log(1+h_N(t)),\qquad
       |a_f(t_s)|\asymp\min(1,h_N(t)).
\]
For the second estimate use the negative velocity
bounded away from zero in fast time while
$-b/2\le a\le0$, and the inward direction at $-b/2$.
The point at $t_f$ has distance at least $c\Delta_t$
from the later graph. In fact at means within
$\Delta_t/2$ of $t_f$ the later mean of $u$ is at
least $c\min(1,\Delta_t/\ep)$ by the same velocity
bound on the positive side. Here both means stay
on a fixed positive strip in the $b$ coordinate.

For the terminal contribution, let $D$ be the actual
distance of the two graphs including their last points.
On $[t_s,B]$, $\sup|\delta a|\lesssim D/\ep$ by the
bound on $a'$ and the slow mean coordinate in the
metric. The same estimate in $X^0$ for fluctuations
uses the interior velocities. Thus the residual
source in the difference of \eqref{c:scalar} is
$O(e^{-c/\ep}D/\ep)$ in units of $\ep\,\delta a'$,
since the fluctuations are exponentially small there.
By \eqref{c:tail} the change propagated from $t_s$
is at least $c(w_B/w_t)\min(1,h_N(t))$ in magnitude.
The residual contributes $o(D)$, so $D$ bounds this
term up to a constant. The inputs agree on the observed
modes. These two lower bounds use only the $X^0$ norm
of the fields, so they apply also from entry for every
$0\le s\le h$. Combining the separate bounds by their
maximum proves the asserted orders.
\end{proof}

For smaller $Y_*$ than in \eqref{c:interval},
$q\log(1/Q_*)$ is bounded and Theorem~\ref{t:flat}
applies directly. At the other end, Appendix A of the
supplement continues the graph estimate to $x_B\le q w_{-d}$
at $\mu=1$. Its Theorems A.1 and A.3 distinguish the
decision for $x$ below a sufficiently high power of $q$
times $w_{-d}$ from the intermediate range up to $q w_{-d}$,
where the rank or the requested margin can matter.

\subsection{Two observable differences at the exact center}
We give examples for $\fixed$, $1<\sigma<2$, at a fixed
$B$ with $S(B)<S(-d)$. Thus we may take $l=1$.
Write $j,n,p_*$ at $x_B$. First choose $q$ so $p_*=2$,
and take $N$ with $A_N(1;x_B)\sim1$. These choices exist.
Indeed for any fixed $a\ge-1/4$, the equation
\begin{equation}\label{c:example}
 S(B)-J(q^2\lambda_n)=(2h+2a)q^2\log n
\end{equation}
has a solution $q\asymp1/n$ with $q^2\lambda_n<d$
for each large prescribed $n$, by strict monotonicity.
Since $Y_*=S(B)+\ep\log(1/q)+O(\ep)$,
$j-n\asymp(\log n)/n$ and $p_*\asymp n^a$ by
\eqref{c:laplace}. Using $a=-1/4$ and $a=1$ as
endpoints gives $p_*=2$ by continuity, with unchanged
floor.
The ranks exist by consecutive ratios since
$E=o(1/\ep)$. As after \eqref{e:gap}, $O_*(x_B)\to0$
while $G\asymp1$. Thus the observations determine the
sign of the final mean at fixed multiples of margin
$x_B$, while direct projection need not. Both methods
approximate the clipped mean uniformly. Neither gives
uniform path accuracy, since $D_N\gtrsim1$.

For an example in which the logarithm in \eqref{c:path}
determines the error order, take \eqref{c:example}
with $a=2$ and choose $N$ with
\[
                 A_N(p_*;x_B)\sim j p_* .
\]
Then $A_N(1;x_B)$ is smaller than every power of $1/j$
by \eqref{e:round}. For $t\in[B/2,B]$ put
$P_t=\sqrt{x_t/x_B}$ and denote the new frequency
by $j_t$. As long as $\lfloor j_t\rfloor=n$,
\[
 h_N(t)=A_N(P_t;x_B)/P_t,
\]
since $c_n$ changes by the factor $P_t$. The value
$P_t=p_*$ is reached before the floor decreases,
since then $Y_*-J(\ep\lambda_n)$ at the new scale
is $(2h+1)\ep\log n+O(\ep)$. Thus $h_N(t)\sim j$
there. For $P_t\le p_*/2$, $h_N(t)=O(j^{-\infty})$
by \eqref{e:round}, and for larger $P_t$ with the
same floor we have $h_N(t)\lesssim j$ and
$w_B/w_t\lesssim j^{-4}$.

If the floor decreases with $\log P_t\le c j$ for
small fixed $c$, it decreases just once and the new
$p_*$ is exponentially large in $j$ by \eqref{c:laplace}
and $J'>0$. Hence the new $E(1)$ differs by $o(1)$
from the old $E(p_*)$, since $D_{n-1}$ includes the
whole $n$th mode. Again $h_N(t)\lesssim j$.
For $\log P_t>c j$ use $j_t\asymp j$ and
$|j_t-j|\lesssim (\log P_t)/j$ from \eqref{c:saddle}.
The exponent change is at most
$C(j^{\sigma-1}+j^{\sigma-2}\log P_t)=o(\log P_t)$
by summing the power tails in \eqref{e:integer}.
Thus $h_N(t)=O(j^{-\infty})$ here. It follows that
the first term in the supremum in \eqref{c:path} is
$O(j^{-4})$, whereas $D_N\asymp\ep\log j$.

\section*{Use of AI}
OpenAI Codex (GPT-6.3 Astra) was used extensively to assist in
developing and checking mathematical arguments, searching the literature,
preparing and revising the manuscript, and preparing and running
reproducible computational materials. The mathematical conclusions are
based on the arguments presented in the paper. The author takes
responsibility for the manuscript.

\end{document}